\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=25mm,bottom=24mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,fancyhdr}
\definecolor{ink}{HTML}{14334B}
\definecolor{teal}{HTML}{096560}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Rankin's constants in dimensions 6, 7, 9 and 24},
  pdfauthor={Jianwei Li},pdfsubject={Geometry of numbers},
  pdfkeywords={Rankin constants, Hermite constants, perfect forms, Leech lattice, spherical codes},
  bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small 1}}
\allowdisplaybreaks[1]
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\color{ink}\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vol}{vol}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\ba}{\mathbf 1}
\newcommand{\E}{\mathbb E}

\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\La}{\Lambda_{24}}
\newcommand{\eps}{\varepsilon}

\newcommand{\ang}[2]{[#1,#2]}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.7ex plus -.5ex minus -.3ex}{1.25ex plus .2ex}{\normalfont\large\color{ink}\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -.3ex minus -.2ex}{.85ex plus .2ex}{\normalfont\normalsize\color{teal}\bfseries}}
\makeatother
\title{Rankin's constants in dimensions 6, 7, 9 and 24}
\author{Jianwei Li}
\date{}
\begin{document}
\thispagestyle{firstpage}
\begin{center}
{\LARGE\bfseries\color{ink}Rankin's constants in dimensions 6, 7, 9 and 24\par}
\vspace{10pt}
{\large Jianwei Li\par}
\vspace{2pt}
{\small\texttt{lijianweithu@gmail.com}\par}
\end{center}

\begin{abstract}
For a lattice \(L\) of covolume one in \(\R^n\), let \(d_k(L)\) be the least squared
covolume of a rank-\(k\) sublattice. We determine five Rankin constants
\(\gamma_{n,k}=\max_L d_k(L)\) and classify the lattices attaining them.

Beyond sphere packing, the Leech lattice solves two further global
extremal problems. Up to isometry, it alone attains \(\gamma_{24,2}=12\) and \(\gamma_{24,3}=32\).
We prove \(64\le\gamma_{24,4}<83\) and show that the Leech lattice
uniquely maximizes \(d_4\) among lattices with at least \(40\%\) of the
optimal packing density.

We prove \(\gamma_{6,3}=4/\sqrt3\), \(\gamma_{7,2}=3/2^{2/7}\) and
\(\gamma_{7,3}=2^{11/7}\). The value of \(\gamma_{7,2}\) resolves
Conjecture~6.2 of \mbox{\textbf{Chew and Oggier (2026)}}. Together with earlier work,
including the determination of \(\gamma_{5,2}\) by \mbox{\textbf{Zhixing Li (2026)}},
these results complete the table of Rankin constants for \(n\le8\).

In dimension nine we prove \(\gamma_{9,2}<17/5\), \(\gamma_{9,3}<19/4\)
and \(4(36/31)^{4/9}\le\gamma_{9,4}<137/25\).
Nine is the first dimension in which some Rankin constant is attained
by neither the densest lattice nor its dual. In rank four we construct a
strict local maximizer with an \(E_8\) section that improves on both.

Our proofs use perfect forms and trace bounds in low dimensions and
computer-assisted angular and Fourier estimates in dimension~24.
\end{abstract}

\noindent{\small\textbf{Keywords.} Rankin constants, perfect forms, Leech lattice, spherical codes, Poisson summation.\par}
\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
Primary 11H55. Secondary 11H06, 11H31, 52C17.\par}

\section{Introduction}\label{sec:intro}
At fixed covolume, how large can the smallest positive area of a lattice
parallelogram be? Rankin \cite{rankin1953} considered every rank.
For a lattice \(L\) in dimension \(n\), write
\(\Delta(L)=(\vol L)^2\) and set
\[
 d_k(L)=\min_{\substack{x_1,\ldots,x_k\in L\\\text{linearly independent}}}
 \det\big(\ip{x_i}{x_j}\big)_{i,j=1}^k,\qquad
 \gamma_{n,k}(L)=\frac{d_k(L)}{\Delta(L)^{k/n}},\qquad
 \gamma_{n,k}=\sup_L\gamma_{n,k}(L).
\]
Covolumes are measured in the respective spans. The ratio \(\gamma_{n,k}(L)\)
is similarity invariant. Write \(m(L)=d_1(L)=\lambda_1(L)^2\) for the
squared minimum and \(\gamma_n=\gamma_{n,1}\) for the Hermite constant.

\begin{center}
{\small\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lllr@{}}
\toprule
\textbf{Constant} & \textbf{Result} & \textbf{Lattice} & \textbf{Theorem}\\
\midrule
\(\gamma_{6,3}\)& \(4/\sqrt3\)& \(E_6,\ E_6^*\)&\ref{sm:six}\\
\(\gamma_{7,2}\)& \(3/2^{2/7}\)& \(E_7\)&\ref{sm:seven}\\
\(\gamma_{7,3}\)& \(2^{11/7}\)& \(E_7\)&\ref{sm:seven}\\
\(\gamma_{24,2}\)& \(12\)& \(\La\)&\ref{sharp:pair}\\
\(\gamma_{24,3}\)& \(32\)& \(\La\)&\ref{sharp:triple}\\
\midrule
\(\gamma_{9,2}\)& \([3,17/5)\)& \(\Lambda_9\)&\ref{nine:bounds}\\
\(\gamma_{9,3}\)& \([4,19/4)\)& \(\Lambda_9\)&\ref{nine:bounds}\\
 \(\gamma_{9,4}\)& \([4(36/31)^{4/9},137/25)\)& \(L_+\)&\ref{nine:four}\\
\(\gamma_{24,4}\)& \([64,83)\)& \(\La\)&\ref{four:main}\\
\bottomrule
\end{tabular*}\par}
\end{center}
\noindent{\small The first five rows list all maximizers up to similarity. In the last four, the lattice attains the lower bound.\par}

Together with earlier work \cite{rankin1953,sawatani2010} and Zhixing Li's
proof of \(\gamma_{5,2}=16^{1/5}\) \cite[Thm.~1.6]{li2026},
Theorems~\ref{sm:six} and~\ref{sm:seven} complete the table for \(n\le8\).
The value of \(\gamma_{7,2}\) resolves Chew and Oggier's
Conjecture~6.2 \cite{chewoggier2026}.

Theorems~\ref{sharp:pair} and~\ref{sharp:triple} extend the Leech lattice's
global packing optimality \cite{cohn2009,cohn2017} to ranks two and three,
again with uniqueness up to similarity.
\clearpage

\subsection{Rank four and lattice packing}
If a lattice maximizes \(\gamma_{n,1}(L)\), must it or its dual attain \(\gamma_{n,k}\) for each \(k\)?

\begin{corollary}\label{cor:first-nine}
In dimensions at most eight, a densest lattice or its dual attains
each Rankin constant. This fails in dimension nine and rank four, where
\[
 \max\{\gamma_{9,4}(\Lambda_9),\gamma_{9,4}(\Lambda_9^*)\}
 \le 4 < 4(36/31)^{4/9}\le\gamma_{9,4}.
\]
\end{corollary}
\begin{proof}
For \(n\le8\), rank one is immediate. By duality
\eqref{pre:dual} we need only consider \(2\le k\le n/2\).
In dimensions four through eight the densest
lattices are \(D_4,D_5,E_6,E_7,E_8\), respectively
\cite{martinet2003,conway1999}. In rank two, \(D_4\) and \(D_5^*\)
attain the constants in dimensions four and five
\cite[Thm.~5]{rankin1953}, \cite[Thm.~1.6]{li2026}.
Sawatani, Watanabe and Okuda \cite[Prop.~3.1]{sawatani2010} give
optimality of \(E_6\) in rank two and \(E_8\) in ranks two through four.
Theorems~\ref{sm:six} and~\ref{sm:seven} cover the remaining cases.

In dimension nine, \(\Lambda_9\) is the unique densest lattice up to similarity
\cite[Cor.~1 and \S7.1]{dutourwoerden}. Its unit-covolume model in
Section~\ref{sec:nine} contains \(D_4\) and \(D_5\) in its horizontal
\(E_8\) section. Both have Gram determinant four, so \(d_4(\Lambda_9)\le4\)
and \(d_4(\Lambda_9^*)=d_5(\Lambda_9)\le4\) by \eqref{pre:dual}.
Theorem~\ref{nine:four} gives the strict improvement.
\end{proof}

\begin{corollary}\label{cor:packing-four}
Among lattices in dimension 24 with packing density at least \(40\%\)
of the optimum, the Leech lattice uniquely maximizes the rank-four
invariant up to similarity. The maximum is \(64\).
\end{corollary}
\begin{proof}
Normalize \(\vol L=1\) and let \(\delta(L)\) be the packing density,
maximized by the Leech lattice \cite{cohn2017}. The packing radius
is \(\sqrt{m(L)}/2\) and \(m(\La)=4\). If \(d_4(L)\ge64\)
and \(L\) is not isometric to \(\La\), Theorem~\ref{four:main} gives
\[
 \frac{\delta(L)}{\delta(\La)}
 =\left(\frac{m(L)}4\right)^{12}
 <\left(\frac{3.7055}4\right)^{12}
 =\left(\frac{7411}{8000}\right)^{12}<\frac25 .
\]
Thus only the Leech lattice can attain or exceed \(d_4(\La)=64\)
in the stated density range.
\end{proof}

\subsection{Proof strategy}
The Hermite inequality gives \(d_k(L)\ge(m(L)/\gamma_k)^k\).
For upper bounds in dimensions six and seven we use the classification
of perfect forms. A sharp bound on \(\min\{\gamma_{6,1}(L),\gamma_{6,1}(L^*)\}\)
closes the gap in dimension six \cite{sawatani2010}. Both rank-three
proofs use Li's value of \(\gamma_{5,2}\) \cite[Thm.~1.6]{li2026}.
The rank-two proof does not require it.

In dimension nine, Mehra's bound \cite[Prop.~8.7]{mehra2026} relates
the scales of a projection and a section of rank eight. Even without
it, \eqref{nine:indep} improves the bounds in ranks two and three
\cite[Prop.~5.16]{chewoggier2026}. In rank four we raise the lower
bound by shifting \(E_8\) layers closer together and offsetting them
horizontally. The upper bound combines Theorem~\ref{sm:seven} with
a covering estimate for a deformation of \(E_8\).

The proofs in dimension 24 are independent of Li's and Mehra's
preprints and of the results in dimension nine. Angular inequalities give an upper bound on a weighted count
of short lines, and Poisson summation gives a lower bound.
In rank three, we handle repeated projections by counting the three
sides of each additive triangle together. A graph on \(98280\) lines
characterizes equality.

In rank four we compare decompositions into short summands across
cosets modulo \(2L\). A unit-covolume lattice other than the Leech lattice
with \(d_4(L)\ge64\) must satisfy \((80/37)^{23/20}<m(L)<3.7055\).
If \(d_4(L)>64\) and \(m(L)\ge3.70\), at least 597 opposite pairs
of squared length below \(3.73\) span at least twelve dimensions.
The exact value of \(\gamma_{24,4}\) remains open.
Section~\ref{sec:verify} describes the finite checks in dimensions
21 through 24. Terminating decimals used as bounds are exact rationals.

\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\medskip

\section{Projection, duality and weighted counts}\label{sec:tools}
\subsection{Sublattice determinants}
We use the normalization of \cite{rankin1953,martinet2003}.
The minimum defining \(d_k\) exists. Indeed, the nonzero products
\(x_1\wedge\cdots\wedge x_k\) lie in the discrete exterior power
\(\bigwedge^k L\), and their squared lengths are the Gram determinants
we minimize. Every minimizer is primitive, since saturation divides
the squared covolume by the square of the index.

Let \(M\) be primitive of rank \(r\), \(W=\operatorname{span}M\),
and \(P\) the projection of \(L\) onto \(W^\perp\). Extending a
basis of \(M\) to one of \(L\) shows that \(P\) is a lattice with
\(\Delta(P)=\Delta(L)/\Delta(M)\). For \(r<k\), lift
\(k-r\) independent vectors of \(P\) minimizing their Gram determinant
and adjoin a basis of
\(M\). Factoring the Gram determinant gives
\begin{equation}\label{pre:proj}
 d_k(L)\le\Delta(M)d_{k-r}(P)
 \le\gamma_{n-r,k-r}\,\Delta(M)^{(n-k)/(n-r)}
                 \Delta(L)^{(k-r)/(n-r)} .
\end{equation}
When \(\Delta(L)=1\), choosing a minimizing sublattice replaces
its Gram determinant on the right by \(d_r(L)\).

Duality gives a second way to change the rank. Indeed,
\(P^*=L^*\cap W^\perp\),
where \(L^*=\{y:\ip yx\in\Z\text{ for all }x\in L\}\).
Thus \(\Delta(P^*)=\Delta(M)/\Delta(L)\).
The correspondence \(M\mapsto P^*\) is an involution upon
dualizing the ambient lattice. Consequently
\begin{equation}\label{pre:dual}
 d_k(L)=\Delta(L)d_{n-k}(L^*),\qquad
 \gamma_{n,k}(L)=\gamma_{n,n-k}(L^*).
\end{equation}

For \(k<n\), take a maximizing sequence with \(\vol L=1\).
Since \(d_k(L)\) stays bounded away from zero, so does \(m(L)\).
For \(k>1\) this follows from \eqref{pre:proj} with \(r=1\),
which also proves finiteness by induction from the Hermite bounds.
Mahler's compactness theorem gives a convergent subsequence.
As an infimum of continuous functions of a basis matrix, \(d_k\)
is upper semicontinuous. The limit therefore attains \(\gamma_{n,k}\).
Thus a strict upper bound valid for every lattice is also strict
for the constant.

We use the classical values
\(\gamma_2=2/\sqrt3,\ \gamma_3=2^{1/3},\ \gamma_4=\sqrt2,\ 
\gamma_6=2/3^{1/6},\ \gamma_7=2/2^{1/7},\ \gamma_8=2\)
\cite{martinet2003,conway1999}, as well as
\(\gamma_9=2\) \cite{dutourwoerden} and
\(\gamma_{24}=4\) \cite{cohn2017}.
Root lattices have their usual scaling with roots of squared
length two. The Leech lattice \(\La\) has covolume one and
squared minimum four.

\subsection{Two inequalities for weighted counts}
For unit vectors \(u_i\) in dimension \(d\ge2\), write
\(z_{ij}=\ip{u_i}{u_j}\). Let \(P_j\) be the normalized zonal
polynomials on the sphere, with \(P_0=1,\ P_1=z\) and
\[
 (2j+d-2)zP_j(z)=(j+d-2)P_{j+1}(z)+jP_{j-1}(z)
 \quad(j\ge1).
\]
These are the Gegenbauer polynomials normalized by \(P_j(1)=1\)
for \(d>2\), with \(P_j(\cos\theta)=\cos(j\theta)\) in dimension two.
The spherical harmonic addition formula \cite{delsarte1977}
makes every matrix \((P_j(z_{il}))_{i,l}\) positive semidefinite.
Thus for \(p=\sum b_jP_j\) with \(b_j\ge0\) and any real weights
\(c_i\),
\begin{equation}\label{pre:ang}
 \sum_{i,l} c_i c_l p(z_{il})\ge b_0\left(\sum_i c_i\right)^2.
\end{equation}
Each nonconstant degree contributes a nonnegative quadratic form,
so we may choose its weights separately. In even degrees the choice
of sign for each line is immaterial.

For a Schwartz function on \(\R^n\), we take
\(\widehat f(\xi)=\int f(x)e^{-2\pi i\ip{x}{\xi}}\,dx\).
If \(f\) is real and even with \(\widehat f\ge0\), Poisson
summation on a lattice of covolume one gives
\begin{equation}\label{pre:poisson}
 2\sum_{x\in(L\setminus\{0\})/\{\pm1\}} f(x)
 =\sum_{y\in L^*}\widehat f(y)-f(0)
 \ge\widehat f(0)-f(0).
\end{equation}
This is the lattice form of the Fourier inequality used in
sphere packing \cite{cohnelkies2003}. If \(f\le0\) beyond a
cutoff, omitting the tail can only increase the left side.
We can then compare the resulting finite sum with \eqref{pre:ang}.
For a real number \(x\) we write \([x]_+=\max\{x,0\}\).
In each application we indicate whether a length variable is an
actual squared length or a common rescaling of it.

\section{A simultaneous Hermite bound in dimension six}\label{sec:six}

Sawatani, Watanabe and Okuda \cite[Prop.~3.2]{sawatani2010} obtained
\(4/\sqrt3\le\gamma_{6,3}\le\sqrt6\). In the middle rank, projection
along a shortest vector gives two upper bounds, one for the lattice
and one for its dual. Taking the smaller gives the sharp bound.
Write \(h(L)=m(L)/\Delta(L)^{1/6}\) in dimension six.

\begin{theorem}\label{sm:six}
Every six-dimensional lattice \(L\) satisfies
\[
 \min\{h(L),h(L^*)\}\le h_0=\frac{4}{3^{5/6}},\qquad
 d_3(L)\le \frac4{\sqrt3}\,\vol L .
\]
Equality in either bound holds precisely for lattices similar to
\(E_6\) or \(E_6^*\). In particular, \(\gamma_{6,3}=4/\sqrt3\).
\end{theorem}

\begin{proof}[Derivation of the Rankin bound from the first inequality]
Normalize \(\vol L=1\). By projection and duality
(Section~\ref{sec:tools}) and Li's theorem
\(\gamma_{5,2}=16^{1/5}\) \cite[Thm.~1.6]{li2026}, we have
\[
 d_3(L)\le m(L)\gamma_{5,2}\bigl(1/m(L)\bigr)^{2/5}
         =16^{1/5}h(L)^{3/5},\qquad d_3(L)=d_3(L^*).
\]
Consequently
\[
 d_3(L)\le16^{1/5}\min\{h(L),h(L^*)\}^{3/5}
          \le16^{1/5}h_0^{3/5}=4/\sqrt3 .
\]
Equality requires equality in the first assertion of the theorem.
Conversely, \(E_6\) has Gram determinant three and squared minimum two.
The Hermite inequality in dimension three forces every rank-three
sublattice to have Gram determinant at least
\((2/2^{1/3})^3=4\), and a chain of three simple roots gives a copy of
\(A_3\) attaining four. This proves equality for \(E_6\), and duality
gives equality for \(E_6^*\).
\end{proof}

\subsection{Reduction to perfect forms}

We derive a trace bound for use in dimensions six, seven and nine
by expressing Li's perfect cone reduction \cite[\S2]{li2026}
as a linear minimization problem. A positive definite form \(F\) is
\emph{perfect} if the matrices \(zz\T\), as \(z\) ranges over its shortest
nonzero integral vectors, span the space of symmetric matrices.
A lattice is perfect if a Gram matrix of a basis is perfect.

\begin{lemma}\label{sm:trace}
For every rank-\(n\) lattice \(L\) there are a perfect lattice \(\Lambda\)
of squared minimum two and a positive definite symmetric operator \(K\) with
\[
 L\simeq K^{1/2}\Lambda^*,\qquad
 \det K=\Delta(L)\Delta(\Lambda),\qquad
 \tr K\le 2n/m(L^*),
\]
where \(\simeq\) denotes isometry.
\end{lemma}
\begin{proof}
For a Gram matrix \(Q\) of \(L\), minimize \(\tr(QF)\) over symmetric
\(F\) with \(z\T Fz\ge2\) for \(0\ne z\in\Z^n\). Every feasible form is positive
semidefinite by density of rational directions. Moreover,
\(\det(F+\varepsilon I)\ge(2/\gamma_n)^n\) for all \(\varepsilon>0\)
by the Hermite inequality, so \(F\) is positive definite.
Since \(Q^{-1}\) is a Gram matrix of \(L^*\), the feasible form
\(2Q^{-1}/m(L^*)\) gives the trace bound.
The feasible sublevel set at this value is closed and, since \(Q\)
is positive definite, bounded.

Choose an extreme point \(F\) of the compact minimizing face. If the
active matrices \(zz\T\) failed to span, a small perturbation orthogonal to
them in either direction would preserve feasibility. Indeed, nearby forms
dominate \(F/2\), leaving only finitely many constraints to check. Both
perturbations would minimize by linearity, a contradiction. Thus \(F=B\T B\)
is perfect of squared minimum two. Set \(\Lambda=B\Z^n\) and \(K=BQB\T\).
Then \(\tr K=\tr(QF)\) and \(K^{1/2}B^{-\mathsf T}\) has Gram matrix \(Q\).
Taking determinants gives the remaining identity.
\end{proof}

\subsection{The dual vectors of the root lattice}

Let \(U=\{x\in\R^3:\sum_i x_i=0\}\), \(A_2=U\cap\Z^3\), and set
\(u_i=e_i-\tfrac13(1,1,1)\), where \(e_i\) are the standard basis vectors.
Thus \(\ip{u_i}{u_j}=\delta_{ij}-1/3\). In \(U^3\), put
\[
  g=(u_1,u_1,u_1),\qquad E=A_2^3+\Z g .
\]
The extension has index three, so \((\vol E)^2=3^3/3^2=3\). It is even
because \(g\) pairs integrally with \(A_2^3\) and has squared length two.
For a direct identification, let \(a=e_1-e_2\) and \(b=e_2-e_3\), and use
subscripts to indicate blocks. The vectors
\[
 -g,\ a_1,\ b_1,\ a_2,\ b_2,\ a_3
\]
have the \(E_6\) Cartan matrix, with central root \(-g\) and arms of lengths
\(2,2,1\). Its determinant is three, so they form a basis of \(E\).
We therefore write \(E=E_6\).

The dual \(E^*\) consists of the vectors in \((A_2^*)^3\) that pair
integrally with \(g\). The three cosets of \(A_2\) in \(A_2^*\) have
representatives \(0,u_1,-u_1\). Each nonzero coset has squared minimum
\(2/3\), as is seen by minimizing the sum of three coordinate squares with
fixed fractional parts and coordinate sum zero. A vector in \(E^*\) cannot
have exactly one block outside \(A_2\), since that block would contribute
\(\pm2/3\) modulo one to the pairing. Thus \(E^*\) has squared minimum
\(4/3\), attained by the 27 vectors in the set
\[
 \mathcal V=\{(u_i,-u_j,0),\ (0,u_i,-u_j),\ (-u_j,0,u_i):
                          1\le i,j\le3\}.
\]
In particular \(h(E)=2/3^{1/6}>h_0\) and \(h(E^*)=h_0\).

\begin{lemma}\label{sm:frame6}
For a symmetric operator \(H\) on \(U^3\), set \(s=\tr H\) and \(q_v=v\T Hv\).
Then
\begin{equation}\label{sm:id6}
 \sum_{v\in\mathcal V} q_v=6s,\qquad
 \sum_{v\in\mathcal V} q_v\,vv\T=2H+sI.
\end{equation}
Moreover \(\lvert\ip vw\rvert\le2/3\) for distinct \(v,w\in\mathcal V\).
\end{lemma}

\begin{proof}
For \(x=(x_1,x_2,x_3)\in U^3\), put \(r_i=\norm{x_i}^2\). The coordinates
of each \(y\in U\) satisfy \(\sum_i y_i^4=\tfrac12(\sum_i y_i^2)^2\).
Using \(\ip{u_i}y=y_i\) and summing over the first nine vectors gives
\[
 \sum_{i,j=1}^3\big((x_1)_i-(x_2)_j\big)^4
  =\tfrac32(r_1^2+r_2^2)+6r_1r_2.
\]
The three cyclic sums yield \(\sum_{v\in\mathcal V}\ip vx^4=3\norm x^4\).
Taking the Hessian in \(x\) and dividing by \(12\) gives the second identity
in \eqref{sm:id6} for \(H=xx\T\). Linearity gives it for every symmetric
\(H\). Taking traces and using \(\norm v^2=4/3\) gives the first identity.
The inner products of distinct vectors are \(1/3\) or \(-2/3\), by the
formula for \(\ip{u_i}{u_j}\).
\end{proof}

In particular, the matrices \(vv\T\) span the symmetric operators.
Indeed, if all \(q_v\) vanish, \eqref{sm:id6} forces \(s=0\) and then \(H=0\).

The next lemma shows that under a trace bound, a volume-preserving
deformation that shortens none of these 27 vectors must be an isometry.

\begin{lemma}\label{sm:rigidity}
Let \(A\) be positive definite and symmetric on \(U^3\), with
\(\det A=1\) and \(\tr A\le 6+\tfrac14\).
If \(v\T Av\ge4/3\) for every \(v\in\mathcal V\), then \(A=I\).
\end{lemma}

\begin{proof}
Write \(H=A-I\), \(s=\tr H\), and \(q_v=v\T Hv\). All \(q_v\) are
nonnegative and \(0\le s\le 1/4\). Equation~\eqref{sm:id6} implies
\(2H+sI\succeq0\), so each eigenvalue of \(H\) is at least \(-s/2\).
Evaluating the same identity on a fixed \(v\in\mathcal V\) gives
\[
 2q_v+\tfrac43s
   =\sum_{w\in\mathcal V}q_w\ip vw^2
   \le \tfrac{16}{9}q_v+\tfrac49(6s-q_v).
\]
Hence \(q_v\le 2s\). Taking the trace after multiplication by \(H\) gives
\[
 2\tr(H^2)+s^2=\sum_{v\in\mathcal V}q_v^2
       \le 2s\sum_{v\in\mathcal V}q_v=12s^2.
\]
For \(x\ge-s/2\), the identity
\[
 x-\log(1+x)=x^2\int_0^1\frac{t}{1+tx}\,dt
              \le\frac{x^2}{2-s}
\]
bounds the logarithm on the entire spectrum. Summing over the eigenvalues
of \(H\), we obtain
\[
  0=\log\det A\ \ge\ s-\frac{\tr(H^2)}{2-s}
              \ \ge\ \frac{s(4-13s)}{4-2s}.
\]
The final expression is positive for \(0<s\le1/4\). Thus \(s=0\), and
the bound on \(\tr(H^2)\) forces \(H=0\).
\end{proof}

\subsection{Completion of the simultaneous bound}

\begin{proof}[Proof of the first assertion of Theorem~\ref{sm:six}]
Normalize \(\vol L=1\) and assume \(h(L),h(L^*)\ge h_0\).
By Lemma~\ref{sm:trace}, \(L\simeq K^{1/2}\Lambda^*\) with
\(\tr K\le12/h_0\). The arithmetic--geometric mean inequality implies
\begin{equation}\label{sm:cut6}
 \Delta(\Lambda)=\det K
 \le\left(\frac{\tr K}{6}\right)^6
 \le\left(\frac2{h_0}\right)^6=\frac{243}{64}.
\end{equation}
Barnes's classification \cite[pp.~235--236]{barnes1957} leaves only
two perfect classes of squared minimum two in this range. Barnes
lists six extreme forms on p.~235. The remaining form
\(\phi_5\) on p.~236 has Gram determinant \(81/16\) after rescaling
to squared minimum two. The two surviving classes are
\(E_6\), of Gram determinant three, and
\(\sqrt{3/2}\,E_6^*\), perfect by Lemma~\ref{sm:frame6} and of Gram
determinant \((3/2)^6/3=243/64\). In the second case equality holds
throughout \eqref{sm:cut6}. Hence \(K\) is scalar and \(L\) is similar
to \(E_6\).

For the first class, take \(\Lambda=E_6\) in the coordinates above
and set \(A=3^{-1/6}K\). Then
\[
 \det A=1,\qquad
 \tr A\le \frac{12}{3^{1/6}h_0}=3^{5/3}<6+\tfrac14 .
\]
For each \(v\in\mathcal V\subset E_6^*\), the image \(K^{1/2}v\)
belongs to an isometric copy of \(L\), so
\[
  v\T Av\ge3^{-1/6}m(L)\ge3^{-1/6}h_0=\frac43 .
\]
Lemma~\ref{sm:rigidity} gives \(A=I\), making \(L\) similar to
\(E_6^*\). In both classes the smaller Hermite invariant is exactly
\(h_0\), as computed above.
\end{proof}

\section{Two sharp inequalities in dimension seven}\label{sec:seven}

In ranks two and three, the same lower bound on the dual minimum
reduces the problem to two perfect forms. The shortest vectors
of \(E_7^*\) let us distinguish the two cases.

\begin{theorem}\label{sm:seven}
For every seven-dimensional lattice \(L\),
\[
 d_2(L)\le 3\left(\frac{\Delta(L)}2\right)^{2/7},\qquad
 d_3(L)\le 4\left(\frac{\Delta(L)}2\right)^{3/7}.
\]
Equality in either inequality holds exactly when \(L\) is similar to
\(E_7\). In particular,
\[
 \gamma_{7,2}=\gamma_{7,5}=\frac{3}{2^{2/7}},\qquad
 \gamma_{7,3}=\gamma_{7,4}=2^{11/7}.
\]
The unique maximizing similarity class for ranks four and five
is that of \(E_7^*\).
\end{theorem}

Chew and Oggier \cite[Conj.~6.2]{chewoggier2026} conjectured that
the rank-two value computed for \(E_7\) by Coulangeon
\cite[Thm.~5.1.1]{coulangeon1996} is optimal. The theorem confirms
their conjecture and shows that the rank-three lower bound of
Sawatani, Watanabe and Okuda \cite[Prop.~3.2]{sawatani2010} is sharp.
Duality gives the complementary ranks.

\subsection{The 28 lines in the dual lattice}

Work in \(U=\mathbf 1^\perp\subset\R^8\), with \(\mathbf 1=(1,\ldots,1)\).
Use the model
\[
 A_7=U\cap\Z^8,\qquad
 g=\tfrac12(1,1,1,1,-1,-1,-1,-1),\qquad
 E=E_7=A_7+\Z g .
\]
This even lattice has Gram determinant \(8/2^2=2\). For a direct
identification, the six roots \(e_i-e_{i+1}\), \(1\le i\le6\), together
with \(-g\) have the \(E_7\) Cartan matrix of determinant two, so they
form a basis. The vectors of squared length two in \(E\) are its roots.

For \(1\le i<j\le8\), put \(v_{ij}=e_i+e_j-\tfrac14\mathbf1\), and write
\(\mathcal V=\{v_{ij}:i<j\}\). These vectors pair integrally with \(E\) and lie outside
\(E\). Their pairwise inner products satisfy
\[
 \ip{v_{ij}}{v_{k\ell}}=|\{i,j\}\cap\{k,\ell\}|-\tfrac12 .
\]
Since \([E^*:E]=2\), we have \(E^*=E\cup(v_{12}+E)\).
Evenness of \(E\) shows that squared lengths in the second coset are
\(3/2\) modulo \(2\). They attain \(3/2\) exactly on \(\pm\mathcal V\).
Indeed, after an overall sign change any member of the coset has the
form \(z-\tfrac14\mathbf1\), with \(z\in\Z^8\) and \(\sum z_i=2\).
Its squared length is \(\norm z^2-1/2\), minimized precisely when two
coordinates are one and the others zero. Thus every nonzero vector of
\(E^*\) outside \(\pm\mathcal V\) is either a root of \(E\) or has squared length
at least \(7/2\).

\begin{lemma}\label{sm:frame7}
For every symmetric operator \(K\) on \(U\), writing \(q(v)=v\T Kv\), we have
\begin{equation}\label{sm:id7}
 \sum_{v\in\mathcal V}vv\T=6I,\qquad
 \sum_{v\in\mathcal V}q(v)vv\T=2K+(\tr K)I.
\end{equation}
For distinct \(v,w\in\mathcal V\), \(\lvert\ip vw\rvert=1/2\).
\end{lemma}
\begin{proof}
The inner products were computed above. The first identity follows
from \(\sum_{i<j}(x_i+x_j)^2=6\norm x^2\) for \(x\in U\).
In the trace inner product, the 28 matrices \(vv\T\) have Gram matrix
\(2I_{28}+\tfrac14 J_{28}\), where \(J_{28}\) is the all-ones matrix.
They therefore form a basis of the 28-dimensional space of symmetric
operators. For \(K=ww\T\) with \(w\in\mathcal V\), the second sum is
\(2ww\T+\tfrac14\sum vv\T=2ww\T+\tfrac32 I\), proving the claim by
linearity.
\end{proof}

Since \(E\) has squared minimum two, the Hermite inequalities in
dimensions two and three give \(d_2(E)\ge3\) and \(d_3(E)\ge4\).
Consecutive difference roots span copies of \(A_2\) and \(A_3\),
giving equality in both cases.

\subsection{The common reduction}

Fix \(k\in\{2,3\}\) and choose a maximizer \(L\) for \(\gamma_{7,k}\),
which exists by \cite[Thm.~3]{rankin1953}. Scale it so that
\(d_k(L)=k+1\). Comparison with \(E\) gives \(\Delta=\Delta(L)\le2\).
Write \(m=m(L)\) and \(m^*=m(L^*)\). We use two six-dimensional lattices.
Projection along a shortest vector gives the first inequality below.
The section perpendicular to a shortest dual vector gives the second.
\[
 k+1\le m\,\gamma_{6,k-1}(\Delta/m)^{(k-1)/6},\qquad
 k+1\le\gamma_{6,k}(\Delta m^*)^{k/6}.
\]
The section has Gram determinant \(\Delta m^*\), since the
parallel layers of \(L\) have spacing \(1/\sqrt{m^*}\). Substituting
\(\gamma_6=(64/3)^{1/6}\),
\(\gamma_{6,2}=3^{2/3}\) \cite[Cor.~3.1]{sawatani2010} and
Theorem~\ref{sm:six}, we get
\begin{equation}\label{sm:min}
 m^*\ge\frac3\Delta,\qquad
 m\ge
 \begin{cases}
 \bigl(3^7/(64\Delta)\bigr)^{1/5}\ge(3/2)^{7/5}>37/21,&k=2,\\[2pt]
 8/(3\sqrt\Delta)\ge4\sqrt2/3,&k=3.
 \end{cases}
\end{equation}
By Lemma~\ref{sm:trace} we may write \(L\simeq K^{1/2}\Lambda^*\).
The dual estimate and the arithmetic--geometric mean inequality imply
\begin{equation}\label{sm:cut7}
 \tr K\le\frac{14\Delta}3\le\frac{28}3,\qquad
 \Delta(\Lambda)=\frac{\det K}{\Delta}
 \le\frac{(\tr K/7)^7}{\Delta}
 \le\frac{2^7\Delta^6}{3^7}\le\frac{8192}{2187}.
\end{equation}

Jaquet-Chiffelle's classification \cite[Fig.~4, p.~53]{jaquet1993} lists
33 perfect classes in dimension seven. At squared minimum two, the first
three Gram determinants in increasing order are
\[
  2,\qquad \frac{8192}{2187},\qquad\frac{243}{64},
\]
each occurring once. The first class is \(E\), since the 28 outer products
of \(e_i-e_j\) for \(i<j\) are independent by their off-diagonal entries
and vanish on \(\mathbf1\). The second is \(\sqrt{4/3}\,E^*\).
Its perfection follows from Lemma~\ref{sm:frame7}, and its Gram
determinant is \((4/3)^7/2\).

If \(\Delta(\Lambda)=8192/2187\), equality holds throughout \eqref{sm:cut7}. Hence
\(\Delta=2\) and \(K\) is scalar. Since \(L\simeq K^{1/2}\Lambda^*\), \(L\) is similar to
\(E_7\), as claimed. It remains to exclude the case \(\Delta(\Lambda)=2\), in
which we may take \(\Lambda=E\) and \(L=K^{1/2}E^*\).

For both ranks, write \(q(z)=z\T Kz\). We must have
\begin{equation}\label{sm:det7}
 \det K=2\Delta\le4.
\end{equation}

\subsection{Rank two and a common deformation}

\begin{lemma}\label{sm:root}
For every root \(r\) of \(E\), there is an orthonormal basis
\(u_1,\ldots,u_6\) of \(r^\perp\) in \(U\) such that
\(r/2+u_i\in E^*\) for each \(i\).
\end{lemma}
\begin{proof}
For \(v\in\mathcal V\), the pairing \(\ip rv\) is integral and \(|\ip rv|\le\sqrt3\), so its square is zero
or one. The first identity of \eqref{sm:id7} gives
\[
 \sum_{v\in\mathcal V}\ip rv^2=6\norm r^2=12.
\]
Hence exactly twelve of the lines have nonzero pairing.
Orient their representatives \(v\) so that \(\ip rv=1\). The involution
\(v\mapsto r-v\) preserves these twelve vectors, since \(r-v\) has squared
length \(3/2\) and pairs to one with \(r\). There is no fixed point, since \(\norm{r/2}^2=1/2\), so it gives six pairs. Choose one
\(v\) per pair and set \(u=v-r/2\). These are unit vectors in \(r^\perp\).
For two choices the inner product is \(\ip vw-1/2\), hence zero or
\(-1\). The latter would put the two choices in the same pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sm:seven} for rank two]
Choose a Gauss-reduced basis \(x,y\) of any least-area sublattice.
With \(a=\norm x^2\le b=\norm y^2\), we have
\(ab-\ip xy^2=3\) and \(2|\ip xy|\le a\). Thus \(m\le a\le2\), and
\begin{equation}\label{sm:short}
 b\le\frac3a+\frac a4<\frac{63}{37}+\frac{37}{84}<\frac{13}{6},
\end{equation}
since \(a\mapsto 3/a+a/4\) decreases on \([37/21,2]\) and \eqref{sm:min} gives \(m>37/21\). We use this bound to identify
the possible basis vectors in \(L\).

We claim that every nonzero \(z\in E^*\) with \(q(z)<13/6\)
belongs to \(\pm\mathcal V\).
Since \(q(v)\ge m\) for \(v\in\mathcal V\), the two identities in \eqref{sm:id7}
give \(2K+(\tr K)I\succeq6mI\). By \eqref{sm:min} and \eqref{sm:cut7},
\[
 \lambda_{\min}(K)\ge 3m-\tfrac12\tr K
 > 3\cdot\frac{37}{21}-\frac{14}{3}=\frac{13}{21}.
\]
Thus \(\norm z^2\ge7/2\) implies \(q(z)>13/6\).

Let \(r\) be a root and write \(\rho=q(r)\). For each \(u_i\) in
Lemma~\ref{sm:root}, the images of \(r\) and \(r/2+u_i\) generate a
rank-two sublattice of \(L\). Subtracting half of the first vector from the
second preserves area. Hence
\[
 3\le \rho\,q(u_i)-(r\T Ku_i)^2\le \rho\,q(u_i),
 \qquad
 \tr K=\frac{\rho}{2}+\sum_{i=1}^6q(u_i)\ge\frac{\rho}{2}+\frac{18}{\rho}.
\]
For \(0<\rho\le13/6\) the last expression decreases with \(\rho\), so it is at least
\(13/12+108/13=1465/156>28/3\), contradicting \eqref{sm:cut7}.
This proves the claim by the squared lengths listed above.

By \eqref{sm:short}, every least-area sublattice \(M\) of \(L\) has a
basis whose inverse images under \(K^{1/2}\) are two independent vectors
in \(\pm\mathcal V\). Their squared area is \((3/2)^2-(1/2)^2=2\).
Set \(T=K^{-1/2}\). For every such \(M\) we have
\[
 \frac{\Delta(TM)}{\Delta(TL)^{2/7}}
  =\frac{2}{(1/2)^{2/7}}=2^{9/7}
  <\frac{3}{2^{2/7}}\le\gamma_{7,2}(L),
\]
where the strict inequality is \(2^{11}<3^7\).

We recall Li's convexity argument \cite[Lemma~2.2]{li2026}.
Along \(L_t=T^tL\), the normalized squared area of \(T^tM\) is convex
in \(t\). In an orthonormal eigenbasis of \(T\), Cauchy--Binet expresses
the numerator as a sum of exponentials with nonnegative coefficients,
and the denominator is a positive constant times one exponential.
Since the value at \(1\) is smaller than at \(0\), each such function
is strictly larger than its value at \(0\) for \(t<0\).

For small \(|t|\), only finitely many basis wedges can attain the
minimum, since \(\bigwedge^2 L\) is discrete and the inverse deformations
are uniformly bounded. By continuity, the wedges that minimize at \(0\)
include all minimizers sufficiently near \(0\). For small negative \(t\),
each of these wedges has larger normalized squared area. Hence
\(\gamma_{7,2}(L_t)\) exceeds the maximum, a contradiction.
\end{proof}

\subsection{Rank three and three determinant evaluations}

For \(k=3\), every \(v\in\mathcal V\) satisfies \(q_v=q(v)\ge4\sqrt2/3\)
by \eqref{sm:min}. To bound these numbers from above we average a
rank-three constraint over a stabilizer.

\begin{lemma}\label{sm:cap}
For every \(v\in\mathcal V\), we have \(q_v<33/8\).
\end{lemma}
\begin{proof}
By relabeling coordinates take \(w=v_{12}\).
Average \(R\T KR\) over the finite group of orthogonal automorphisms
\(R\) of \(E_7\) fixing \(w\). Denote the average by \(\overline K\) and
orthogonal projection onto \(\R w\) by \(P\). Then
\[
 \overline K=a(I-P)+bP,\qquad b=\tfrac23q_w,\qquad
 6a+b=\tr K\le28/3.
\]
Indeed, the subgroup permuting the first two and last six coordinates
separately forces scalar blocks on \(\R w\), \(\R(e_1-e_2)\), and the
sum-zero space of the last six coordinates. Reflection in the root
\(\tfrac12(1,-1,1,1,1,-1,-1,-1)\) fixes \(w\) and sends \(e_1-e_2\)
to a vector with nonzero components in both of the latter blocks.
Their scalars must therefore agree.

Let \(X=[v_{13},v_{24},v_{56}]\). Each \(RX\) is an independent triple
in \(E_7^*\), so \(\det(X\T R\T KRX)\ge4\). By concavity of \(\log\det\)
on positive definite matrices, \(\det(X\T\overline KX)\ge4\).
Here \(G=X\T X=2I_3-J_3/2\) has determinant two and inverse
\((I_3+J_3)/2\). Since \(X\T w=(1,1,-1)\T/2\),
\(\norm{XG^{-1}X\T w}^2/\norm w^2=1/3\). The rank-one determinant
formula gives
\[
 2\le\frac{\det(X\T\overline K X)}{\det G}
   =\frac{a^2(2a+b)}{3}
   \le\frac{(28/3-b)^2(28/3+2b)}{324}.
\]
The last expression decreases for \(0<b<28/3\) and is less than two
at \(b=11/4\). Thus \(q_w=3b/2<33/8\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sm:seven} for rank three]
Set \(x_v=q_v-49/26\) and \(D=\sum_v x_v\).
Since \(49/26<4\sqrt2/3\), the lemma and \eqref{sm:id7} give
\[
 0\le x_v\le9/4,\qquad D=6\tr K-28\cdot49/26\le42/13<13/4.
\]
Equation~\eqref{sm:id7} reconstructs \(K\) as the affine function
\[
 K=uI+\tfrac12\sum_v x_v vv\T,\qquad u=49/39-D/12.
\]
Since \(u\ge49/39-13/48>0\), the matrix is positive definite on the
larger polytope \(0\le x_v\le9/4\), \(D\le13/4\).
By concavity, \(\log\det K\) attains its minimum at a vertex.
At a vertex, at most one coordinate lies strictly between its bounds,
since two such coordinates could be perturbed in opposite directions.
If there is one, the sum constraint must be tight, so \(D=13/4\).
Thus, up to zeros and permutation, the coordinates
\((x,y)\) are \((0,0),(9/4,0),(9/4,1)\).
For two distinct representatives the squared area is two. The determinant
lemma for a sum of two rank-one matrices therefore gives
\[
 \det K=u^5\bigl(u^2+\tfrac34(x+y)u+\tfrac12xy\bigr).
\]
The expression increases with \(u>0\). Substituting the rational lower
bounds in the second row gives the strict bounds in the third.
\[
 \begin{array}{c|ccc}
 (x,y)&(0,0)&(9/4,0)&(9/4,1)\\ \hline
 u>&5/4&16/15&49/50\\
 \det K>&119/25&81/20&101/25
 \end{array}
\]
Every vertex gives \(\det K>4\), contradicting \eqref{sm:det7}.
\end{proof}

\section{Improved bounds in dimension nine}\label{sec:nine}

Chew and Oggier \cite[Props.~5.15--5.16]{chewoggier2026} give
\(3\le\gamma_{9,2}\le 3\cdot2^{1/4}\) and
\(4\le\gamma_{9,3}\le 2^{19/8}\). We improve both upper bounds by
comparing a projection along a shortest vector with a section
perpendicular to a shortest dual vector. In rank four, \(\Lambda_9\)
even fails to be locally maximal. We prove this and give new bounds
in Sections~\ref{nine:four-start}--\ref{nine:four-upper}.

\begin{theorem}\label{nine:bounds}
In dimension nine,
\[
 3\le\gamma_{9,2}<17/5,\qquad 4\le\gamma_{9,3}<19/4.
\]
The lattice \(\Lambda_9\) realizes the two lower bounds and is a strict
local maximizer of both invariants up to similarity.
\end{theorem}

We use the eight- and nine-dimensional perfect-form classifications
\cite{dutour2007,dutourwoerden}, together with Mehra's computer-assisted
estimate for the Berg\'e--Martinet constant \cite[Prop.~8.7]{mehra2026},
\begin{equation}\label{nine:mehra}
 \sqrt{m(L)m(L^*)}\le\gamma'_9\le46/25 .
\end{equation}
Without \eqref{nine:mehra}, the projection estimates alone give
\begin{equation}\label{nine:indep}
 \gamma_{9,2}<(2^{15}/1.47)^{1/8}<3.496,\qquad
 \gamma_{9,3}<600^{1/4}<4.95.
\end{equation}
All terminating decimals in the proof denote exact rationals.

Write \(\mathbf 1\) for the vector of ones in the ambient coordinate
space. For the lower bounds take
\[
 D_n=\{z\in\Z^n:\textstyle\sum_i z_i\in2\Z\},\qquad
 E=E_8=D_8\cup(D_8+\tfrac12\mathbf 1),\qquad
 \Lambda_9=(E,0)+\Z(e_1,1).
\]
Here \(E\) is even and self-dual. Since \(\operatorname{dist}(e_1,E)=1\),
the lattice \(\Lambda_9\) has determinant one and squared minimum two.
The Hermite inequalities in dimensions two and three give
\(d_2(\Lambda_9)\ge3\) and \(d_3(\Lambda_9)\ge4\).
Equality holds on \(A_2\) and \(D_3\), respectively, inside
\(D_9\subset\Lambda_9\).

\subsection{Spectral constraints from the roots of \(E_8\)}\label{nine:root}
Write \(H[v]=v\T Hv\) for a symmetric form. Fix the simple roots
\[
 \alpha_1=e_1+e_2,\qquad
 \alpha_2=\tfrac12(e_1-e_2-\cdots-e_7+e_8),\qquad
 \alpha_i=e_{i-1}-e_{i-2}\quad(3\le i\le8)
\]
and their dual basis \((\omega_i)\). The diagram consists of the chain
\(2,3,\ldots,8\) with node \(1\) attached to \(4\).

\begin{lemma}\label{nine:spectral}
Suppose \(\tr H=1\) and \(H[r]\ge0\) for every root \(r\) of \(E\).
Write the eigenvalues of the form as \(f_1\le\cdots\le f_8\) and put \(b_i=1+4f_i\). Then
\[
 0<b_i\le6,\qquad \sum_i b_i=12,\quad \sum_i b_i^{-1}\le12,\qquad
 f_1>-.22,\quad f_1+f_2>-.39 .
\]
\end{lemma}

\begin{proof}
The roots consist of the 112 vectors \(\pm e_i\pm e_j\) in the standard
orthonormal basis and the 128 half-sign vectors with an even number of minus
signs. Expanding gives \(\sum_r\ip rx^6=30\norm x^6\). Indeed the coefficients
of \(x_i^6,x_i^4x_j^2,x_i^2x_j^2x_k^2\) are \(30,90,180\), respectively.
For \(u=r/\sqrt2\) chosen uniformly, the sixth moment is therefore
the spherical one, and contraction gives the corresponding second and fourth moments. In the eigenbasis of \(H\), with \(A=\operatorname{diag}(d_i)\),
polarization gives
\[
 0\le960\,\mathbb E\bigl(H[u]A[u]^2\bigr)
   =2\sum_i b_i d_i^2+\Big(\sum_i d_i\Big)\Big(\sum_i b_i d_i\Big).
\]
In fact the right side expands to
\(2\tr(A^2)+(\tr A)^2+8\tr(HA^2)+4\tr(HA)\tr A\).
Taking a single \(d_i=1\) gives \(b_i\ge0\). A zero diagonal entry would
force its entire row to vanish, contradicting \(\sum b_i=12\). Change
variables to \(\sqrt{b_i}d_i\). The least eigenvalue is
\(2+(8-\sqrt{12\sum_i1/b_i})/2\), proving the reciprocal bound.
Cauchy--Schwarz gives \(k^2/B+(8-k)^2/(12-B)\le12\) for
\(B=b_1+\cdots+b_k\). For \(k=1,2\) this gives the asserted lower bounds.

For the upper bound put
\(w=\omega_1+2\omega_2+4\omega_8\). Inverting the Cartan matrix gives
\[
 (\norm{\omega_i}^2)_i=(8,4,14,30,20,12,6,2),\quad
 (\ip{w}{\omega_i})_i=(30,21,40,59,48,37,26,15).
\]
Thus \(\norm w^2=132\), and every \(q_i=\omega_i/\norm{\omega_i}\) makes
cosine at least \(\sqrt{5/6}\) with \(w\). Also \(H[q_i]\le1\).
Indeed the other seven simple roots generate a root system spanning
\(q_i^\perp\). In each irreducible component the sum of the root outer
products is a positive multiple of the identity by reflection invariance,
so the complementary trace is nonnegative.

Use a Weyl symmetry to place a unit top eigenvector \(p\) in the closed
dominant chamber, conjugating \(H\) accordingly. Then \(p=\sum_i c_iq_i\)
with \(c_i\ge0\). Pairing with \(w/\norm w\) gives \(\sum c_i\le\sqrt{6/5}\).
Pairing with \(p\) gives some \(\ip p{q_i}\ge\sqrt{5/6}\).
Hence \(1\ge H[q_i]\ge(5f_8+f_1)/6\), so \(f_8<1.25\).
\end{proof}

The same chamber calculation gives a useful estimate for the Voronoi
cell of \(E\). If \(w\) belongs to the cell of zero,
then some root \(r\) satisfies
\begin{equation}\label{nine:hole}
 \norm w\le\ip wr\le1 .
\end{equation}
Indeed move \(w=\sum_i c_i\omega_i\) into the dominant chamber, with
\(c_i\ge0\). The last fundamental weight \(\omega_8\) is a root by
unimodularity and its norm. Inverting the same Cartan matrix gives
\[
 \big(\ip{\omega_i}{\omega_8}\big)_i=(3,2,4,6,5,4,3,2)
 \ \ge\ \big(\norm{\omega_i}\big)_i
\]
entrywise. The triangle inequality gives the first inequality
in \eqref{nine:hole} and the Voronoi condition gives the second.
In the dominant chamber the root in \eqref{nine:hole} can thus be taken to be
\(\rho=\omega_8\).

\subsection{A determinant estimate near \(E_8\)}\label{nine:near}
\begin{lemma}\label{nine:stable}
Let \(M\) have rank eight, \(m(M)\ge2\), and \(\Delta(M)\le1.50\).
In suitable Euclidean coordinates
\(M=(I+tH)^{1/2}E\), where \(H\) satisfies Lemma~\ref{nine:spectral} and
\(t\ge0\). Each column bounds the deformation parameter in these coordinates.
\[
\begin{array}{c|cccc}
\text{If }\Delta(M)\le &1.30&1.40&1.47&1.50\\ \hline
\text{then }t< &.45&.60&.70&.80
\end{array}
\]
\end{lemma}

\begin{proof}
Among eight-dimensional perfect lattices of squared minimum two,
only \(E_8\) has Gram determinant below \(9/4\). Indeed, the complete
classification \cite[Thm.~1.1]{dutour2007} places the Barnes lattice
second in density \cite[\S1, p.~6]{batut2012}. It contains a copy of
\(A_8\) of the same minimum with index two, so its Gram determinant
is \(9/2^2=9/4\).

Start with a Gram form \(Q\) for \(M\), subject to \(Q[z]\ge2\) for nonzero
integral \(z\). If the matrices \(zz\T\) for the active constraints do not
span the symmetric matrices, choose a nonzero direction \(A\) orthogonal
to their span, with sign chosen so that \(\tr(Q^{-1}A)\le0\).
Along \(Q+sA\), \(s\ge0\), the log determinant is nonincreasing by
concavity. Move until a new constraint becomes active.
This happens before singularity, since \(A\) has a negative direction
and every feasible positive form has determinant at least one by
\(\gamma_8=2\). Locally only finitely many constraints matter.
The span grows at every step, so the path ends at a perfect form.

Now traverse the path in reverse, using the coordinates of the endpoint
\(E\) throughout. Each form \(I+U\) along the path satisfies \(U[r]\ge0\)
on the roots. Their second moment gives \(\tr U\ge0\), and their fourth gives
\(U=0\) if \(\tr U=0\). Thus \(U=tH\) as stated, using \(H=I/8\) at zero.
It suffices to bound \(\det(I+tH)\) from below at each threshold, since
the trace excess varies continuously from zero.

Fix one of the four thresholds \(t\), put \(c=t/(4-t)\), and minimize
\(\sum_i\log(1+cb_i)\) under \(0<b_i\le6,\ \sum b_i=12,\ \sum 1/b_i\le12\).
Here \(1+t(b_i-1)/4=(1-t/4)(1+cb_i)\), so this minimizes the
logarithm of the determinant. The feasible set is compact, and at most
one entry equals six. If the reciprocal constraint were slack, we could
perturb two free entries in opposite directions, contradicting strict
concavity at a minimum. The free entries cannot all coincide, so the
gradients of the two equalities on these entries are independent.

The multiplier equations give
\(\phi(x)=x^2(c/(1+cx)-\lambda)=\mu\) on the free entries, for a
reciprocal multiplier \(\mu\ge0\). Since
\(\phi'(x)/x=c(2+cx)/(1+cx)^2-2\lambda\) is strictly decreasing, there
are two free values. The larger value \(v\) occurs once, since \(\phi'(v)<0\).
Otherwise the variation \((1,-1)\) on two such entries is tangent
to both equalities. Independence of the gradients gives a smooth
feasible curve with this tangent by the implicit function theorem,
keeping any cap entry fixed. The second variation of the Lagrangian
is \(2\phi'(v)/v^2<0\), impossible at a minimum.

Without a cap entry the equations give \(v=4+\sqrt{15}>6\). With one,
the entries are \(6,v,u,\ldots,u\), where \(v=(108+6\sqrt{253})/71>2.865\)
and \(u=1-v/6>.5224\). Substituting these lower bounds in
\(\prod_i(1+t(b_i-1)/4)\) gives, respectively, values exceeding
\(1.35,1.43,1.47,1.50\). This proves all four implications.
\end{proof}

\subsection{Lifted triangles in the rank-two problem}\label{nine:two-p}

Suppose that \(\Delta(L)=1\) and \(g=d_2(L)\ge17/5\). Take shortest vectors
\(x\in L\) and \(y\in L^*\), with \(a=\norm x^2\) and \(b=\norm y^2\).
Write \(\pi_x\) for orthogonal projection onto \(x^\perp\) and set
\[
 P=\sqrt{2a/g}\,\pi_x L,\quad S=(3/g)^{1/4}(L\cap y^\perp),\quad
 D=\Delta(S),\quad T=\sqrt D\,S^* .
\]
Both \(P\) and \(T\) have squared minimum at least two. For \(P\) this follows
by adjoining \(x\) to a lift of any nonzero projected vector. For \(T\),
every primitive \(z\in S^*\) gives a section of \(S\) with determinant
\(D\norm z^2\) and squared minimum area at least three. Theorem~\ref{sm:seven}
forces \(D\norm z^2\ge2\). As in Section~\ref{sec:tools}, the determinant formula follows from the
layer spacing \(1/\norm z\). Similarly,
\begin{equation}\label{nine:basic9}
 \Delta(P)=2^8 a^7/g^8,\qquad D=b(3/g)^4,\qquad \Delta(T)=D^7 .
\end{equation}
We will show separately that \(\Delta(P)>1.47\) and \(\Delta(T)>1.50\).
Multiplying these inequalities will contradict the bound on \(ab\).

Assume \(\Delta(P)\le1.47\) and use Lemma~\ref{nine:stable} for \(P\).
Write \(\tau=g/a\). The unscaled projection \(\pi_x L\) is the lattice
\(E\) equipped with the quadratic form \((\tau/2)(I+tH)\).

Work in \(\mathbf 1^\perp\subset\R^9\) and put \(p_i=e_i-\mathbf 1/9\) for the
nine coordinate vectors \(e_i\). A model of \(E\) is
\[
 A_8+\Z(p_1+p_2+p_3),\qquad A_8=\mathbf 1^\perp\cap\Z^9 .
\]
Indeed the extension contains \(A_8\) with index three, so its determinant is \(9/3^2=1\).
The seven successive differences \(p_i-p_{i+1}\), \(1\le i\le7\), and
\(-p_1-p_2-p_3\) have the \(E_8\) Cartan matrix. In particular all
differences \(p_i-p_j\) and all sums of three distinct \(p_i\) are roots.

Lift the projected points corresponding to \(p_i-p_1\) to \(L\).
Their heights in units of \(x\) are well defined modulo one. Order the
nine heights around the circle and let \(u_i\ge0\) be their consecutive
gaps, including the last gap back to the start. Then \(\sum u_i=1\).

For any three consecutive points with index set \(J\), take lifts with
successive height differences \(u,v\) equal to the two corresponding gaps.
The three edges are lattice vectors and two edges from one vertex span
a parallelogram of squared area at least \(g\). Thus their three squared
lengths sum to at least \(2\sqrt{3g}\). Indeed for the two-edge Gram
matrix \(G\) the sum equals \(\tr(G B)\) with
\(B=\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)\),
so the assertion follows by AM--GM. Put \(c=2\sqrt{3g}-3\tau\).
Since the edges project to roots, we obtain
\[
 \frac{\tau t}{2}\sum_{\{i,j\}\subset J}H[p_i-p_j]
 \ \ge\ \max\{0,c-2a(u^2+uv+v^2)\}
 \ \ge\ c-\sqrt{2ac}\,(u+v).
\]
Here \(c>0\) since \(\tau^7=256/(g\Delta(P))\le256/3.4\). The last step uses
\(\min(c,2az^2)\le\sqrt{2ac}\,z\) for \(z\ge0\).

The sum of any three distinct \(p_i\) is also a root. Hence
\[
 \sum_{\{i,j\}\subset J}H[p_i-p_j]
  =3\sum_{i\in J}H[p_i]-H\Big[\sum_{i\in J}p_i\Big]
  \le3\sum_{i\in J}H[p_i].
\]
Each point occurs three times, each gap twice, and \(\sum_i p_ip_i\T=I\)
on \(\mathbf 1^\perp\). Summing over the nine triples and using \(a\le2\)
by \cite[Cor.~1]{dutourwoerden} gives
\[
 t\ge\frac2\tau\left(c-\frac29\sqrt{2ac}\right)
 \ge\frac2\tau\left(c-\frac49\sqrt c\right).
\]
Since \(\tau^7=256/(g\Delta(P))\) and \(g\ge3.4\), direct substitution
gives the following successive implications.
\[
\begin{array}{c|ccc|c}
 \Delta(P)\ge & \tau< &c>&t>&\text{Lemma~\ref{nine:stable} implies}\\ \hline
 1    &1.854&.825&.45&\Delta(P)>1.30\\
 1.30 &1.786&1.029&.60&\Delta(P)>1.40\\
 1.40 &1.767&1.086&.70&\Delta(P)>1.47
\end{array}
\]
The first row uses \(\gamma_8=2\). Each conclusion supplies the next
hypothesis, and the final row contradicts our assumption.

\subsection{The dual section in the rank-two problem}\label{nine:two-s}

Suppose that \(\Delta(T)=D^7\le1.50\). Since \(T=\sqrt D\,S^*\) and
\(E=E^*\), Lemma~\ref{nine:stable} identifies \(S\) with \(K^{1/2}E\), where
\[
 K=D(I+tH)^{-1},\qquad 0\le t<.80 .
\]
The scaled lattice \(L'=(3/g)^{1/4}L\) consists of translates of \(S\)
with layer spacing \(h\) satisfying
\(D h^2=\Delta(L')=(3/g)^{9/2}\).
By changing a representative in the first layer, we may write it as
\((K^{1/2}w,h)\) with \(w\) in the Euclidean Voronoi cell of \(E\).
Take \(r\) from \eqref{nine:hole}. Then
\[
 \norm{w\wedge r}^2=2\norm w^2-\ip wr^2\le1 .
\]
Let \(k_1\ge k_2\) be the two largest eigenvalues of \(K\). The squared area
spanned by this lift and \((K^{1/2}r,0)\) is at most
\(k_1k_2+2h^2k_1\), by the action of \(K^{1/2}\) on the second exterior
power. It is at least three by our scaling. But Lemma~\ref{nine:spectral} gives
\[
 3\le k_1k_2+2h^2k_1
 \le\frac{D^2}{(1-.22t)(1-.17t)}
        +\frac{2(3/g)^{9/2}}{1-.22t}<2.96 ,
\]
using \(D\le1.50^{1/7}\). For the product bound,
\(f_1\ge-.22,\ f_2\ge f_1,\ f_1+f_2\ge-.39\) imply that
\((1+tf_1)(1+tf_2)\) is minimized under these constraints at
\((-.22,-.17)\). This follows by fixing the sum and maximizing the
difference. The contradiction proves the claim.

From \eqref{nine:basic9} and \(a\le2\) alone,
\(1.47<\Delta(P)\le2^{15}/g^8\), giving the first estimate
of \eqref{nine:indep} whenever \(g\ge17/5\), and trivially for smaller \(g\). For the sharper bound, \eqref{nine:mehra} gives \(\sqrt{ab}\le46/25\). Consequently
\[
 2.205 < \Delta(P)\Delta(T)
  =\frac{2^8 3^{28}(ab)^7}{g^{36}}
 \le\frac{2^8 3^{28}(46/25)^{14}}{(17/5)^{36}}<2.198 .
\]
This contradiction excludes \(g\ge17/5\). Both upper bounds are strict
for the constant itself, since the supremum is attained
\cite[Thm.~3]{rankin1953}.

\subsection{A metric and its inverse in the rank-three problem}\label{nine:three}

Suppose \(\Delta(L)=1\) and \(g=d_3(L)\ge19/4\). Write
\(a=m(L)\), \(b=m(L^*)\) and take shortest vectors \(x\in L,\ y\in L^*\).
Let \(\pi_x\) denote orthogonal projection onto \(x^\perp\). Put
\[
 P=(3a/g)^{1/4}\pi_x L,\qquad
 S=(4/g)^{1/6}(L\cap y^\perp),\qquad
 D_P=\frac{81a^3}{g^4},\quad D_S=b(4/g)^{8/3}.
\]
The last two quantities are the Gram determinants of \(P,S\), since
\(\Delta(\pi_xL)=1/a\) and the layers perpendicular to \(y\) have spacing
\(1/\sqrt b\). Adjoining \(x\) to two lifted vectors gives \(d_2(P)\ge3\),
and \(d_3(S)\ge4\) by inclusion.

We will prove \(D_P>1.08\) and \(D_S>1.131\). The first bound gives
\(g^4<648/1.08\) since \(a\le2\) \cite[Cor.~1]{dutourwoerden}. Combining
the two bounds leads to the contradiction
\[
 \begin{aligned}
 1.08^{1/3}\cdot1.131 < D_P^{1/3}D_S
 &=\frac{3^{4/3}4^{8/3}ab}{g^4}\\
 &\le\frac{3^{4/3}4^{8/3}(46/25)^2}{(19/4)^4}
 <1.08^{1/3}\cdot1.1308 .
 \end{aligned}
\]
Here the penultimate inequality uses \eqref{nine:mehra}.
Rankin's attainment theorem \cite[Thm.~3]{rankin1953} gives strict bounds
for the supremum.

For \(M=P\) or \(S\), put \(D=\Delta(M)\). We have
\begin{equation}\label{nine:min-dual}
 m(M^*)\ge2/D,\qquad D\ge1.
\end{equation}
In fact each primitive \(z\in M^*\) defines a seven-dimensional section
of Gram determinant \(D\norm z^2\). If \(M=P\), its minimum squared
area is at least three. If \(M=S\), its minimum squared three-volume is
at least four. The bounds of Theorem~\ref{sm:seven} force \(D\norm z^2\ge2\)
in either case. Applying \(\gamma_8=2\) to \(M^*\) gives \(D\ge1\).

Under the respective hypotheses \(D_P\le1.08\) or \(D_S\le1.131\),
we will realize \(M\) as \(K^{1/2}E\) by applying Lemma~\ref{sm:trace}
to \(M\) or \(M^*\). In these coordinates set
\begin{equation}\label{nine:notation}
 Y=DK^{-1},\quad h=\tr K/8=1+H,\quad j=\tr Y/8=1+J,\quad
 \delta=\tfrac18\log D .
\end{equation}
Here \(H\) denotes a scalar. The lattice \(Y^{1/2}E\) is isometric to \(\sqrt D\,M^*\).
In particular \(Y[u]\ge1\) for every unit root \(u=\xi/\sqrt2\) of \(E\),
where \(Y[u]=u\T Yu\) and \(\xi\) has squared length two.
By AM--GM, \(H\ge D^{1/8}-1\) and \(J\ge D^{7/8}-1\).

\begin{lemma}\label{nine:sim}
Use \eqref{nine:notation} and suppose \(K[u]\ge r\) and \(Y[u]\ge1\) on all
unit roots. Put \(A=h-r\), \(B=j-1\). Then \(A,B\ge0\) and
\begin{equation}\label{nine:eigen}
 \lambda_{\min}(K)\ge r-1.76A,\qquad
 \lambda_{\min}(Y)\ge1-1.76B .
\end{equation}
If \(\alpha=r-2A>0\) and \(\beta=1-2B>0\), then
\begin{equation}\label{nine:jensen}
 hj-D\le5(h-r)(j-1).
\end{equation}
\end{lemma}
\begin{proof}
The second moments of the roots give \(A,B\ge0\).
If either vanishes, the corresponding shifted form vanishes on all
roots and hence vanishes identically by the fourth moment. Both
matrices are then scalar and the assertions follow.

Apply Lemma~\ref{nine:spectral} to \((K-rI)/(8A)\) and \((Y-I)/(8B)\).
This proves \eqref{nine:eigen}. For paired eigenvalues \(X\) and \(D/X\), with expectation
uniform over the eight indices, the reciprocal bounds become
\[
 \mathbb E\frac1{X-\alpha}\le\frac3{4A},\qquad
 \mathbb E\frac1{D/X-\beta}\le\frac3{4B}.
\]
Set \(Z_0=\beta X+\alpha D/X\). The following identity has positive
denominators and its right side is convex in \(Z_0\), since \(D>\alpha\beta\).
\[
 \frac{\alpha}{X-\alpha}+\frac{\beta}{D/X-\beta}
 =\frac{Z_0-2\alpha\beta}{D+\alpha\beta-Z_0}.
\]
Since \(h=\alpha+3A\) and \(j=\beta+3B\), taking expectations
and applying Jensen's inequality gives
\[
 \frac{3(\beta A+\alpha B)}{D-hj+9AB}
 \le \frac{3(\beta A+\alpha B)}{4AB}.
\]
Cancelling gives \eqref{nine:jensen}.
\end{proof}

We also use the elementary comparison, for \(0<m\le1\le N\) enclosing
the spectrum of \(K\),
\begin{equation}\label{nine:logs}
 (H-\delta)/N\le j/D-1+\delta\le(H-\delta)/m .
\end{equation}
Indeed \(x^{-1}-1+\log x\) and \(x-1-\log x\) vanish at one and their
derivatives have ratio \(1/x\). Integrate and average over the eigenvalues.

\subsection{Controlling the trace on the projection}\label{nine:three-p}

Suppose \(D=D_P\le1.08\). Applying Lemma~\ref{sm:trace} to \(P\) and
using \eqref{nine:min-dual}, we have \(\tr K\le8D\). By AM--GM
\(\Delta(\Lambda)\le D^7<9/4\), so \(\Lambda=E\) up to isometry
by the census used in Lemma~\ref{nine:stable}.
Use \eqref{nine:notation} for \(P=K^{1/2}E\) and put \(p=D-1\).
In particular \(0\le H\le p\).

For any \(A_2\) plane of \(E\) spanned by two roots with inner product
one, the restriction of \(K\) to the plane in orthonormal coordinates
has determinant at least one, by \(d_2(P)\ge3\). Thus its trace is at
least two. The average of the projectors of the \(A_2\) planes through
a fixed unit root \(u\) is
\[
 uu\T+\tfrac17(I-uu\T).
\]
Indeed the reflections in the perpendicular \(E_7\) roots permute these
planes and act irreducibly on \(u^\perp\). Equivalently, for
\(\sqrt2u=e_1-e_2\) the perpendicular roots include \(e_1+e_2\), the
\(D_6\) roots on the last six coordinates and \(\mathbf 1/2\), which connects
these orthogonal components. Root transitivity gives the general case.
Averaging the trace therefore gives \(6K[u]+8h\ge14\), or
\[
 K[u]\ge r=1-\tfrac43H .
\]

We have \(r-2(h-r)=1-6H>0\). By \eqref{nine:eigen}, independently
of the sign of \(\beta\), we have
\(\lambda_{\min}(K)\ge1-5.44H>.56\).
Equation~\eqref{nine:logs} gives
\(j\le D(1+H/.56)<1.5\). Thus \(\beta>0\), and \eqref{nine:jensen} becomes
\[
 H+J-\tfrac{32}3HJ\le p .
\]
Since \(H\le p\le.08<3/32\), this implies
\(J\le(p-H)/(1-32H/3)\le p\).
Consequently \(\lambda_{\max}(K)\le D/(1-1.76J)\).
The left inequality in \eqref{nine:logs} now yields
\[
 J\ge p-D\delta+(1-1.76J)(H-\delta).
\]
Combining the last two inequalities gives
\[
 \big(2-(32/3+1.76)J\big)H\le (D+1-1.76J)\delta\le2\delta,
\]
where \(J\ge D^{7/8}-1\ge .86p\). It follows that
\begin{equation}\label{nine:Hbound}
 H\le\frac{\log D}{4(2-(32/3+1.76)(D-1))}
 <\begin{cases}
 .015 & (1\le D\le1.07),\\
 .0192 &(1.07\le D\le1.08).
 \end{cases}
\end{equation}
These estimates can be checked from
\(\log(1+p)\le p-p^2/2+p^3/3\). They control the sum of the edge
lengths used next.

\subsection{Lifted tetrahedra}\label{nine:tetra}

Write \(\sigma=\sqrt{g/(3a)}=(3/(gD))^{1/6}\). The unscaled projection
\(\pi_x L\) thus has metric \(\sigma K\) on \(E\).
Use the model of \(E\) in \(\mathbf 1^\perp\subset\R^9\) from
Section~\ref{nine:two-p} with \(p_i=e_i-\mathbf 1/9\).

Lift the nine points corresponding to \(p_i-p_1\) into \(L\). Their heights
in units of \(x\) are defined modulo one. Order their labels cyclically by
height, allowing ties. For each edge define
\[
 d_{ij}=K[p_i-p_j]-2 .
\]
For every triangle the three \(d_{ij}\) sum to a nonnegative number.
Indeed, the three edge outer products sum to three times the projector
onto an \(A_2\) plane. By Section~\ref{nine:three-p} the \(K\)-trace on that
plane is at least two. For any four labels, summing over the four triangles
counts each edge twice, so the sum over the six edges is also nonnegative.

Consider each of the nine cyclic windows \(I\) of four consecutive labels.
Choose lifts with successive gaps \(u,v,w\) along the circle and write \(W\)
for the sum of their six squared height differences in units of \(x\).
By the triangle inequality in \(\R^6\),
\(\sqrt W\le\sqrt3\,u+2v+\sqrt3\,w\), since the gaps occur in three,
four and three differences. For the Gram matrix \(G\) of the three edges
from the first vertex, \(\det G\ge g\). The sum of all six squared lengths is
\[
 \tr(G(4I_3-\mathbf 1\mathbf 1\T))\ge3(16g)^{1/3}=12(g/4)^{1/3}
\]
by AM--GM. Put \(c=12((g/4)^{1/3}-\sigma)>0\). Subtracting the vertical
contribution \(aW\) gives
\[
 \sigma\sum_{\{i,j\}\subset I}d_{ij}\ge\max(0,c-aW)
 \ge c-\sqrt{ac}\,(\sqrt3\,u+2v+\sqrt3\,w).
\]

Each edge of cyclic distance \(1,2,3,4\) occurs in \(3,2,1,0\) of the nine
windows, respectively. To bound the sum over the windows by four times the
sum over all pairs, we must account for the missing multiplicities
\((1,2,3,4)\). These are exactly the contributions of the nine rotations
of triangles with cyclic gaps \((1,4,4)\), \((2,3,4)\), \((3,3,3)\),
with respective weights \(1,2,1/3\). Each triangle contributes a
nonnegative sum.
Since \(\sum_{i<j}d_{ij}=9\tr K-72=72H\), averaging the windows gives
\[
 32\sigma H\ge c-\frac{2+2\sqrt3}{9}\sqrt{2c},
\]
using \(a\le2\) and that the cyclic gaps sum to one. This is impossible
by \eqref{nine:Hbound} and \(g\ge4.75\).
\[
 \begin{array}{c|cc|cc}
 D & \sigma< & c> & \text{left side}< &\text{right side}>\\ \hline
 {[1,1.07]}&.9263&1.591&.445&.507\\
 {[1.07,1.08]}&.916&1.715&.564&.590
 \end{array}
\]
This proves \(D_P>1.08\).

\subsection{Controlling both traces on the section}\label{nine:three-s}

Assume \(D=D_S\le1.131\), and put \(p=D-1\). Project \(S\) along its
shortest vector. Lifting a least-area pair and adjoining that vector gives
\(4\le m(S)\gamma_{7,2}(D/m(S))^{2/7}\). Hence by Theorem~\ref{sm:seven},
\[
 \tfrac12 m(S)\ge\tfrac12(4/\gamma_{7,2})^{7/5}D^{-2/5}
 \ge\tfrac12(4\cdot2^{2/7}/3)^{7/5}(1.131)^{-2/5}>r:=.9395 .
\]
This time apply Lemma~\ref{sm:trace} to \(S^*\). Its matrix has trace
at most \(8/r\), whence \(\Delta(\Lambda)\le D/r^8<9/4\).
Thus \(\Lambda=E\), and taking the inverse metric gives \(S=K^{1/2}E\)
up to isometry, with \(\tr K^{-1}\le8/r\). In the notation of
\eqref{nine:notation} we have
\[
 .86p\le D^{7/8}-1\le J\le D/r-1<.204 .
\]
By \eqref{nine:eigen}, \(\lambda_{\max}(K)\le N:=D/(1-1.76J)<1.77\).
The left inequality in \eqref{nine:logs} implies
\[
 H\le\delta+N(1/r-1+\delta)<.16 .
\]
Thus both \(3r-2h\) and \(3-2j\) are positive. Substituting in
\eqref{nine:jensen} gives
\begin{equation}\label{nine:sectionbound}
 H+(.6975-4H)J\le p .
\end{equation}
Since the coefficient of \(J\) is positive, \(J\ge.86p\) gives
\(H\le p(1-.86\cdot.6975)/(1-3.44p)<.10\).
In turn \(\lambda_{\min}(K)\ge r-1.76(1.10-r)>.65\).

We claim that \(J<.167\). For \(H\ge.044\), \eqref{nine:sectionbound} gives
\[
 J\le\frac{.131-H}{.6975-4H}\le
       \frac{.131-.044}{.6975-4\cdot.044}<.167.
\]
For \(H\le.044\), \eqref{nine:logs} gives
\(J\le D(1+1.55\cdot.044-2.55\log(D)/8)-1<.164\), since the right side
increases with \(D\) and \(\log(1.131)>.123\).
Finally if \(J>.15\), \eqref{nine:sectionbound} gives \(p>.104625+.4H\),
so \(D>1.1\) and \(H<.067\).

In \(L'=(4/g)^{1/6}L\) the layer spacing \(\ell\) over \(S\) satisfies
\(\ell^2=(4/g)^3/D\). By Section~\ref{nine:tetra} the squared minimum of \(L'\) is
\[
 a(4/g)^{1/3}=4^{1/3}gD_P^{1/3}/3^{4/3}>1.787 .
\]
Consequently, writing a point in the first layer as
\((K^{1/2}w,\ell)\), we have
\begin{equation}\label{nine:horizontal}
 K[w-z]\ge q:=1.787-.598/D \qquad(z\in E).
\end{equation}

\subsection{Two holes of \(E_8\) exclude the first layer}\label{nine:holes}

Translate \(w\) by \(E\) to the Euclidean Voronoi cell of zero.
Use a Weyl symmetry to place it in the dominant chamber, conjugating \(K\)
at the same time. With the simple roots of
Section~\ref{nine:root}, put \(m_i=\ip{\rho}{\omega_i}\). We have
\(\ip{\rho}w\le1\).
In particular \(w\) lies
in the simplex with vertices \(0\) and \(v_i=\omega_i/m_i\), since
its fundamental weight coefficients are nonnegative. Put
\[
 c=v_2=e_8,\qquad p_0=v_1=(1,1,1,1,1,1,1,5)/6 .
\]
The 16 points \(c\pm e_i\) belong to \(E\), have mean \(c\) and
covariance \(I/8\). The nine points
\(0,e_i+e_8\ (1\le i\le7),\mathbf 1/2\) belong to \(E\) and form a regular
simplex with mean \(p_0\) and covariance \(I/9\).
Average \eqref{nine:horizontal} over each set and also take \(z=0\). Since
\(K\preceq NI\), this gives
\[
 \norm{w-c}^2\ge A_0:=\frac{q-h}{N},\qquad
 \norm w^2+\norm{w-p_0}^2\ge B_0:=\frac{2q-8h/9}{N}.
\]
Let \(z_0\) be the barycentric weight of \(c\) and \(V\) the weighted
mean of \(\norm{v-w}^2\) over the simplex vertices. Grouping the other
vertices together gives \(V\ge z_0 A_0/(1-z_0)\), where \(z_0<1\)
since \(A_0>0\) below. The values of
\(\norm v^2+\norm{v-p_0}^2\) are \(8/9\) except for \(v_3\) and \(c\),
where they are \(35/36\) and \(11/9\). Subtracting twice the variance gives
\[
 B_0\le\frac{35}{36}+\frac{z_0}{4}-2V
 \le\frac{35}{36}+
 \bigl(\max\{0,\tfrac12-\sqrt{2A_0}\}\bigr)^2 .
\]
The last step maximizes over \(0\le z_0<1\). In both cases of
Section~\ref{nine:three-s}, the last two columns below contradict this bound.
\[
\begin{array}{c|c|c|cc|c}
 J & D & h\le & A_0> & B_0> &\text{right side}<\\ \hline
 {[0,.15]}&[1,1.131]&1.10&.06&.996&.996\\
 (.15,.167]&[1.1,1.131]&1.067&.10&.976&.976
\end{array}
\]
Substituting the upper bounds on \(J,h\) makes the two lower bounds
concave quadratics in \(1/D\), so it suffices to check the endpoints.
This proves \(D_S>1.131\), completing the upper bounds of Theorem~\ref{nine:bounds}.

\subsection{Strict local optimality of \(\Lambda_9\)}\label{nine:local}

We first treat rank two. The lattice contains \(D_9\). For each triple
of coordinates \(J\), choose signs \(s_i=\pm1\) on the triple.
The differences of the three \(s_i e_i\) span a minimal \(A_2\) plane
with orthogonal projector
\[
 \Pi_{J,s}=I_J-\tfrac13ss\T,
\]
with \(s=0\) off \(J\) and \(I_J\) the coordinate projection.
Averaging first over signs and then over triples gives \((2/9)I\).
These projectors span the symmetric matrices. Sign-weighted averages
with weights \(s_i s_j\) give every off-diagonal direction. The triple
diagonals span the diagonal matrices by subtraction and summation.

For any nonzero traceless symmetric \(A\), some projector satisfies
\(\tr(\Pi_{J,s}A)<0\). Indeed, the traces average to zero and cannot
all vanish because the projectors span. Under the metric \(\exp(tA)\),
the derivative of the squared area at zero is
\(3\tr(\Pi_{J,s}A)\). On the unit sphere of traceless symmetric matrices,
the minimum of these finitely many derivatives is uniformly negative
by compactness. The Taylor remainder is uniformly \(O(t^2)\).
Every sufficiently small nontrivial determinant-one deformation
therefore decreases the minimum squared area.

For rank three we give an explicit neighborhood of strict optimality.

\begin{proposition}
Let \(Q\) be positive definite with
\(d_3(Q^{1/2}\Lambda_9)\ge4\) and \(\det Q\le1\).
Then \(Q=I\) or \(\tr Q>9.04\).
\end{proposition}

\begin{proof}
Write \(Q=I+F\), \(f_i=F_{ii}\), \(s=\tr F\), \(d_J=\sum_{i\in J} f_i\).
The restriction to each coordinate triple \(J\) has determinant at least
one by the \(D_3\) sublattice. Thus \(d_J\ge0\) by AM--GM.
Its complement splits into two triples, so \(d_J\le s\). Summing yields
\[
 21\sum_i f_i^2+7s^2=\sum_{|J|=3}d_J^2
 \le s\sum_{|J|=3}d_J=28s^2,\qquad \sum_i f_i^2\le s^2.
\]
For each quadruple \(J\), the differences of the four signed vectors
\(\epsilon_i e_i\) span an \(A_3\) of determinant four, with projector
\(I_J-\epsilon\epsilon\T/4\) (extend signs by zero).
The trace on this plane is at least three. Consequently
\[
 Z(\epsilon)=\sum_{i<j\in J}\epsilon_i\epsilon_j F_{ij}
 \le M_J:=\tfrac32 d_J .
\]
The four rows of a \(4\times4\) Hadamard matrix with first row all ones,
multiplied coordinatewise by \(\epsilon\), give four values of \(Z\)
summing to zero by column orthogonality. Thus \(Z\ge-3M_J\).
Since the uniform sign average of \(Z\) is zero,
\(\mathbb E Z^2\le3M_J^2\) by expanding \((M_J-Z)(Z+3M_J)\ge0\).
Hence
\[
 21\sum_{i<j}F_{ij}^2\le\tfrac{27}{4}\sum_{|J|=4}d_J^2
 =\tfrac{27}{4}\bigl(35\sum_i f_i^2+21s^2\bigr)\le378s^2 .
\]
Therefore \(\tr(F^2)\le37s^2\), proving the claim when \(s=0\).
If \(0<s\le.04\), every eigenvalue of \(F\) is at least
\(-\sqrt{37}\,s\). Integrating \(x/(1+x)\) from zero and summing gives
\[
 \log\det Q\ge s-\frac{37s^2}{2(1-\sqrt{37}\,s)}>0 ,
\]
a contradiction.
\end{proof}

Rescale a nearby lattice with invariant at least four so that its minimum
squared three-volume is four. By continuity of the minimum over the
discrete exterior lattice, the rescaled metric remains close to \(I\).
The proposition now gives strict local optimality and completes the
proof of Theorem~\ref{nine:bounds}.

\subsection{Sharp bounds for special classes}\label{nine:special}

\begin{proposition}\label{nine:e8section}
Suppose a section of \(L\) perpendicular to a shortest dual vector
is similar to \(E_8\). Then
\(\gamma_{9,2}(L)\le3\) and \(\gamma_{9,3}(L)\le4\).
Equality in either bound holds precisely when \(L\) is similar to
\(\Lambda_9\).
\end{proposition}
\begin{proof}
Scale to \(L=(E,0)+\Z(w,\ell)\) with \(\ell>0\) and \(w\) in the
Voronoi cell and chamber of Section~\ref{nine:holes}.
Since \(m(L^*)=\ell^{-2}\) and \(\Delta(L)=\ell^2\),
the bound \(\gamma_9=2\) gives \(\ell\ge2^{-9/16}>1/2\).
The mixed plane through \((\rho,0)\) and \((w,\ell)\) and the
horizontal \(A_2\) give, by \eqref{nine:hole},
\[
 d_2(L)\le\min\{\norm w^2+2\ell^2,3\}\le\min\{1+2\ell^2,3\}.
\]

The roots \(\rho=\omega_8\) and \(\eta=\rho-\alpha_8\) have inner product
one. For \(i\ne8\) their inner products with \(v_i\) are both one.
Consequently
\[
 \norm{v_i\wedge\rho\wedge\eta}^2=3\norm{v_i}^2-2\le1\quad(i\ne8).
\]
The value is zero at \(v_8=\rho/2\) and at zero. By the list of norms
in Section~\ref{nine:root} only \(c=v_2\) reaches one. Convexity gives the same bound
for \(w\), with equality only at \(c\).
Using the lift of \(w\) together with the two roots, and separately
a horizontal \(A_3\), we obtain
\[
 d_3(L)\le\min(1+3\ell^2,4).
\]
For \(1/4\le u<1\), strict concavity and the endpoint values give both
\(1+2u<3u^{2/9}\) and \(1+3u<4u^{1/3}\). For \(u>1\), the
horizontal bounds suffice. Taking \(u=\ell^2\) proves both assertions,
since equality requires \(\ell=1\) and \(\norm w=1\).
Of the vertices of the simplex of Section~\ref{nine:holes}, only
\(c\) has norm one and all others have smaller norm. Thus \(w=c\),
and the resulting lattice is isometric to \(\Lambda_9\).
Conversely, the vertical dual vector for \(\Lambda_9\) is shortest,
since every nonvertical dual vector projects to a nonzero vector of \(E\).
\end{proof}

A related estimate holds for orthogonal decompositions.
If three mutually orthogonal rank-three sublattices
have direct sum of index \(k\le8\) in \(L\), their Gram determinants
multiply to \(k^2\Delta(L)\). One of them is therefore at most
\(4\Delta(L)^{1/3}\). This includes arbitrary deformations of
\(\Lambda_9\) that are block diagonal on three coordinate triples.
Indeed \(D_3^3\subset\Lambda_9\) has index eight.

\begin{proposition}\label{nine:perfect}
Among ordinary perfect lattices of dimension nine, \(\Lambda_9\)
uniquely maximizes the rank-two invariant up to similarity.
A perfect lattice \(L\) with \(\gamma_{9,3}(L)>4\) must satisfy
\(m(L)/\Delta(L)^{1/9}>2^{5/3}/\sqrt3\) and contain no scaled
\(A_3\) of the same minimum.
\end{proposition}

\begin{proof}
A lattice is ordinary perfect if the outer products of its shortest vectors
span the symmetric matrices. For \(\Lambda_9\), the \(D_9\) roots alone
suffice. By \cite[Thm.~6]{dutourwoerden}, every ordinary perfect lattice of rank nine
except \(A_9^5\) contains a scaled \(A_2\) of the same minimum. Such a
lattice satisfies
\[
 \gamma_{9,2}(L)\le\tfrac34
       \big(m(L)/\Delta(L)^{1/9}\big)^2\le3,
\]
with equality only for \(\Lambda_9\) up to similarity \cite[Cor.~1]{dutourwoerden}.
Normalize \(\Delta(L)=1\) and put \(m=m(L)\). Projecting along the
same \(A_2\) and adjoining a lift of a shortest projected vector gives
\[
 d_3(L)\le \gamma_7 (3m^2/4)^{6/7}
          =2^{6/7}(3m^2/4)^{6/7}.
\]
Thus \(d_3(L)>4\) requires \(m>2^{5/3}/\sqrt3\).
An \(A_3\) of the same minimum would give \(d_3(L)\le4(m/2)^3\le4\).

For the exception use \(A_9^5=A_9+\Z w_{12}\), with
\(w_{ij}=e_i+e_j-\mathbf 1/5\) in \(\mathbf 1^\perp\subset\R^{10}\).
Its index over \(A_9\) is five and \(\Delta(A_9^5)=10/25=2/5\).
The triple \(w_{12},w_{13},w_{14}\) has Gram diagonal \(8/5\) and
off-diagonal entries \(3/5\). The first two vectors and the full triple
therefore give
\[
 \gamma_{9,2}(A_9^5)\le(11/5)(5/2)^{2/9}<3,\qquad
 \gamma_{9,3}(A_9^5)\le(14/5)(5/2)^{1/3}<4.
\]
\end{proof}

\subsection{Rank four in dimension nine}\label{nine:four-start}
For \(\Lambda_9\), the equality \(d_4(\Lambda_9)=4\) follows from the Hermite
inequality and a horizontal \(D_4\). Changing the displacement between
adjacent \(E_8\) layers improves the normalized determinant. We use the point
\(p=p_0=(1,1,1,1,1,1,1,5)/6\) of Section~\ref{nine:holes}. Put
\[
 L_+=(E,0)+\Z(p,\sqrt{31}/6),\qquad
 L_-=\{(x,\sqrt{9/8}\,(\ip px+k)):x\in E,\ k\in\Z\}.
\]
\begin{theorem}\label{nine:four}
We have
\[
 \boxed{\quad 4.274866\ldots=4(36/31)^{4/9}
           \le\gamma_{9,4}<137/25=5.48 .\quad}
\]
The two lattices \(L_+\) and \(L_-\) are strict local maximizers
up to similarity, with respective values
\[
 C_+=4(36/31)^{4/9},\qquad C_-=4(9/8)^{5/9}=4.270493\ldots .
\]
If the section perpendicular to a shortest dual vector is similar to
\(E_8\), the sharp upper bound is \(C_+\), attained only by \(L_+\)
up to similarity. If the projection along a shortest vector is similar
to \(E_8\), the corresponding bound is \(C_-\), attained only by
\(L_-\) up to similarity.
\end{theorem}
Both bounds improve on \(4\le\gamma_{9,4}\le 2^{5/2}\)
from \cite[Prop.~5.16]{chewoggier2026}. For the lower bound we reduce
the squared layer spacing from one to \(31/36\) while keeping the least
Gram determinant equal to four. For the upper bound we show that a
larger invariant would force a point in the first dual layer to project
farther from a deformed \(E_8\) than its covering radius allows.

\paragraph{Two coordinate descriptions.}
We will use the simplex with vertices
\(0,e_i+e_8\ (1\le i\le7),\ba/2\) and center \(p\) from
Section~\ref{nine:holes}. Label zero as its first vertex. Identify
\(\R^8\) isometrically with \(U=\ba^\perp\subset\R^9\) so that
the centered vertices become \(p_i=e_i-\ba/9\). Then \(p=-p_1\)
in these coordinates. Differences of the vertices generate
\(A=U\cap\Z^9=A_8\) of determinant nine. We have \(A\subset E\subset A^*\), with both
indices three. The coordinates of a vector of \(A^*\) agree modulo
one and sum to zero, so \(A^*/A\) is cyclic of order nine generated
by \(p_1\). Consequently
\[
 E=A+\Z(p_1+p_2+p_3),\qquad
 A=\{x\in E:\ip px\in\Z\}.
\]
Indeed \(\ip p{p_1+p_2+p_3}=-2/3\). All coordinate permutations
preserve \(E\) and fix \(p\) modulo \(E\).

In the original eight coordinates, translate a vector \(w\) modulo \(E\)
into the Voronoi cell of zero and apply a Weyl symmetry to place it in the
chamber of Section~\ref{nine:holes}. The vertices of the enclosing
simplex described there are
\[
 0,\quad p,\quad e_8,\quad (-1,1,1,1,1,1,1,7)/8,\quad
 (0^{\,7-k},1^k,k)/(k+1)\quad(1\le k\le5),
\]
where exponents denote repetitions. This list follows by evaluating
the \(\omega_i/m_i\) in that section. Convexity and evaluation at the
vertices give
\begin{equation}\label{nine:residual}
 \sum_{i=1}^5w_i^2\le5/36,\qquad \sum_{i=1}^4w_i^2\le1/9,
\end{equation}
with equality in either inequality only at \(p\).

\subsection{The two sharp restricted bounds}\label{nine:four-restricted}
\paragraph{An \(E_8\) section.}
As in Proposition~\ref{nine:e8section}, normalize to
\(L=(E,0)+\Z(w,\sqrt u)\) with \(w\) reduced as above.
Then \(\Delta(L)=u\), and the shortest-dual condition gives
\(u\ge2^{-9/8}\). Adjoin the generator of the next layer to the
\(D_3\) on axes \(6,7,8\). Comparing with a horizontal \(D_4\) and
using \eqref{nine:residual} gives
\[
 \gamma_{9,4}(L)\le4u^{-4/9}\min\{1,u+5/36\}\le C_+ .
\]
Indeed \((u+5/36)u^{-4/9}\) increases for \(u>1/9\), whereas
\(u^{-4/9}\) decreases. Equality therefore requires \(u=31/36\)
and \(w=p\).

To prove sharpness, take \(L=L_+\). The vertical dual vector
is shortest since \(36/31<2\) and every nonvertical dual vector
projects horizontally to a nonzero vector of \(E\). A horizontal
rank-four sublattice has Gram determinant at least four. For any
other rank-four sublattice, extend a basis of its horizontal part
\(H\) of rank three by a vector \((mp+z,m\sqrt u)\) with \(m\ge1,\ z\in E\).
The resulting Gram determinant is
\begin{equation}\label{nine:four-lift}
 \Delta(H)\big(m^2u+\operatorname{dist}(mp+z,\operatorname{span}H)^2\big).
\end{equation}
The integer \(\Delta(H)\) is at least four by the Hermite inequality.
Thus a determinant below four requires \(m=1\) and \(\Delta(H)=4\).
Equality in the three-dimensional Hermite inequality then gives
\(H\simeq D_3\) \cite{martinet2003}.

Put \(t=3(p+z)\in E\). Since \(\norm{3p}^2=8\) and \(E\) is even
integral, \(\norm t^2\equiv2\pmod6\). Also \(\norm t^2\ge8\).
Indeed \(p\) is in the Voronoi cell of zero. Its absolute pairing
with any root is at most one by the two root types, and
\(\norm p<1\) gives \(|\ip px|\le\norm x^2/2\) for all other
nonzero \(x\in E\), which have norm at least two.

Reduce the projection \(v\) of \(t\) onto \(\operatorname{span}H\)
modulo \(3H\) to a shortest representative, changing \(t\) by the
same vector. This preserves the perpendicular component and the
congruence for the squared norm. In coordinates for \(D_3\),
integrality gives \(v\in H^*=\Z^3\cup(\Z+1/2)^3\).
Comparison with \(3(\pm e_i\pm e_j)\) gives
\(|v_i|+|v_j|\le3\) for \(i\ne j\). Put \(s=\max_i|v_i|\).
If \(s\le3/2\), then \(\norm v^2\le27/4\). For \(s=2,5/2\)
we have \(\norm v^2\le s^2+2(3-s)^2\le27/4\). The only remaining
possibility is \(s=3\), when \(\norm v^2=9\) and the congruence
forces \(\norm t^2\ge14\). Thus \(\norm{t-v}^2\ge5/4\) in every
case, and the squared distance in \eqref{nine:four-lift} is at least
\(5/36\). We conclude that \(d_4(L_+)=4\) and
\(\gamma_{9,4}(L_+)=C_+\).

\paragraph{An \(E_8\) projection.}
Suppose instead that the projection along a shortest vector is similar
to \(E\). Normalize the projection to \(E\) and write
\[
 L(w,v)=\{(x,\sqrt v\,(\ip wx+k)):x\in E,\ k\in\Z\},\qquad
 \Delta(L(w,v))=v .
\]
In fact the heights in units of the vertical generator define a
homomorphism \(E\to\R/\Z\), given by pairing with \(w\) modulo
\(E^*=E\). Reduce \(w\) as before. Since the vertical vector is
shortest, \(v\le2^{9/8}\) by \(\gamma_9=2\). This vector and lifts
of a coordinate \(D_3\) give determinant \(4v\). The graph of
the height functional restricted to \(D_4\) in the first four coordinates has determinant
\(4(1+v\sum_{i=1}^4w_i^2)\) by the rank-one determinant formula. Thus
\[
 \gamma_{9,4}(L(w,v))\le4v^{-4/9}\min\{v,1+v/9\}\le C_- .
\]
The second branch decreases for \(v<36/5\), so the maximum occurs
at \(v=9/8\). Equality forces \(w=p\) by \eqref{nine:residual}.

For \(L_-=L(p,9/8)\), the vertical vector is shortest because every
nonzero projection has squared length at least two. The horizontal
section is \(A\) and the layer spacing is \(\sqrt v/3=1/\sqrt8\).
A horizontal rank-four sublattice has determinant at least five.
Indeed, in a \(9\times4\) integral basis matrix with column sums zero,
choose four independent rows. Each can be replaced by one of the other
five while preserving independence, since the total row sum is zero.
This gives four further distinct nonzero minors, proving the claim by
Cauchy--Binet.

Let \(M\) be a nonhorizontal rank-four sublattice and \(\pi\) horizontal
projection. If \(\pi M\) has rank three, a generator of the vertical kernel
has squared length at least \(v\), so \(\Delta(M)\ge4v\). Otherwise take
a basis of the horizontal part \(H\) and complete it by a lift of height
\(h\ne0\). Orthogonal projection off \(\operatorname{span}H\) gives
\[
 \Delta(M)=\Delta(\pi M)+h^2\Delta(H)\ge4+\tfrac18\cdot4=9/2 .
\]
Thus \(d_4(L_-)=9/2\) and \(\gamma_{9,4}(L_-)=C_-\).
The two values differ since \((C_+/C_-)^9=2^{23}/(9\cdot31^4)>1\).

\subsection{Local behavior in rank four}\label{nine:four-local}
We now prove strict local maximality for both lattices under arbitrary
deformations. Call the orthogonal projector onto the span of a sublattice
attaining the minimum squared four-volume a \emph{contact projector}.
For strict local maximality up to similarity, it suffices to find a
finite family of contact projectors that spans the symmetric matrices
and has a positively weighted mean equal to \(4I_9/9\).
Indeed, for a traceless symmetric \(F\) consider the metric \(\exp(tF)\).
On a contact plane with projector \(P\), the logarithmic derivative of
the Gram determinant at zero is \(\tr(PF)\). For nonzero \(F\), these
derivatives cannot all vanish because the projectors span. Their
weighted mean is zero, so one is negative. By compactness, the minimum
derivative is uniformly negative on the unit sphere of such \(F\).
Taylor's theorem for the finite family proves the criterion, since
all nearby determinant-one metrics occur this way.

\paragraph{Horizontal projectors.}
For \(k=3,4\), the orbit of the coordinate \(D_k\) plane under the
orthogonal automorphisms of \(E\) has mean projector \(kI_8/8\).
Indeed even sign changes and coordinate permutations force a scalar.
The projectors span all symmetric \(8\times8\) matrices. Coordinate
\(k\)-subsets span the diagonal matrices by subtraction and summation.
Conjugate the first coordinate projector by reflection in \(\ba/2\)
to obtain \(zz\T\) for \(z=(3,-1,\ldots,-1)/4\).
Averaging its even sign changes with weights \(\epsilon_i\epsilon_j\)
isolates each off-diagonal pair, since the sign characters on distinct
pairs are distinct.

\paragraph{Mixed projectors.}
Both lattices admit the action of \(S_9\) on \(U\) fixing the vertical axis,
as shown in Section~\ref{nine:four-start}. This action on \(U\) is irreducible.
Indeed, subtracting from a nonzero vector its image under a transposition
of two unequal coordinates gives a nonzero multiple of a coordinate
difference, whose orbit spans the space. Thus an orbit of projectors with
vertical diagonal entry \(b\) has mean
\(\operatorname{diag}((4-b)I_8/8,b)\). If \(0<b<1\), the cross terms
between \(U\) and the axis span all eight directions by irreducibility,
since their squared norm is \(b-b^2\) by idempotence.

For \(L_+\) use the horizontal \(D_4\) orbit and the \(S_9\) orbit
of the mixed plane attaining equality in \eqref{nine:four-lift}. The latter is the orthogonal sum of
the last three horizontal axes and the line of
\(((1,1,1,1,1,0,0,0)/6,\sqrt{31}/6)\).
For \(L_-\) take the vertical vector and lifts of a basis of each
member of the \(D_3\) orbit. These give contact planes by the
determinant \(4v=9/2\). For the second family use
the \(S_9\) orbit of the graph over the first four axes in Section~\ref{nine:four-restricted}. Its vertical entry is
\((v/9)/(1+v/9)=1/9\). We obtain
\[
\begin{array}{c|cc|cc}
 & b_1&b_2&\text{weight of first orbit}&\text{weight of second orbit}\\ \hline
 L_+&0&31/36&15/31&16/31\\
 L_-&1&1/9&3/8&5/8
\end{array}
\]
In each case, differences within the first orbit span the traceless
horizontal matrices. The two orbit means span both scalar blocks,
and the second orbit supplies the cross terms. The indicated weights
give the required mean, proving strict local maximality in both cases.

The lattice \(\Lambda_9\) fails to be locally maximal in rank four.
After permuting coordinates, write it as \((E,0)+\Z(e_8,1)\).
Choose \(w\) arbitrarily near \(e_8\) outside all translates by \(E\)
of spans of rank-three sublattices of \(E\). This excludes a countable
union of sets of measure zero. At squared spacing one,
\eqref{nine:four-lift} with \(w\) replacing \(p\) gives a determinant
strictly greater than four for each nonhorizontal rank-four
sublattice. For this fixed shift, discreteness of the fourth exterior
power gives a uniform positive gap. Reducing the squared spacing to
\(u<1\) multiplies each such determinant by at least \(u\). Taking
\(u\) sufficiently close to one keeps the horizontal \(D_4\) minimal
and gives invariant \(4u^{-4/9}>4\).

\subsection{A covering estimate for deformations of \(E_8\)}\label{nine:four-cover}
The global upper bound relies on a covering estimate that combines
the mean and the largest eigenvalue of the metric.
\begin{lemma}\label{nine:cover}
Let \(B\) be positive definite on \(\R^8\), with
\(B\preceq NI\) and \(\tr B/8=b_0\). Then
\[
 \sup_{w\in\R^8}\min_{z\in E} B[w-z]
 \le \max\{b_0,\tfrac12 b_0+\tfrac38N\}.
\]
\end{lemma}
\begin{proof}
Reduce \(w\) as in Section~\ref{nine:holes}, conjugating \(B\) by the same
orthogonal symmetry. Put \(c=e_8,\ d=w-c,\ \eta=1-w_8\). The chamber
inequalities and the Voronoi inequality for \(e_7+e_8\) imply
\[
 |w_1|\le w_2\le\cdots\le w_7\le\eta,\qquad
 -w_1+w_2+\cdots+w_7\le w_8.
\]
Thus \(\norm d_\infty=\eta\). All points \(c\pm e_i\) belong to \(E\).
From each pair choose the closer point in the metric \(B\) and average
the eight squared distances. For \(q_w=\min_{z\in E}B[w-z]\) this gives
\[
 q_w\le b_0+B[d]-\tfrac14\norm{Bd}_1 .
\]
Since \(B[d]\le\eta\norm{Bd}_1\), this suffices if \(\eta\le1/4\).

Now let \(\eta>1/4\). We claim that \(\norm w^2\le w_8\).
For \(w_1\le0\) the first seven absolute entries sum to at most
\(w_8\) and each is at most \(\eta\), giving the claim after adding
\(w_8^2\). Otherwise put \(s=w_1\). Then \(s\le w_i\le\eta\)
for \(1\le i\le7\), and their sum is at most \(w_8+2s\).
Using \(w_i^2\le(s+\eta)w_i-s\eta\) gives
\[
 \sum_{i=1}^7w_i^2\le\eta w_8+s(w_8-5\eta+2s)\le\eta w_8
\]
because \(w_8\le3\eta\). This proves the claim and hence
\(\norm d^2=\norm w^2+1-2w_8\le\eta\).
Comparing with the origin and then with the eight pairs gives, respectively,
\[
 q_w\le N(1-\eta),\qquad
 q_w\le b_0+(1-1/(4\eta))B[d]\le b_0+N(\eta-1/4).
\]
Averaging cancels the chamber parameter and gives the second term in the maximum.
\end{proof}

\subsection{The global upper bound in rank four}\label{nine:four-upper}
\begin{proof}[Conclusion of the proof of Theorem~\ref{nine:four}]
Suppose that \(\Delta(L)=1\) and \(d_4(L)=4t\) with \(t\ge137/100\).
We derive incompatible bounds on the covering radius of the dual of
a scaled projection. The first dual layer gives the lower bound, and the
projected minima give the upper bound.
Set \(a=m(L),\ b=m(L^*)\). A section perpendicular to a shortest dual
vector has determinant \(b\). We use \(\gamma_{8,3}=\gamma_{8,4}=4\)
\cite[Thm.~3.1]{sawatani2010}. The section gives \(4t\le4\sqrt b\),
hence \(b\ge t^2\).

For a shortest vector \(x\) of \(L\) let \(\pi_x\) project onto \(x^\perp\)
and set
\[
 \sigma=(t/a)^{1/3},\qquad P=\sigma^{-1/2}\pi_x L,\qquad
 D=\Delta(P)=\frac{1}{a\sigma^8}=a^{5/3}t^{-8/3}.
\]
Adjoining \(x\) to lifts of three independent vectors in \(\pi_x L\)
gives \(d_3(P)\ge4t/(a\sigma^3)=4\). The rank-three inequality in
dimension eight and \eqref{nine:mehra} therefore give
\begin{equation}\label{nine:four-D}
 1\le D\le(46/25)^{10/3}t^{-6}<1.155 .
\end{equation}

\paragraph{A lower bound on the covering radius.}
The section of \(\sqrt\sigma L^*\) perpendicular to \(x\) is \(P^*\).
Primitivity of \(x\) gives squared layer spacing \(\sigma/a\).
The horizontal component of a vector in the first layer has squared
distance to \(P^*\) at least \(\sigma b-\sigma/a\), since subtracting
any vector of \(P^*\) leaves it in that layer. As \(a=t^{8/5}D^{3/5}\),
this squared distance is at least
\begin{equation}\label{nine:four-q}
 q=\sigma(t^2-1/a)=t^{9/5}D^{-1/5}-t^{-9/5}D^{-4/5}>1.194 .
\end{equation}
Indeed the expression increases in \(t\). At \(t=1.37\) it increases
in \(D\) on \eqref{nine:four-D} since \(1.37^{18/5}D^{3/5}<4\).
At \(D=1\) it is greater than \(1.1949\).

\paragraph{The two projected minima.}
Projecting \(P\) along a shortest vector and taking a section
perpendicular to a shortest vector of \(P^*\) give, respectively,
\[
 4\le m(P)\gamma_{7,2}(D/m(P))^{2/7},\qquad
 4\le\gamma_{7,3}(D m(P^*))^{3/7}.
\]
Thus Theorem~\ref{sm:seven} yields
\[
 \tfrac12m(P)\ge\tfrac12(4\cdot2^{2/7}/3)^{7/5}D^{-2/5}
  > r:=.9316,\qquad m(P^*)\ge2/D .
\]
Apply Lemma~\ref{sm:trace} to \(P^*\) and call its operator \(B\).
We have \(\tr B\le8/r\) and
\(\Delta(\Lambda)=D\det B\le D/r^8<2.04<9/4\).
The census used in Lemma~\ref{nine:stable} gives \(\Lambda=E\) up
to isometry. In suitable coordinates we therefore have
\[
 P^*=B^{1/2}E,\qquad P=K^{1/2}E,\qquad K=B^{-1},\qquad Y=DB .
\]

\paragraph{Bounding the largest eigenvalue of \(B\).}
Use the notation of \eqref{nine:notation}, so \(h=\tr K/8=1+H\),
\(j=\tr Y/8=1+J\) and \(\delta=(\log D)/8\). Put \(p'=D-1\).
By AM--GM and the trace bound,
\[
 H\ge0,\qquad 0\le J\le D/r-1<.24 .
\]
For a uniform unit root \(u\) we have \(K[u]\ge r\), \(Y[u]\ge1\).
Since \(KY=DI\), the second and fourth moments from
Lemma~\ref{nine:spectral} give
\[
 0\le\E\big((K[u]-r)(Y[u]-1)\big)
     =(h-r)(j-1)+(D-hj)/5 .
\]
Rearranging, we obtain
\begin{equation}\label{nine:four-linked}
 H+(.658-4H)J\le p'.
\end{equation}
By \eqref{nine:eigen}, \(\lambda_{\max}(K)\le D/(1-1.76J)<2\).
With \(N=2\) the left inequality of \eqref{nine:logs} gives
\[
 J\ge p'-\tfrac32 D\delta+\tfrac12 DH
    \ge .78p'+\tfrac12H ,
\]
where \(\log D\le p'\) and \(D<1.155\).

If \(H\ge.1645\), the left side of \eqref{nine:four-linked}
is at least \(H+.24(.658-4H)\ge.1645\), impossible. On
\(.13\le H\le.1645\) the coefficient of \(J\) is nonnegative, so
\[
 H+(.658-4H)(.78p'+H/2)-p'\le0 .
\]
The left side decreases in \(p'\) and is concave in \(H\). At
\(p'=.155\) it exceeds \(.0006\) at both endpoints, a contradiction.
Thus \(H<.13\), and \eqref{nine:eigen} gives
\[
 \lambda_{\min}(K)>.9316-1.76(1.13-.9316)=.582416>1/1.72 .
\]
Consequently \(B\preceq1.72 I\) and \(\tr B/8\le1/r<1.074\).
By Lemma~\ref{nine:cover}, the squared covering radius of \(P^*\)
is at most \(1.074/2+3\cdot1.72/8=1.182\), contradicting
\eqref{nine:four-q}. Attainment from Section~\ref{sec:tools} makes the
bound for the supremum strict.
\end{proof}

\subsection{A sharp rank-four bound under permutation symmetry}\label{nine:perms}
To exhibit the permutation symmetry of the lattice attaining our lower
bound, we give a second description in nine coordinates.
On \(\mathcal M=\Z^9+\tfrac13\Z\ba\) take the metric
\[
 Q[x]=\norm x^2+\tfrac34\Big(\sum_{i=1}^9x_i\Big)^2 .
\]
On \(U=\ba^\perp\) this metric is Euclidean and
\(\mathcal M\cap U=A+\Z(p_1+p_2+p_3)=E\).
The coordinate sum maps \(\mathcal M\) onto \(\Z\), and \(e_1\) projects
to \(p_1\) with squared vertical component \(1/9+3/4=31/36\).
Reversing the horizontal sign identifies this lattice with \(L_+\).
Every permutation matrix fixes \(\ba\), so it commutes with
\(Q=I+\tfrac34\ba\ba\T\) and hence with its positive square root.
Since coordinate permutations preserve \(\mathcal M\), they also preserve
the Euclidean realization \(Q^{1/2}\mathcal M\) of \(L_+\).

\begin{proposition}\label{nine:symmetry}
If \(L\subset\R^9\) is invariant under all even coordinate permutations,
then \(\gamma_{9,4}(L)\le C_+\), with equality precisely for lattices
similar to \(L_+\).
\end{proposition}
\begin{proof}
We first determine the possible horizontal sections and layer shifts.
For \(x\in L\) put \(y=x-(ijk)x\). Then \(y\) is supported on
\(i,j,k\), with \(y_i=x_i-x_k\). Choosing three further distinct indices gives
\[
 y-(i\ell)(mn)y=(x_i-x_k)(e_i-e_\ell)\in L .
\]
An even permutation now gives \((x_i-x_k)(e_i-e_k)\in L\).
Scale the shortest positive multiple of \(e_1-e_2\) in \(L\) to
\(e_1-e_2\). Such multiples exist by full rank and the preceding identity.
Transitivity on ordered pairs implies that all coordinate differences
of lattice vectors are integral. Hence \(A\subset G=L\cap U\subset A^*\).
Thus \(G\) has rank eight. It is saturated in \(L\), since \(nx\in U\)
for \(x\in L\) and \(n\ge1\) implies \(x\in U\). Hence \(L/G\) is
finitely generated, torsion-free and of rank one, so \(L/G\simeq\Z\).
Choose a lift of a generator with positive height \(\sqrt u\).
Its horizontal projection lies in \(A^*\) by integrality of the coordinate
differences. Since \(p_1+A\) generates \(A^*/A\) of order nine, we may
subtract a vector of \(A\subset G\) to make this projection \(jp_1\).
We obtain
\[
 L=(G,0)+\Z(jp_1,\sqrt u),\qquad G\in\{A,E,A^*\},\quad
 0\le j\le4,\quad u>0 ,
\]
where the range for \(j\) uses horizontal sign reversal.

If \(G=E\), the section estimate in Section~\ref{nine:four-restricted}
applies for \(u\ge1/9\), since its proof uses the shortest-dual condition
only to bound \(u\) from below. For \(0<u\le1/54\) use the pure vertical
vector obtained from three lifts and a horizontal \(D_3\), giving
\(\gamma_{9,4}(L)\le36u^{5/9}<4\).
For \(1/54\le u\le1/9\) the bound \(4(u+5/36)u^{-4/9}\)
decreases from a value below four.

If \(G=A^*\), the shift vanishes.
Using four of the \(p_i\), or three with the vertical vector, gives
\(d_4(L)\le\min(5/9,2u/3)\) and \(\Delta(L)=u/9\). The normalized
bound is largest at \(u=5/6\) and is less than two.

It remains to consider \(G=A\), for which \(\Delta(L)=9u\). A horizontal \(A_4\) gives
\(d_4(L)\le5\). For \(j=0\) we also have \(d_4(L)\le4u\), giving
a normalized bound below four by splitting at \(u=5/4\).
For \(j=3\) the projection is \(E\) and the vertical generator has
squared length \(v=9u\). The projection estimate in
Section~\ref{nine:four-restricted} gives at most \(C_-\) for
\(v\le36/5\) by the same monotonicity. For \(v>36/5\) use \(5v^{-4/9}<4\).

For \(j=1,2,4\) the projection is \(A^*\). The vertical vector of
squared length \(81u\) and lifts of \(p_1,p_2,p_3\) give \(d_4(L)\le54u\).
This suffices for \(u\le1/20\), and \(d_4(L)\le5\) suffices for
\(u\ge1/4\), both giving normalized bounds below four.
In between, take \(k=1,1,2\) respectively and adjoin a \(k\)-fold
lift to \(A_3\) on the first four coordinates. Subtracting a vector
of \(A\) reduces \(kj\) to \(1,2,-1\) modulo nine. The squared distance
from \(p_1\) to the span of this \(A_3\) is \(8/9-3/4=5/36\). Hence
\[
 \gamma_{9,4}(L)\le
 \begin{cases}
  4(u+5/9)/(9u)^{4/9} & (j=1,2),\\
  4(4u+5/36)/(9u)^{4/9} & (j=4).
 \end{cases}
\]
Each expression decreases and then increases on the positive axis.
Comparing ninth powers at \(u=1/20,1/4\) shows that both expressions
stay below four throughout the interval. Thus equality requires the
\(E\) section, whose unique extremizer up to similarity is \(L_+\).
The coordinate model above exhibits the required symmetry.
\end{proof}

\section{Short lines and the sharp rank-two bound in dimension 24}\label{sec:pair}
\begingroup
\def\pos#1{\left[#1\right]_+}
\def\eps{\varepsilon}
\def\ang#1#2{[#1,#2]}
\def\ba{\mathbf 1}

\begin{theorem}\label{sharp:pair}
Every lattice of covolume one in dimension 24 satisfies \(d_2(L)\le12\),
with equality precisely for the Leech lattice up to isometry.
Consequently \(\gamma_{24,2}=12\).
\end{theorem}

The planar Hermite inequality gives \(d_2(\La)\ge(3/4)4^2=12\).
The usual realization of \(\La\) contains \(\sqrt2 D_{24}\)
\cite{conway1999}. The pair \(\sqrt2(e_1-e_2),\sqrt2(e_1-e_3)\)
attains this bound, since its Gram determinant is \(4^2-2^2=12\).
For a criterion for local extremality based on Grassmannian designs, see
\cite[\S6]{bachoc2002}.

To prove the upper bound, we estimate a weighted count of short lines
from both sides. For the upper estimate we use a polynomial in the
cosine of the angle between two lines, with coefficients depending on
both vector lengths. Minimizing a quadratic expression reduces the
contribution of the constant term to one real parameter \(t\).
For each \(t\), Poisson summation supplies a lower estimate. Comparing
the two bounds controls the sum of squared deviations from the target
lengths. We then use the graph of additive relations among the short
vectors to show that every deviation vanishes.

We treat dimensions 23 and 24 together because
Section~\ref{sec:triple} also requires the following bound.
\begin{proposition}\label{sharp:aux}
We have \(\gamma_{23,2}<281/25=11.24\).
\end{proposition}

\subsection{Parameters and lengths}
Let \(d=23\) or \(24\), \(\vol L=1\) and \(d_2(L)\ge g\). Use the parameters
\[
\begin{array}{c|rrrrr}
d& g & N & s_{\max} & \rho & \lambda\\ \hline
23&281/25&100000&4.07&3.86&3.14159\\
24&12&98280&4.18&4&\rho_1/4
\end{array}
\]
Here \(\rho\) is the point at which we differentiate, and \(\rho_1\)
is a rational node defined in Section~\ref{sharp:laguerre} giving
\(1<\pi/\lambda<1+10^{-25}\) in dimension 24.
Let \(a=m(L)\). Projection along a shortest vector gives a lattice of
Gram determinant \(1/a\) and squared minimum at least \(g/a\).

For \(d=24\) adjoin an orthogonal vector of squared length \(12/a\)
to this projection. The Hermite bound \cite{cohn2017} yields
\[
 12/a\le4(12/a^2)^{1/24},\qquad a^{22}\ge12^{23}/4^{24}>2.95^{22}.
\]
For \(d=23\) the Blichfeldt inequality
\(\gamma_{22}\le(2/\pi)(12!)^{1/11}<4\) gives
\(a>(g/4)^{22/21}>2.95\).
Indeed, for any dimension-22 lattice of squared minimum \(b\), the sum
of \([1-2\norm{x}^2/b]_+\) over a translate is at most one. For the \(m>0\)
points of positive weight,
\(m\sum\norm{x_i}^2\ge\sum_{i<j}\norm{x_i-x_j}^2\ge b\binom m2\).
Averaging over translations gives the lower bound
\((\pi b/2)^{11}/12!\) on the covolume. Here \([u]_+=\max(u,0)\).

Let \(s(x)=(\pi/\lambda)\norm x^2\). Choose representatives
\(x_1,\ldots,x_n\) modulo sign of all nonzero vectors with
\(s_i=s(x_i)\le s_{\max}\). Any two distinct representatives are
linearly independent since \(4a>s_{\max}\). With \(z_{ij}=\ip{x_i}{x_j}/(\norm{x_i}\norm{x_j})\)
the area condition implies
\begin{equation}\label{sharp:area}
 (1-z_{ij}^2)s_i s_j/g\ge1\qquad (i\ne j).
\end{equation}

\subsection{An angular inequality for one weight}\label{sharp:weight}
In the chosen dimension, expand the even polynomial \(k\) and its
product with the squared cosine in the Gegenbauer basis. Write
\(k=\sum_j a_j P_{2j}\) and \(z^2 k=\sum_j b_j P_{2j}\).

\begin{lemma}\label{sharp:single}
Suppose \(k\ge0\) on \([-1,1]\), \(k(1)>0\), \(a_0>0\),
\(0<\beta=1-b_0/a_0<1\), and \(a_j\ge0,\ b_j\ge(1-\beta)a_j\).
For any finite family of lines with positive parameters \(s_i\)
satisfying \eqref{sharp:area} with \(g>0\), and any \(N>0\), one has
\[
 \sum_i H_k(s_i)\le N,\qquad
 H_k(s)=\frac{Na_0}{k(1)}\pos{1-\beta s^2/g}.
\]
\end{lemma}
\begin{proof}
Only indices with \(\beta s_i^2<g\) contribute. Restrict the matrix to these indices.
For \(q=s_i s_\ell/g\), the matrix with entries
\[
 k(z_{i\ell})\frac{1-q(1-z_{i\ell}^2)}{1-\beta q}
\]
has nonpositive off-diagonal entries by \eqref{sharp:area}. Its constant
coefficient is \(a_0\). The higher coefficients
\(a_j+(b_j-(1-\beta)a_j)q/(1-\beta q)\)
are positive semidefinite matrices, since the power series in \(q\)
has nonnegative coefficients and each power gives an outer product.
By the Schur product theorem the quadratic form dominates
\(a_0(\sum_i v_i)^2\). For the nonnegative weights
\(v_i=(1-\beta s_i^2/g)/k(1)\), dropping the off-diagonal terms
bounds the form above by
\(\sum_i v_i\). Thus \(a_0\sum_i v_i\le1\), including the empty case.
\end{proof}

Set \(y=z^2\). For \(k^{(1)}=y(y-\sigma)^2\), with \(\sigma=.063\)
for \(d=23\) and \(\sigma=1/16\) for \(d=24\), and
\(k^{(2)}=(y-.012)^2\), the recurrence in Section~\ref{sec:tools}
verifies the hypotheses. Write \(H_j=H_{k^{(j)}}\). Thus
\begin{equation}\label{sharp:hinges}
 \sum_{i=1}^n H_j(s_i)\le N\quad(j=1,2),\qquad
 H=\tfrac35 H_1+\tfrac25 H_2,\qquad \sum_i H(s_i)\le N .
\end{equation}
In dimension 24 the explicit weights are
\[
 H_1(s)=47\pos{1-\frac{69}{94}\frac{s^2}{12}},\qquad
 H_2(s)=\frac{24273270}{61009}\pos{1-\frac{291433}{359604}\frac{s^2}{12}} .
\]

\subsection{An angular polynomial depending on two lengths}
For each \(s\), use the first row whose upper endpoint for dimension
\(d\) strictly exceeds \(s\). Include \(s_{\max}\) in the last row.
Read the penalty \(d_s\) from the column for the same dimension \(d\).
\begin{center}
\begin{tabular}{cc l r rr}
\hline
\multicolumn{2}{c}{Upper endpoint}& & &\multicolumn{2}{c}{\(d_s\)}\\
\(d=23\)&\(d=24\)& \(k_s(z)\) & \(C_s\) & \(d=23\)&\(d=24\)\\ \hline
3.430&3.535&\(y^2\)&.28&.057&.057\\
3.530&3.635&\(y^3\)&.05&.006&.006\\
3.606&3.710&\(y(y-.024)^2\)&.033&.007&.007\\
3.686&3.790&\(y(y-.041)^2\)&.020&.006&.006\\
3.760&3.865&\(y(y-.052)^2\)&.010&.0043&.0038\\
4.070&4.180&\(y(y-\sigma)^2\)&0&0&0\\ \hline
\end{tabular}
\end{center}

Denote the coefficients of \(k_s,z^2k_s\) by \(a_j(s),b_j(s)\).
For \(0\le j\le4\), define
\[
 \alpha_s=1-\frac{b_1(s)}{a_1(s)},\qquad
 u_j(s)=b_j(s)-(1-\alpha_s)a_j(s).
\]
Use \(A_j,U_j,\alpha\) for \(a_j,u_j,\alpha_s\) in the last row.
In dimension 24, \(\alpha=15/22\). In either dimension
 \(A_0,\ldots,A_3>0\),
\(U_0<0,\ U_2,U_3,U_4>0\). For every row \(a_4(s)=u_1(s)=0\).
Define \(p_s=\alpha_s s/\sqrt{g\alpha}\). The endpoint checks give
\(0<p_s<1\). For squared lengths \(s,r\) put
\begin{equation}\label{sharp:mixed}
 R_j(s,r)=\frac{a_j(s)a_j(r)}{A_j}
   +\frac{u_j(s)u_j(r)}{U_j}\frac{sr/g}{1-p_s p_r},
\end{equation}
omitting the first term for \(j=4\) and the second for \(j=1\).

For \(q=sr/g\), define
\[
 \mathcal K(s,r,z)=\sum_{j=0}^4 R_j(s,r)P_{2j}(z)+C_s C_r P_2(z).
\]
We claim that
\begin{equation}\label{sharp:sign}
 \mathcal K(s,r,z)\le d_s d_r\qquad\text{if } q(1-z^2)\ge1 .
\end{equation}
If \(r\) is in the last row, substitution in \eqref{sharp:mixed} gives
\[
 \mathcal K(s,r,z)= k_s(z)\frac{1-q(1-z^2)}{1-\alpha_s q}.
\]
The denominator is positive since \(\alpha_s q=p_s p_r<1\).
This proves \eqref{sharp:sign} in this case and by symmetry also when \(s\)
is in the last row.

The first five rows give 15 unordered pairs, allowing repetition.
For each pair, \((1-p_s p_r)(\mathcal K-d_s d_r)=B(y)+qT(y)\) for
\(y=z^2\), with \(B,T\) of degree at most four. Let \(q_*\) be the
product of the two upper endpoints divided by \(g\). For fixed \(y\), the expression is affine in the variable
\(q\), so it suffices to check the endpoints of
\([1/(1-y),q_*]\). Hence the two tests on \(0\le y\le1-1/q_*\) are
\[
 B+q_*T\le0,\qquad (1-y)B+T\le0 .
\]
Exact polynomial subdivision proves both inequalities with 50 accepted
intervals in each dimension. The verifiers are \texttt{verify\_23\_2.py} and \texttt{mixed24\_exact.py}.

For \(j\ge1\), the matrices \(R_j(s_i,s_\ell)\) are positive semidefinite.
Where present, the second summand is a nonnegative sum of outer products
by expansion in \(p_{s_i}p_{s_\ell}\), and the first is an outer
product when present. The extra \(P_2\) coefficient is also an outer
product. By the Schur product theorem, discarding these terms gives
a lower bound for the quadratic form associated with \(\mathcal K\).

For nonnegative \(v_i\), \eqref{sharp:sign} bounds the same form above by
\(\sum_i v_i^2\mathcal K(s_i,s_i,1)+(\sum_i v_i d_{s_i})^2\).
By \eqref{sharp:hinges} and Cauchy--Schwarz the square is at most
\(N\sum_i v_i^2 d_{s_i}^2/H(s_i)\), with zero terms omitted.
Define
\[
 D_s=\sum_{j=0}^4 R_j(s,s)+C_s^2+\frac{N d_s^2}{H(s)}
\]
with the last term zero when \(d_s=0\). The denominator \(H(s)\)
is positive wherever it is used, since the first weight is positive on the first five rows. Also
\(D_s>0\), since the recurrence gives \(\sum_{j\ne1}u_j(s)^2/U_j>0\)
on each row. Thus
\begin{equation}\label{sharp:quad}
 \sum_{i,\ell}v_i v_\ell R_0(s_i,s_\ell)\le\sum_i D_{s_i}v_i^2
 \qquad(v_i\ge0).
\end{equation}

\subsection{Reduction to one real parameter}
The constant coefficient \(R=R_0\) has a useful representation on
\(\R\oplus\ell^2\) with bilinear form
\(\ang{(a,v)}{(b,w)}=ab-\ip vw\). Namely \(R(s,r)=\ang{L_s}{L_r}\),
where
\[
 L_s=\left(\frac{a_0(s)}{\sqrt{A_0}},\
    \frac{s u_0(s)}{\sqrt{-g U_0}}(p_s^j)_{j\ge0}\right).
\]
These vectors are differentiable near \(s=\rho\). Set
\[
 c=R(\rho,\rho),\quad \ell=\frac{\partial_2R(\rho,\rho)}{c},\quad
 M=\ell^2-\frac{\partial_1\partial_2R(\rho,\rho)}{c}.
\]
When both arguments lie in the last row, \(R(s,r)=A_0+U_0(sr/g)/(1-\alpha sr/g)\).
Consequently \(c>0\) in both cases, with \(M>(31/5)^2\) for \(d=23\)
and \(\ell=-9,\ M=513/4\) for \(d=24\). Put
\[
 A(s)=R(s,\rho),\qquad B(s)=\partial_2 R(s,\rho)-\ell A(s).
\]

The vectors \(e_0=L_\rho/\sqrt c\) and
\(e_1=(L'_\rho-\ell L_\rho)/\sqrt{cM}\) are orthogonal for this form with
squares \(1,-1\). The form is negative definite on \(e_0^\perp\).
Indeed, for a vector orthogonal to \(e_0=(a,v)\), its first coordinate
has absolute value at most \((\norm v/|a|)\) times the norm of its
second component, and \(\norm v<|a|\).
The negative of the form therefore defines an inner product on this complement.
In the resulting coordinates write \(L_s=(a_s,b_s,w_s)\) with
\(w_s\) orthogonal to both displayed directions. Then
\[
 a_s=\frac{A(s)}{\sqrt c},\qquad b_s=-\frac{B(s)}{\sqrt{cM}},
 \qquad
 \norm{w_s}^2=\frac{A(s)^2-B(s)^2/M}{c}-R(s,s).
\]
In particular \eqref{sharp:quad} reads, with \(Y_s=(b_s,w_s)\),
\begin{equation}\label{sharp:lor}
 \left(\sum_i v_i a_{s_i}\right)^2
 \le\left\|\sum_i v_iY_{s_i}\right\|^2+\sum_i D_{s_i}v_i^2
 \qquad(v_i\ge0).
\end{equation}
Choosing \(e_1\) along the component of the derivative of \(L_s\)
orthogonal to the first direction at \(\rho\) gives \(w_\rho=w'_\rho=0\).
This cancellation matters where the angular and radial bounds agree
to first order. The scalar \(a_s\) may have either sign.
\begin{lemma}\label{sharp:common}
There is a single \(t\in\R\), \(Mt^2<1\), such that
\(\sum_i G_t(s_i)\le N\), where
\[
 G_t(s)=\frac{N}{cD_s}
 \pos{\frac{\pos{A(s)-tB(s)}^2}{1-Mt^2}
       -A(s)^2+cR(s,s)+B(s)^2/M}.
\]
\end{lemma}
\begin{proof}
On the finite-dimensional span of the \(Y_{s_i}\) and the first
coordinate direction, minimize the coercive differentiable function
\[
 J(v)=\norm v^2+\sum_i\frac{\pos{a_{s_i}-\ip v{Y_{s_i}}}^2}{D_{s_i}}.
\]
At a minimizer, set \(v_i=[a_{s_i}-\ip v{Y_{s_i}}]_+/D_{s_i}\).
Then \(v=\sum_i v_iY_{s_i}\) and
\(J(v)=\sum_i v_i(\ip v{Y_{s_i}}+D_{s_i}v_i)=\sum_i v_i a_{s_i}\).
By \eqref{sharp:lor}, \(J(v)^2\le J(v)\). Thus \(J(v)\le1\), and
\(\norm v<1\) since otherwise all \(v_i\) vanish.

Write \(v=(-t\sqrt M,v')\) and \(T=1-Mt^2\).
By Cauchy--Schwarz,
\[
 \frac{\pos{(A(s)-tB(s))/\sqrt c}^2}{T}
 \le \frac{\pos{a_s-\ip v{Y_s}}^2}{1-\norm v^2}+\norm{w_s}^2 .
\]
Indeed the numerator before squaring is at most
\([a_s-\ip v{Y_s}]_++\norm{v'}\norm{w_s}\), and
\(T=(1-\norm v^2)+\norm{v'}^2\). Subtract \(\norm{w_s}^2\), take
positive parts, and sum with weights \(N/D_s\). The resulting bound follows from \(J(v)\le1\).
\end{proof}

\subsection{Comparing the two counts}
We use exact polynomial inequalities for the remaining comparisons.
If \(p(a+(b-a)x)=\sum_j q_j x^j\) has degree
at most \(m\), its Bernstein coefficients on \([a,b]\) are
\(\sum_{j\le i}q_j\binom ij/\binom mj\).
Nonnegative coefficients certify a nonnegative polynomial because the
basis functions are nonnegative and sum to one. For several variables,
use the tensor product of these bases. The code uses
common positive integer factors and midpoint subdivision by repeated
averaging. An equivalent test uses the coefficients of
\((1+t)^m p(a+(b-a)/(1+t))\).

Write \(h=s-4\). To compare the radial and angular estimates, we
certify \(P(h)\le G_t(s)\) for a polynomial \(P\) that depends on \(t\).
We replace \(H\) on the first five rows by a positive lower bound
\(\bar H\). Take \(\tfrac35 H_1\) without truncation at zero,
adding \(\tfrac25 H_2\) without truncation at zero for
\(s\le3.736\) in dimension 23 or \(s\le3.845\) in dimension 24.
Both pieces are decreasing and positive at their right endpoints.
The resulting denominator satisfies \(\bar D_s\ge D_s>0\).
On the last row set \(\bar D_s=D_s\).

After a linear rescaling \(w\) of \(t\), each verification uses
rectangles in \((h,w)\). On each rectangle the verifier certifies
either \(-P\ge0\) or both inequalities
\begin{equation}\label{sharp:joint}
\begin{aligned}
 A(s)-tB(s)&\ge0,\\
 \frac{(MtA(s)-B(s))^2}{M}
 +(1-Mt^2)c\left(R(s,s)-\frac{\bar D_s P}{N}\right)&\ge0.
\end{aligned}
\end{equation}
For \(P>0\) and \(Mt^2<1\) these imply the claim by expanding
\(G_t\) and removing its inner positive part.
To obtain polynomial inequalities we clear only positive factors,
namely powers of
\(1-\alpha_s s\rho/g\), \(1-\alpha_s^2s^2/(g\alpha)\),
and \(\bar H\) when used.

\subsection{The strict bound in dimension 23}
\begin{proof}[Proof of Proposition~\ref{sharp:aux}]
Take \(t\) from Lemma~\ref{sharp:common} for \(d=23\). We construct a radial
Schwartz function \(f\) on \(\R^{23}\) with \(\widehat f\ge0\) and
\(\widehat f(0)-f(0)=2N\), such that
\[
 f(x)\le0\ \ (s(x)\ge4.07),\qquad
 f(x)<G_t(s(x))\ \ (2.95\le s(x)\le4.07,\ f(x)>0).
\]
For \(\tau=3.93,4.04\), use
\(f_\tau(x)=e^{-\lambda s}p_\tau(s)\), where \(s=\pi\norm{x}^2/\lambda\).
Its Fourier transform for kernel \(e^{-2\pi i\ip x\xi}\) has polynomial
factor \(q_\tau\) with
\[
 [s^j]q_\tau=\frac{(-\lambda)^j}{j!}
 \sum_{i=j}^{43}[s^i]p_\tau\frac{i!}{\lambda^i}
 \binom{i+21/2}{i-j}.
\]
Indeed, generating the monomials in \(\pi\norm{x}^2\) by the Gaussian
\(e^{-(1-u)\pi\norm{x}^2}\), the transform is
\((1-u)^{-23/2}\exp(-\pi\norm{\xi}^2/(1-u))\). Expanding in \(u\)
gives the formula.

Take \(p_\tau=(s-\tau)\prod_{r\in I}(s-r)^2 C_\tau(s)\) and
\(q_\tau=\prod_{r\in J}(s-r)^2 D_\tau(s)\) with
\begin{align*}
 1000I={}&\{5876,7880,9891,11922,14003,16184,\\
 &\qquad 18543,21183,24277,28226\},\\
 1000J={}&\{3880,5876,7880,9891,11923,14003,16185,\\
 &\qquad 18543,21184,24277,28226\}.
\end{align*}
To determine the 23 coefficients of \(C_\tau\), a polynomial of
degree at most 22, impose the prescribed double roots of \(q_\tau\)
and the normalization \(q_\tau(0)-p_\tau(0)=2N\). The verifier solves
the system over the rationals and checks the factorization by exact
division.
Every coefficient of \(C_\tau(\tau+s)\) is negative, while those of
\(D_\tau(4+s)\) are positive. All Bernstein coefficients of
\(D_\tau\) on \([0,4]\) are nonnegative. This proves the required signs.

For the local comparison put \(h=s-4,\ |h|\le21/20\) and define
\[
 E(h)=\sum_{j=0}^{40}\frac{(-\lambda h)^j}{j!}
       +\frac{55\cdot4^{41}}{41!},
 \qquad V=\sum_{j=0}^{99}\frac{(4\lambda)^j}{j!}.
\]
Since \(|\lambda h|<4\) and \(e^4<55\), Taylor's theorem gives
\(E(h)/V\ge e^{-\lambda s}\). Form \(p_\tau(4+h)E(h)/V\).
Round the coefficients through degree 39 to multiples of \(10^{-15}\) and discard
higher terms. The sum of the absolute coefficient errors weighted by
\((21/20)^j\) is strictly less than \(10^{-8}\) by exact arithmetic.
Add \(10^{-8}\) to the constant term to obtain \(P_\tau(h)\).

For any convex combination \(f\) of the two functions, the same
combination \(P\) of the two \(P_\tau\) satisfies \(P(h)>f(x)\) wherever
\(f(x)>0\). The combined polynomial factor is then positive, so multiplying it
by the common upper bound \(E(h)/V\) preserves the inequality.
Put \(w=31t/5\). Since \(M>(31/5)^2\), we have \(|w|<1\).
Choose \(f=\theta f_{3.93}+(1-\theta)f_{4.04}\) and
\(P=\theta P_{3.93}+(1-\theta)P_{4.04}\), linearly interpolating
\(\theta\) between successive columns of the table.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{c|rrrrrrr}
 \(w\)&\(-1\)&\(-.7\)&\(-.5\)&\(-.35\)&\(-.25\)&\(-.15\)&\(-.1\)\\
 \(\theta\)&1&1&.85&.69&.61&.54&.485\\ \hline
 \(w\)&0&.1&.2&.35&.45&.6&1\\
 \(\theta\)&.35&.263&.201&.124&.09&.06&.06
\end{tabular}
\end{center}
For the comparison \eqref{sharp:joint}, the seven length intervals and thirteen
interpolation segments give 91 initial rectangles. After subdivision the verifier
accepts 157 rectangles, reaching depth 10.
This proves \(P(h)\le G_t(s)\), hence the claimed strict inequality
whenever \(f(x)>0\) in the indicated interval.

Poisson summation on \(L\) gives
\(2\sum_i f(x_i)\ge\sum_{\xi\in L^*}\widehat f(\xi)-f(0)\ge2N\).
At least one summand is positive. Since \(G_t\ge0\),
we obtain \(\sum_i G_t(s_i)>N\), contradicting Lemma~\ref{sharp:common}.

To exclude equality at the supremum, suppose
\(d_2(L)\to281/25\) along a sequence of covolume-one lattices.
The projection estimate still bounds the minimum away from zero.
Mahler compactness gives a convergent subsequence. Upper
semicontinuity of \(d_2\), an infimum of continuous functions of
a lattice basis, gives a contradiction.
\end{proof}

\subsection{Fourier polynomials in dimension 24}\label{sharp:laguerre}
From now on \(N=98280\). We give a common construction for the
two ranks, using \(D=28,10\) for pairs and \(D=7\) for triples.
The respective tolerances are \(\eps=10^{-18}\) and \(10^{-19}\).
Set \(z=\pi\norm x^2=\lambda s\). The programs
\texttt{rank24radial.py} and \texttt{radial.py} construct
polynomials \(P_D,Q_D\) of degree at most 479 giving the Fourier pair
\begin{equation}\label{sharp:partners}
\begin{aligned}
 f_D(x)&=e^{4\lambda-z}\left(P_D(z)+10^{-34}(49/4-z)\right),\\
 \widehat f_D(x)&=e^{4\lambda-z}\left(Q_D(z)+10^{-34}(1/4+z)\right).
\end{aligned}
\end{equation}
The subscript \(D\) specifies the target slope. We verify all inequalities
for the coefficients returned by the construction.

The transform on the polynomial factor is diagonal in the basis
\[
 L_j^{(11)}(2z)=\sum_{l=0}^j\binom{j+11}{j-l}\frac{(-2z)^l}{l!}
\]
with eigenvalues \((-1)^j\). Indeed the generating function after
multiplication by \(e^{-z}\) is
\((1-t)^{-12}\exp(-z(1+t)/(1-t))\). Fourier transformation of
the Gaussian replaces \(t\) by \(-t\). In particular the transform
takes \(49/4-z\) to \(1/4+z\).

\paragraph{Construction of the coefficients.}
Set \(k=120,\ b=2^{88}\). Following the root perturbations in
\cite{cohn2016}, we compute the following numbers in finite precision
and round down to multiples of \(1/b\),
\[
 \pi\left(2j+2+\frac{k+1}{2}
  \left(\frac{\max(0,j-80)}{40}\right)^2\right),\quad 1\le j\le k.
\]
Let the computed nodes be \(\rho_j\) and take \(\lambda=\rho_1/4\).
The code verifies \(1<\pi/\lambda<1+10^{-25}\)
using alternating sums for Machin's formula
\(\pi=16\arctan(1/5)-4\arctan(1/239)\).

In each of the even and odd Laguerre subspaces, we approximately
solve the interpolation problem with target value 1 and derivative
\(1-D/\pi\) in \(z\) at \(\rho_1\), and target value and derivative
zero at the other nodes. The average of the
even and odd approximations gives \(P_D\). Half the difference gives
\(Q_D\). The routine solves two right-hand sides using fixed-point
elimination with 1820 fractional bits. All returned Laguerre coefficients
are used as exact rationals. The two partners are expanded using the
displayed binomial formula.

Because the checks use these rational polynomials directly, no bound
on the interpolation error is needed.

\paragraph{Fourier signs.}
For \(D=28,10\) take \(b_0=105/8\) and for \(D=7\)
take \(b_0=\lfloor512\cdot4.268\lambda\rfloor/512\).
For \(H=\lfloor\rho_k\rfloor+2\) the verifiers prove
\[
 -P_D(z)\ge-10^{-36}\quad(b_0\le z\le H),\qquad
 Q_D(z)\ge-10^{-36}\quad(0\le z\le H).
\]
Both left sides are nonnegative on \([H,\infty)\) by coefficient
tests after shifting by \(H\). Since \(b_0>13\), the corrections
in \eqref{sharp:partners} give \(\widehat f_D\ge0\) everywhere
and \(f_D\le0\) for \(s\ge4.18\) in the pair case and \(s\ge4.268\)
in the triple case.
To bound the difference at the origin, the code verifies
\[
 \left(\sum_{j=0}^{119}\frac{(4\lambda)^j}{j!}\right)
 \big(Q_D(0)-P_D(0)-12\cdot10^{-34}\big)\ge2N(1-\eps).
\]
The second factor is positive, so replacing
the truncated series by the exponential preserves the inequality.

For the tests on bounded intervals, clear the denominator,
multiply by \(2^{2400}\), and divide successively by \(z-\rho_j\),
using both copies of the list of nodes, omitting \(\rho_1\) both times
for \(-P_D\). At a step with integer input \(p\) use synthetic division,
rounding each product with \(\rho_j\) down to an integer. The result
is \(p=(z-\rho_j)q+e\) where the nonconstant coefficients of \(e\)
lie in \([0,1)\) and its constant term is in \([r,r+1)\) for the
computed remainder \(r\). On \([0,H]\),
\[
 |e(z)|\le |r|+480H^{480}.
\]
Multiply this bound by the product of upper bounds for preceding
linear factors, using \(1+\max(\lfloor\rho_i\rfloor,H-\lfloor\rho_i\rfloor)\)
per factor. The sum after rescaling is less than \(10^{-36}\).
Each factor occurs twice, so their product is a square. Polynomial
subdivision proves nonnegativity of the final quotient in \(8z\) for pairs and \(512z\) for triples.

\paragraph{Local upper polynomials.}
With \(h=s-4\), the corrected polynomial in \(\lambda(4+h)\) is
rounded through degree 60 to multiples of \(10^{-55}\). Include the
absolute coefficient errors of orders \(j<32\), weighted by \(2^j\),
in the constant term. Include the remaining errors and the discarded tail,
weighted by \(2^{j-32}\), in the coefficient of \(h^{32}\).
This gives an upper polynomial \(B_D(h)\) for \(|h|\le2\).
Thus \(f_D(x)\le e^{-\lambda h}B_D(h)\).

\subsection{The comparison for pairs in dimension 24}
Take \(\eps=10^{-18}\) and \(d=24\).
\begin{lemma}[Radial comparison]\label{sharp:radial}
For each \(t\) with \(Mt^2<1\) there is a radial Schwartz function
\(f\) on \(\R^{24}\) with \(\widehat f\ge0\) and
\(\widehat f(0)-f(0)\ge2N(1-\eps)\). For \(s=s(x)\) it satisfies
\begin{align*}
 f(x)&\le0 &&(s\ge4.18),\\
 f(x)&\le G_t(s)-(s-4)^2+\eps &&(2.95\le s\le4.18),\\
 f(x)&\le1+\eps+40|s-4| &&(|s-4|\le10^{-5}).
\end{align*}
\end{lemma}
\begin{proof}
For \(D=28,10\) multiply \(B_D(h)\) by the degree-60 Taylor
expansion of \(e^{-\lambda h}\).
On \(|h|\le1.05\) the error is at most
\(55\cdot4^{61}/61!\) times \(\sum_j |[h^j]B_D|1.05^j\).
After rounding to \(10^{-38}\) through degree 48 and discarding
higher terms, all errors together are below \(\eps/100\) in this
same weighted norm bound. Adding \(\eps/100\) gives \(p_D(h)\)
with \(f_D(x)\le p_D(h)\).

For \(w=45t/4\), \(Mt^2<1\) implies \(|w|<1\).
Interpolate \(D\) linearly between the following columns.
\begin{center}
\begin{tabular}{c|rrrrrrr}
\(w\)&\(-1\)&\(-.3\)&0&.2&.4&.6&1\\
\(D\)&28&27.5&23&17.5&13.5&11.6&11.6
\end{tabular}
\end{center}
Take \(f=(D-10)f_{28}/18+(28-D)f_{10}/18\), and similarly
\(p=(D-10)p_{28}/18+(28-D)p_{10}/18\).
The coefficient checks in \texttt{shorten} give
\(p_j(0)\le1+\eps\) and
\(\sum_{l\ge1}|[h^l]p_j|10^{-5(l-1)}<40\) for \(j=10,28\).
It remains to prove \(G_t(s)\ge P:=p(h)+h^2-\eps\).
For this target the 48 initial rectangles in \eqref{sharp:joint}
give 187 accepted rectangles with maximum bisection depth 54.
This proves the comparison.
\end{proof}

\subsection{The number and lengths of the short vectors}
Take \(t\) from Lemma~\ref{sharp:common} and the corresponding \(f\)
from Lemma~\ref{sharp:radial}. Poisson summation for the covolume-one
lattice \(L\), including both signs, gives
\[
 2\sum_{i=1}^n f(x_i)\ge\sum_{\xi\in L^*}\widehat f(\xi)-f(0)
 \ge 2N(1-\eps).
\]
Combining the two lemmas with \(h_i=s_i-4\) yields
\begin{equation}\label{sharp:tiny}
 N(1-\eps)\le\sum_i f(x_i)\le N-\sum_i h_i^2+n\eps,
 \qquad \sum_i h_i^2\le(N+n)\eps .
\end{equation}

We first derive a coarse bound on \(n\). This will allow us to use the
error estimate without assuming that the count is already close to \(N\).
There are at most \(10^4(N+n)\eps\) indices with \(|h_i|>.01\).
For all others \(H_1(s_i)>3/4\) by direct evaluation at 4.01.
By \eqref{sharp:hinges},
\[
 n\le 4N/3+10^4(N+n)\eps\qquad\Longrightarrow\qquad n<2N
\]
where the last bound follows by solving for \(n\).
Thus \(\sum h_i^2<3N\eps<3\cdot10^{-13}\). It follows that
\[
 \max_i|h_i|<10^{-6},\qquad
 \sum_i |h_i|\le\sqrt{n\sum_i h_i^2}<0.00025.
\]
In this range \(H_1(4+h)=1-23h-(23/8)h^2\). Hence
\[
 n\le N+23\sum_i |h_i|+(23/8)\sum_i h_i^2<N+1.
\]
In the other direction, the last estimate of Lemma~\ref{sharp:radial} and
\eqref{sharp:tiny} give
\[
 N(1-\eps)\le n(1+\eps)+40\sum_i|h_i|<n(1+\eps)+0.01 .
\]
Since \(n\) is an integer we conclude \(n=N\).

We now return to actual squared lengths. Define
\[
 r_i=\norm{x_i}^2,\quad \delta_i=r_i-4,\quad
 V=\sum_{i=1}^N\delta_i^2.
\]
The difference between \(r_i\) and \(s_i\) is at most
\(4.18\cdot10^{-25}\). In particular
\begin{equation}\label{sharp:small}
 V<10^{-12},\qquad \max_i|\delta_i|<10^{-6}.
\end{equation}
Every nonzero vector outside the chosen pairs has squared length
greater than \(4.17\). This gap lets us recognize
when adding or subtracting two representatives gives another short
vector.

\subsection{Rigidity of the short lines}\label{sharp:rigidity}
The next lemma isolates the rigidity argument common to ranks two and
three. It requires only the count of short lines and control of their
lengths, with no hypothesis on areas or triple determinants.

\begin{lemma}\label{sharp:graph}
Let \(L\subset\R^{24}\) have covolume one. Suppose the nonzero vectors
of squared length at most \(4.17\) are precisely \(N=98280\) distinct
pairs \(\pm x_i\). Put \(r_i=\norm{x_i}^2,\ \delta_i=r_i-4\), and
\(V=\sum_i\delta_i^2<6\cdot10^{-11}\).
Join \(i\) to \(j\ne i\) if either \(x_i+x_j\) or \(x_i-x_j\) belongs
to the listed pairs. Then
\[
 \sum_i\delta_i\le14000V,\qquad
 \deg(i)=4600,\qquad \lambda_{\min}(T)>-101,
\]
where \(T\) is the adjacency matrix.
\end{lemma}
\begin{proof}
Use the dimension-24 sphere-packing auxiliary function of Cohn, Kumar,
Miller, Radchenko and Viazovska \cite[\S4, p.~1027]{cohn2017}, writing \(G(r)\) in ordinary radius.
We have \(\widehat G\ge0\), \(G(0)=\widehat G(0)=1\) and \(G(r)\le0\) for \(r\ge2\).
Also \(G(2)=0\), \(G'(2)=-1/16380\), and Fourier inversion gives
\(|G''(r)|\le-G''(0)=14347/2730<5.26\).
Consequently \(q(u)=G(\sqrt u)\) has \(|q''(u)|<.4\) for
\(|u-4|\le8\cdot10^{-6}\) by differentiation.
Indeed \(|G'(\sqrt u)|<.001\) by the mean value theorem and
\[
 |q''(u)|\le\frac{5.26}{4u}+\frac{.001}{4u^{3/2}}.
\]
Poisson summation and Taylor expansion give
\(0\le\sum_i q(r_i)\le-\sum_i\delta_i/65520+.2V\), hence
\(\sum_i\delta_i\le14000V\).

Put \(K(y)=\tfrac{1024}{9}y(y-1/16)^2\), \(y=z^2\).
Set \(F(y)=(y-1/4)K(y)\). The constant Gegenbauer coefficients of \(K,F\) are \(4700/N,75/N\), respectively.
In degrees \(2,4,6,8\) the ratios of the coefficients of \(K\)
to those of \(F\) are \(44/3,374/57,72/29,0\) by the recurrence.
All the indicated coefficients of \(F\) are positive.
Evaluate both at \(y=z_{ij}^2\). Here \(z_{ij}\) is the cosine between \(x_i,x_j\). For the all-ones vector
\(\mathbf 1\) and matrix \(J\), put \(K_*=K-(4700/N)J\) and
\(F_*=F-(75/N)J\). The coefficient ratios above give
\(0\preceq K_*\preceq15F_*\). Hence for \(E=\mathbf 1\T F_*\mathbf 1
=\sum_{i\ne j} F_{ij}\ge0\) we have
\(\left|(K_*\mathbf 1)_i\right|\le\sqrt{1500E}\)
by Cauchy--Schwarz and \(K(1)=100\).

By the parallelogram identity, at most one choice of sign on an
edge gives a short vector. The resulting third vertex completes an
additive triangle. Each of its edges determines the same triangle.
Consequently these triangles partition the edges.
For an additive triangle write \((a,b,c)=(\delta_i,\delta_j,\delta_k)\), \(S=a^2+b^2+c^2\) and \(L_0=(a+b-2c)/16\). Then
\[
 z_{ij}^2-\tfrac14-L_0
 =\frac{(a+b-c)^2-ab-(a+b-2c)(a+b+ab/4)}{4r_i r_j}.
\]
The numerator has absolute value at most
\((3+1/2+\sqrt6(\sqrt2+4\cdot10^{-6}))S\) by Cauchy--Schwarz,
so the quotient has absolute value at most \(S/8\).
Thus \(|z_{ij}^2-1/4|\le.154\sqrt S\).
The derivative of \(K\) in \(z^2\) there has absolute value below 16,
giving \(|K_{ij}-1|\le 2.5\sqrt S<4\cdot10^{-5}\) and
\(|F_{ij}-L_0|\le(1/8+16\cdot.154^2)S<S\) when \(S>0\).
On nonedges \(z_{ij}^2\le((8+16\cdot10^{-6}-4.17)/
(2(4-8\cdot10^{-6})))^2<.23\), so \(F_{ij}\le-.02K_{ij}\).
Summing around each additive triangle cancels the linear terms. Summing over
ordered pairs, with \(R'\) the sum of \(K_{ij}\) on ordered nonedges,
gives \(E+.02R'\le3NV<1.8\cdot10^{-5}\).
To justify the last estimate, note that each vertex occurs as a first endpoint \(d_i\) times, as a
second endpoint \(d_i\) times and as the third vertex \(d_i\) times,
where \(d_i\) is its degree. Thus the sum of \(S\) over the ordered
edges is \(3\sum_i d_i\delta_i^2\le3NV\).

Since \(K(1)=100\), the sum of the off-diagonal entries in row \(i\)
is \(4600+(K_*\mathbf 1)_i\). Its difference from \(d_i\) is at most
\(R'+4\cdot10^{-5}d_i\). The degree \(d_i\) therefore satisfies
\(|d_i-4600|\le .165+.0009+4\cdot10^{-5}d_i\), hence \(d_i=4600\).
For the adjacency matrix \(T\), absolute row sums of \(K-100I-T\)
are below .185. Thus \(\lambda_{\min}(T)>-101\) by \(K\succeq0\).
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{sharp:pair}]
Apply Lemma~\ref{sharp:graph} using \eqref{sharp:small}.
For each edge, use the third vertex of its additive triangle to write the squared area as
\((2r_i r_j+2r_i r_k+2r_j r_k-r_i^2-r_j^2-r_k^2)/4
\le(r_i+r_j+r_k)^2/12\).
Hence \(\delta_i+\delta_j+\delta_k\ge0\). At fixed \(i\) the map
\(j\leftrightarrow k\) is an involution on its neighbors, by taking
the reverse sum or difference. Thus \(\eta=(4600I+2T)\delta\ge0\)
entrywise. It follows that
\[
 4000V\le\delta\T\eta\le10^{-6}\ba\T\eta
 =.0138\sum_i\delta_i\le193.2V ,
\]
forcing \(V=0\). Hence \(m(L)=4\).
Uniqueness for lattice packing in dimension 24 \cite{cohn2009}
finishes the proof.
\end{proof}

\section{The sharp rank-three bound in dimension 24}\label{sec:triple}
\begin{theorem}\label{sharp:triple}
Every lattice of covolume one in dimension 24 satisfies \(d_3(L)\le32\),
with equality precisely for lattices isometric to \(\La\). In particular
\(\gamma_{24,3}=32\).
\end{theorem}

The three-dimensional Hermite inequality, \(\gamma_3^3=2\),
implies \(d_3(\La)\ge4^3/2=32\).
We again use \(\sqrt2D_{24}\subset\La\).
The vectors
\[
 \sqrt2(e_1-e_2),\qquad\sqrt2(e_2-e_3),\qquad\sqrt2(e_2+e_3)
\]
have Gram matrix and determinant
\[
 \begin{pmatrix}4&-2&-2\\-2&4&0\\-2&0&4\end{pmatrix},
 \qquad 32 .
\]
This proves the lower bound.

For the upper bound, assume \(d_3(L)\ge32\) and project along each
short line in turn. The main difficulty is multiplicity. A projected
line can have two short lifts up to sign, and counting the lifts
separately would count that line twice. The two lifts and the line of
projection form an additive triangle. Counting its three edges
together gives an upper bound for a weighted sum over short lines.
The Fourier comparison and Lemma~\ref{sharp:graph} then reduce
the proof to one inequality at each vertex of the graph.

\subsection{Short vectors and their projections}\label{sharp:lifts}
Normalize \(\vol L=1\). Projection along a shortest vector of squared
length \(m=m(L)\) gives a lattice of covolume \(1/\sqrt m\).
By Proposition~\ref{sharp:aux} we have
\[
 32\le\gamma_{23,2}m^{21/23},\qquad
 m>(800/281)^{23/21}>3.14527 .
\]
Write \(N=98280,\ \eps=10^{-19},\ R=4.28\). Use \(s(x)=(\pi/\lambda)\|x\|^2\) where
\(1<\pi/\lambda<1+10^{-25}\) is specified in Section~\ref{sharp:laguerre}. Choose
representatives \(x_1,\ldots,x_n\) modulo sign of all nonzero vectors
with \(s_i=s(x_i)\le R\). They are primitive and on distinct lines,
since \(4m>R\). Until we apply Lemma~\ref{sharp:graph}, measure all lengths
in the rescaled metric. In this metric the squared minimum is
greater than \(3.145\) and all independent triples still have Gram
determinant at least 32.

Fix \(i\), put \(a=s_i\), and project along \(x_i\). A nonzero
projection has squared length at least \(3.145-a/4\), by shifting
a lift by a multiple of \(x_i\). Thus the projections of all
\(x_j\), \(j\ne i\), are primitive, since \(4(3.145-R/4)>R\).
Orient the projections on each line consistently. Primitivity makes
these projections equal, so their lifts differ by integer multiples
of \(x_i\). A difference of two or more steps would force one lift
to have squared length at least
\(a+3.145-a/4>R\). Thus every represented projected line has one or two lifts.

Call \(i,j\) adjacent if one of \(x_i\pm x_j\) is short, meaning that its
scaled squared length is at most \(R\). At most one sign works by
the parallelogram law. That choice determines a third vertex \(k\).
The edges partition into these additive triangles, since each of the
three edges determines the same triple. At \(i\), the projected lines with two short lifts correspond
bijectively to the triangles through \(i\). The remaining projected
lines correspond bijectively to nonneighbors other than \(i\).

For cosines \(z_{ij}\) put \(A_{ij}=s_i s_j(1-z_{ij}^2)\).
On a triangle with squared lengths \(a,b,c\) all three values equal
\[
 A=ab-(a+b-c)^2/4 .
\]
On a nonedge \(z_{ij}^2\le(a+b-R)^2/(4ab)\), since both sums and
differences have squared length greater than \(R\).

\subsection{Two bounds on the projected lines}
Use \([u]_+=\max(u,0)\) and define
\[
 H_a(A)=[100-11A^2/(4a)]_+,\qquad
 J_a(A)=[2300-275A^2/(4a)]_+ .
\]
Project along \(x_i\) with \(s_i=a\) and choose just one lift
for each projected line that has a short lift. We claim that
\begin{equation}\label{sharp:projected}
 {\sum_{\rm lines}H_a(A_{ij})\le2300,\qquad
 \sum_{\rm lines}J_a(A_{ij})\le2300.}
\end{equation}
Here \(t_j=A_{ij}/a\) is the squared projected length. For different
projected lines of cosine \(z\), the triple assumption gives
\[
 q_{jk}(1-z^2)\ge1,\qquad q_{jk}=a t_jt_k/32 .
\]
Apply Lemma~\ref{sharp:single} in dimension 23 with parameters \(t_j\)
and \(g=32/a\). For the first inequality take \(k=z^2\), \(\beta=22/25\),
\(a_0=1/23\), and for the second take \(k=1\), \(\beta=22/23\), \(a_0=1\).
The Gegenbauer recurrence verifies the hypotheses in each case.
The normalization 2300 in the lemma gives both bounds.
This proof applies in the original metric as well, using the same lines.

\subsection{A kernel with length-dependent coefficients}\label{sharp:kernel}
Write \(y=z^2\), let \(G_j(y)=P_{2j}(z)\) in dimension 24 and put
\[
 K(y)=\tfrac{1024}9 y(y-1/16)^2,\quad
 B(y)=\tfrac{188y-50}3 K(y),\quad
 \theta=1-\frac{7\cdot47}{74.25\cdot46}.
\]
Expand \(K=\sum_{j=0}^3 K_jG_j,\ B=\sum_{j=1}^4 B_jG_j\).
The Gegenbauer recurrence gives nonnegative coefficients,
\(K_0=4700/N\) and zero constant coefficient for \(B\).

The 13 functions \(X_j(s)\), \(0\le j\le12\), on \([3.145,4.28]\)
are specified in \texttt{coefficients.json}. The 23 rows under
\texttt{c} consist of a knot multiplied by \(10^3\), then the
13 values multiplied by \(10^9\). Interpolate linearly except on
the two intervals incident to 4. On these intervals interpolate
quadratically through both endpoint values, imposing derivative
\(\texttt{dv}[\lfloor j/4\rfloor]/10^9\) at 4 for \(0\le j<12\)
and zero for \(j=12\). Indexing starts at zero.

For squared lengths \(a,b\) define
\begin{align*}
 P(a,b,y)={}&\sum_{j=0}^3 K_jG_j(y)
 \big(X_j(a)X_j(b)+X_{8+j}(a)X_{8+j}(b)\big)\\
 &+\theta\sum_{j=1}^4 B_jG_j(y)X_{3+j}(a)X_{3+j}(b).
\end{align*}
Each summand is positive semidefinite on the lines by diagonal
congruence. Thus, writing \(P_{ij}=P(s_i,s_j,z_{ij}^2)\) and
\(g=X_0\), we have
\begin{equation}\label{sharp:diag}
 \sum_{ij}P_{ij}\ \ge\ \frac{4700}{N}\left(\sum_i g(s_i)\right)^2 .
\end{equation}
For short vectors the functions attached to different degrees
can vary independently. On \([3.9,4.28]\) they agree within each block of four.
Putting \(h=X_4,\ \ell=X_8\), when both arguments lie there we have
\[
 P(a,b,y)=K(y)\left(g(a)g(b)+\ell(a)\ell(b)
        +\theta\tfrac{188y-50}3 h(a)h(b)\right).
\]
This preserves the zeros at \(y=0,1/16\) of the Leech configuration.
At \(s=4\), the three functions take the values \(1,1,0\), respectively.

\subsection{Summation over additive triangles and nonedges}
Let \(Q\) be the degree-12 polynomial in Section~\ref{sharp:rad3}. Define
\[
 U(a)=Q(a-4)+.01(a-4)^2,\quad I(a)=X_{12}(a),
\]
\[
 p(a)=\frac{4700(2g(a)-U(a))-P(a,a,1)}{4600}-I(a),\qquad
 D_a(A)=p(a)H_a(A)+I(a)J_a(A).
\]
The next lemma bounds a nonedge individually and the three edges
of a triangle jointly. Section~\ref{sharp:boxes} verifies both comparisons.
All length variables belong to \([3.145,4.28]\).

\begin{lemma}\label{sharp:finite}
We have \(p(a),I(a)\ge0\). For
\(0\le y\le(a+b-R)^2/(4ab)\) and \(A=ab(1-y)\),
\begin{equation}\label{sharp:nonedge}
 P(a,b,y)\le D_a(A)+D_b(A).
\end{equation}
For \(A=ab-(a+b-c)^2/4\), the cyclic sum satisfies
\begin{equation}\label{sharp:tri}
 \sum_{\rm cyc}P\left(a,b,\frac{(a+b-c)^2}{4ab}\right)
 \le D_a(A)+D_b(A)+D_c(A).
\end{equation}
\end{lemma}

Sum \eqref{sharp:nonedge} over unordered nonedges and \eqref{sharp:tri} over additive triangles.
Every unordered pair occurs once. At a fixed vertex \(i\) the
right side contains exactly one term \(D_{s_i}(A_{ij})\) per
represented projected line, by Section~\ref{sharp:lifts}. A nonedge contributes once at each endpoint. In a triangle the two
neighbors of each vertex project to the same line, so the triangle
also contributes just once at that vertex.
By \eqref{sharp:projected}, multiplying by two for ordered pairs yields
\[
 \sum_{i\ne j}P_{ij}\le4600\sum_i\big(p(s_i)+I(s_i)\big).
\]
Adding the diagonal and using \eqref{sharp:diag} now gives
\[
 \frac{4700}{N}\left(\sum_i g(s_i)\right)^2
 \le 4700\sum_i\big(2g(s_i)-U(s_i)\big).
\]
Completing the square gives the bound over the full length interval
\begin{equation}\label{sharp:usum}
 {\displaystyle
 \sum_i U(s_i)\le N-\frac1N\left(\sum_i g(s_i)-N\right)^2\le N.}
\end{equation}

\subsection{The radial comparison for triples}\label{sharp:rad3}
Define \(Q(x)=10^{-8}\sum_{j=0}^{12} q_j x^j\), with the coefficients
listed in increasing order,
\begin{align*}
 (q_0,\ldots,q_3)&=(100000000,-700000000,1704953008,-2271422267),\\
 (q_4,\ldots,q_7)&=(1961887680,-1199489685,547678300,-193822648),\\
 (q_8,\ldots,q_{12})&=(54814181,-12793781,2574494,-475761,86933).
\end{align*}
The function \(f=f_7\) from \eqref{sharp:partners} satisfies
\begin{align*}
 \widehat f&\ge0,\qquad \widehat f(0)-f(0)\ge2N(1-\eps),\\
 f(x)&\le0 &&\text{if }s(x)\ge4.268,\\
 f(x)&\le Q(s(x)-4)+\eps &&\text{if }|s(x)-4|\le.855 .
\end{align*}
The first two lines follow from Section~\ref{sharp:laguerre}.
To prove the last inequality, recall the polynomial \(B_D\)
of that section and put \(D=7\), \(h=s-4\).
Put \(r=.855\) and \(w(h)=B_D(h)\sum_{j=0}^{60}(-\lambda h)^j/j!\).
The error from this exponential truncation on \(|h|\le r\)
is bounded by
\[
 E=\frac{27\cdot3^{61}}{61!}\sum_j |[h^j]B_D|r^j
\]
since \(\lambda r<3\) and \(e^3<27\). Set \(v_j=[h^j](w-Q)\).
Exact rational checks give
\[
 E+|v_0|+r|v_1|<\eps,\qquad v_2+\sum_{j>2}|v_j|r^{j-2}<0.
\]

Multiplying the second inequality by \(h^2\) and adding the first
proves the remaining comparison. Here \(x\) lies in the original
unscaled space.
Put \(W=\sum_i(s_i-4)^2\). Poisson summation for \(L\) and \eqref{sharp:usum}
give
\[
 N(1-\eps)\le\sum_i f(x_i)
 \le\sum_i U(s_i)-.01W+n\eps
 \le N-.01W+n\eps .
\]
In particular
\begin{equation}\label{sharp:W}
 {\displaystyle W\le100(N+n)\eps.}
\end{equation}

The displayed coefficients imply \(|U(s)-1|\le100|s-4|\)
by the triangle inequality on \(|s-4|\le.855\).
Cauchy--Schwarz and \eqref{sharp:usum} give \(n\le N+100\sqrt{nW}\).
If \(n\ge2N\), \eqref{sharp:W} would imply \(n/2\le100n\sqrt{150\eps}\),
which is impossible. Thus \(n<2N\), so \eqref{sharp:W} yields
\[
 W<3\cdot10^{-12},\qquad 100\sqrt{nW}<.077 .
\]
The opposite bound \(N(1-\eps)\le n(1+\eps)+100\sqrt{nW}\)
follows from the radial comparison. Integrality now forces \(n=N\).

\subsection{Equality}
\begin{proof}[Conclusion of the proof of Theorem~\ref{sharp:triple}]
Set \(r_i=\|x_i\|^2\), \(\delta_i=r_i-4\), and \(V=\sum_i\delta_i^2\).
Undoing the rescaling gives \(V<4\cdot10^{-12}\) and
\(|\delta_i|<2\cdot10^{-6}\). All nonzero vectors outside the
chosen pairs have squared length greater than \(4.17\).
Lemma~\ref{sharp:graph} therefore applies, with the same adjacency
matrix \(T\) as in Section~\ref{sharp:lifts}.
Apply \eqref{sharp:projected} in the original metric to the neighbors of \(i\).
Each projected line occurs twice among these neighbors. Thus
\[
 \sum_{j\sim i}[100-(11/4)r_i t_j^2]_+\le4600.
\]
Here \(t_j\) is the squared length of the projection in the original
metric. Replacing each positive part by its argument and using the
degree of the vertex gives \(\sum_{j\sim i}(r_it_j^2-36)\ge0\).
For the associated triangle, put \((a,b,c)=(\delta_i,\delta_j,\delta_k)\)
and \(S=a^2+b^2+c^2\). Then
\[
 t_j=3+(b+c)/2-a/4-(b-c)^2/(4r_i),\quad
 |r_i t_j^2-36-3a-12(b+c)|\le20S .
\]
Indeed, put \(u=(b+c)/2-a/4\) and \(v=(b-c)^2/(4r_i)\).
The remainder is \(6au-6r_i v+r_i(u-v)^2\).
Now \(|u|\le.75\sqrt S\), \(0\le v\le.126S\), and
\(\sqrt S\le\sqrt V<2\cdot10^{-6}\), which give the stated bound.
The map \(j\leftrightarrow k\) pairs the neighbors of \(i\).
Thus \(\eta=(13800I+24T)\delta\) satisfies \(\eta+e\ge0\) entrywise
for \(e_i=20\sum_{j\sim i}S\), and \(\sum_i e_i=276000V\). Regularity gives \(\sum_i\eta_i=124200\sum_i\delta_i\).
The eigenvalue estimate supplies a lower bound for the quadratic form.
For the upper bound, use the nonnegativity of \(\eta+e\), write
\(\delta\T\eta=\delta\T(\eta+e)-\delta\T e\), and apply
\(\|\delta\|_\infty<2\cdot10^{-6}\) to both terms. For \(V>0\),
\[
 11376V\le\delta\T\eta
 \le 2\cdot10^{-6}\left(124200\sum_i\delta_i+552000V\right)
 \le3478.704V<3480V .
\]
This contradiction gives \(V=0\). The squared minimum is
therefore four and the uniqueness theorem for optimal lattice packing
in dimension 24 \cite{cohn2009} finishes the proof.
\end{proof}

\subsection{Verification of the angular comparisons}\label{sharp:boxes}
We prove Lemma~\ref{sharp:finite} using \texttt{tri\_check.py}
and \texttt{nonedge.py}. Both use the same 23 knots and the degree-12
polynomial of Section~\ref{sharp:rad3}. The entries under \texttt{c} and \texttt{dv}
are integer data. The checks cover closed intervals, including the points where a
positive part switches between zero and its argument.

\paragraph{Arithmetic.}
Map each box to \([-1,1]^3\) by a separate affine substitution in
each variable. Retain a polynomial of total degree at most two
in these variables and a scalar error. All entries are integers
with common denominator \(10^{24}\). The error bounds the sum of
absolute coefficient errors in the full power series, including
all discarded terms. The order of coefficients is
\[
 1,x,y,z,x^2,y^2,z^2,xy,yz,zx .
\]
Round each retained coefficient with error at most one unit.
When multiplying polynomials let \(a_i,b_i\) be the sums of absolute
coefficients of the homogeneous parts of degree \(i\) and \(e,f\)
their respective errors, in real units. Add an error of
\[
 e(b_0+b_1+b_2+f)+(a_0+a_1+a_2)f+a_1b_2+a_2(b_1+b_2)
\]
before accounting for rounding. This follows by the triangle
inequality for coefficient sums. For \(1/(c+rt)\), \(c>r\ge0\), the
tail after the quadratic term costs \(r^3/(c^3(c-r))\).

\paragraph{Sign test.}
Subtract the error from the constant coefficient of a lower
polynomial. Test its tensor Bernstein coefficients of degrees
\((2,2,2)\). For each variable the coefficient triples for
\(1,t,t^2\) on \([-1,1]\) are \((1,1,1),(-1,0,1),(1,-1,1)\).
Nonnegative coefficients suffice by nonnegativity of the Bernstein
basis. If the test fails, subdivide and repeat.

The univariate tests first prove \(p,I\ge0\). Consequently, in a
lower bound for \(D_a(A)\), each positive part may be replaced by
either zero or its untruncated argument. The verifier fixes the
choice when its sign is determined and otherwise accepts a box
if any one choice works throughout. Signs are tested by comparing
the absolute constant term with the sum of all other absolute
coefficients and the error.

\paragraph{Triangles.}
Test \eqref{sharp:tri} on every unordered triple of knot intervals, allowing
repetitions. Symmetry suffices. For each pair, the code expands
\(-P\) in \(y-1/4\) before substituting the corresponding squared
cosine. It verifies the right side minus the left side by the preceding arithmetic.

The equality point needs an additional test. Set \(a=b=c=s\).
Near 4 the difference per vertex on this diagonal is
\[
 p(s)(100-99s^3/64)-g(s)^2-\ell(s)^2+\theta h(s)^2 ,
\]
since \(I=0\), \(y=1/4\), and \(A=3s^2/4\). We have
\(p(4)=1-\theta\) and
\[
 p'(4)=\frac{4700(2g'(4)+7)-200g'(4)-9200\theta h'(4)}{4600}.
\]
The displayed difference has zero derivative at 4 by the
choice of \(\theta\), as is its value. Symmetry and matching
first derivatives across the knot give vanishing of all linear
terms on every branch.

Extend each incident polynomial branch to the cube of radius
\(3/102400\) about \((4,4,4)\). The active positive parts are fixed
there. In centered unit coordinates \(t\), after exact cancellation
of degrees zero and one, the error costs at most \(e\|t\|^2\), since
every remaining monomial has degree at least two. The verifier
subtracts \(e\) from each diagonal entry of the quadratic form
and checks its three leading principal minors are positive.
This proves the comparison on the central cube.

\paragraph{Nonedges.}
Write \(Y=(a+b-R)^2/(4ab)\).
For \(a,b\ge3.9\), the factored form in Section~\ref{sharp:kernel} and the verified inequality \(h\ge0\)
reduce the test to nonpositivity of the bracket at \(Y\).
For a smaller first argument and \(a\le b\), test \eqref{sharp:nonedge} by substituting
\(y=tY\), \(0\le t\le1\), with the following refinement on the
last interval before 3.9.

If \(a\in[3.85,3.9]\), \(b\ge3.85\), then \(Y>.13\). On
\([.13,Y]\) substitute \(y=.13+t(Y-.13)\). On \([0,.13]\) prove
\(P\le0\) by linear interpolation in \(a\), and also in \(b\)
if \(b\le3.9\). With both arguments in that interval this uses three
distinct corners. The mixed corner follows from the test at
\(a=3.85,\ b\ge3.9\), and the upper corner from the factored form.
The code tests the lower corner separately.
The triangle comparison uses \(13\,559\) terminal boxes, and the
nonedge comparison uses \(44\,257\). These checks complete the proof
of Lemma~\ref{sharp:finite}.
\endgroup

\section{The fourth minimum in dimension 24}\label{sec:four}
Rank four is the first case in dimension 24 in which our bounds
leave a gap. We normalize \(\La\) to have covolume one.
\begin{theorem}\label{four:main}
The global bound and the value on the Leech lattice are
\[
     64=d_4(\La)\le\gamma_{24,4}<83 .
\]
If \(L\) has covolume one and \(d_4(L)\ge64\), then either \(L\)
is isometric to \(\La\), or
\[
 \left(\frac{80}{37}\right)^{23/20}<m(L)<3.7055,\qquad
 d_2(L)>\left(\frac{64}{10.5455}\right)^{11/10}.
\]
The bound on \(d_2(L)\) also holds for \(\La\).
\end{theorem}

The Hermite inequality with \(\gamma_4^4=4\) gives
\(d_4(\La)\ge4^4/4\). In its usual coordinates the Leech lattice
contains \(\sqrt2D_{24}\) \cite{conway1999} and hence a copy of
\(\sqrt2D_4\) with Gram determinant \(2^4\cdot4=64\).

The two lower thresholds follow from the auxiliary bounds
\(\gamma_{23,3}<29.6\) and \(\gamma_{22,2}<10.5455\)
proved in Appendices~\ref{sec:aux233} and~\ref{sec:multiLow}.
Indeed, projecting along sublattices of ranks one and two gives
\begin{equation}\label{four:proj}
 d_4(L)<29.6\,m(L)^{20/23},\qquad
 d_4(L)<10.5455\,d_2(L)^{10/11}.
\end{equation}
Here \(64/29.6=80/37\), so the first threshold is
\(2.427289081627\ldots\). The upper threshold follows from
Theorem~\ref{thm:joint} below. We first prove the strict global
bound, improving on the estimate
\(29.6\cdot4^{20/23}\) obtained from \eqref{four:proj}
and the Hermite constant in dimension 24.

The proof uses two successive projections. The first produces
short lines in dimension 23. The second constrains the angles
between these lines. We derive the angular constraint first.
The data files for this section are in \texttt{certificates/four/}.

\subsection{Weighted short-line bounds in dimension 23}\label{four:lines}
Let \(\Gamma\) be a Euclidean lattice of dimension 23 with
\(d_3(\Gamma)\ge1\) and \(d_2(\Gamma)\ge.78\), where \(d_j\) denotes
the least Gram determinant of \(j\) independent vectors. Write
\([x]_+=\max(0,x)\). For each line through the origin represented
by a nonzero lattice vector, let \(t_i\) denote the squared length
of its primitive vector. We prove
\[
 \boxed{\displaystyle
 \sum_i B[1-(t_i/T)^2]_+\le2300}
 \]
 \[
 (B,T)\in\{(38,1.123),(42,1.120),(340,1.050),(420,1.040)\}.
\]
The conclusion applies to any subset of the represented lines.

\paragraph{Projection.}
Choose one primitive vector on each line with \(t_i\le T\).
If one squared length is below \(.65\), the inequality
\(.65\cdot1.123<.78\) rules out a second line, and the result follows.
We may therefore assume that all squared lengths lie in
\([.65,T]\). Fix a center of squared length \(s\) and project
the other vectors orthogonally to its complement. If the squared
cosine with the center is \(y\) and the other squared length is
\(t\), the projected squared length is \(u=t(1-y)\).
The projected lattice has squared minimum at least \(.78/s\).
The projections under consideration are primitive since
\(4\cdot.78>1.123^2\).

Orient lifts on the same projected line to agree after projection.
Their differences are integer multiples of the primitive center.
If two lifts differ by at least two steps, one has squared length
at least \(s+.78/s\ge2\sqrt{.78}>T\). Thus there are at most two
lifts per line. For either of two lifts, the other has squared
length at most \(T\), so
\[
 y\ge\frac{(s+t-T)^2}{4st}
 \ge\left(1-\frac{1.123}{2\sqrt{.78}}\right)^2>.13 .
\]
In particular \(y<.13\) guarantees a single lift.

Choose one representative from each projected line. If two
distinct such lines have cosine \(z\) and squared lengths \(u,v\),
then \(q(1-z^2)\ge1\), where \(q=suv\), by the triple hypothesis.
For \((k(z),\beta)=(z^2,7/8)\) or \((1,21/22)\), restrict to the
lines with \(\beta su^2<1\). The matrix with entries
\[
 k(z)\frac{1-q(1-z^2)}{1-\beta q}
 =k(z)+\frac{q}{1-\beta q}\big(z^2k(z)-(1-\beta)k(z)\big)
\]
is nonpositive off the diagonal and dominates \(a_0\) times the
all-ones matrix in positive semidefinite order, with \(a_0=1/22\)
or \(1\), respectively. Indeed, in dimension 22 the normalized
Gegenbauer polynomials satisfy \(P_0=1,\ P_1=z\) and
\[
 zP_j=\frac{j+20}{2j+20}P_{j+1}+
       \frac{j}{2j+20}P_{j-1}\qquad (j\ge1).
\]
By the recurrence, both \(k\) and the bracket have nonnegative
Gegenbauer coefficients, with constant terms \(a_0\) and zero,
respectively. The matrix bound now follows from the spherical
harmonic addition formula, the geometric series for
\(q/(1-\beta q)\) and the Schur product theorem. The series converges
because \(q\) is the geometric mean of the two diagonal values.
Testing against the vector of reciprocal diagonal entries gives
\(\sum_u[1-\beta su^2]_+\le1/a_0\).

Define \(\nu(y)=1\) for \(y<.13\), and \(2\) otherwise, and put
\[
 h(s,t,y)=\frac{[1-(7/8)st^2(1-y)^2]_+}{22\nu(y)},\qquad
 j(s,t,y)=\frac{[1-(21/22)st^2(1-y)^2]_+}{\nu(y)} .
\]
After restoring all lifts, we sum \(h\) and \(j\) separately over
the other lines at each center. Both sums are at most one.
Rounding both squared lengths up to multiples of \(.001\) while
keeping \(y\) fixed cannot increase either weight. The rounded
lengths still satisfy \(st(1-y)\ge.78\).

\paragraph{Combining the bounds.}
For a rounded length \(s\) define \(f_s=B(1-((s-.001)/T)^2)\).
The table in \texttt{d4wide.json} specifies rational numbers
\(g_s,u_s,v_s,q_s\), with
\[
 p_s=2g_s-f_s-\frac{g_s^2+u_s^2+v_s^2}{2300}-q_s .
\]
Here \(u_s\) is a coefficient unrelated to the earlier projected
length. The verifier \texttt{d4wide.py} proves \(p_s,q_s\ge0\) and
the following inequalities for every rounded pair and every
\(0\le y\le1-.78/(st)\).
\begin{align*}
 P(s,t,y)&=g_sg_t+u_su_t\frac{23y-1}{22}
           +v_sv_t\frac{675y^2-150y+3}{528}\\
 &\le1150\big(p_s h(s,t,y)+q_s j(s,t,y)
              +p_t h(t,s,y)+q_t j(t,s,y)\big).
\end{align*}
The two angular factors are the degree-two and degree-four
normalized Gegenbauer polynomials in dimension 23, evaluated at
the cosine. Write \(s_i\) for the rounded lengths. The addition
formula gives a lower bound \((\sum_i g_{s_i})^2\) for the sum
of \(P\) over all ordered pairs including the diagonal.
The off-diagonal upper bound is \(2300\sum_i(p_{s_i}+q_{s_i})\).
Adding the diagonal and completing the square gives
\[
 \sum_i f_{s_i}\le2300-\frac{1}{2300}
             \left(\sum_i g_{s_i}-2300\right)^2\le2300 .
\]
Since \(t_i\ge s_i-.001\), this proves the claimed bound.

\paragraph{Exact finite verification.}
The table is indexed by \(B\). Each row gives \(1000s\) followed
by the four coefficients multiplied by \(10^{10}\). Interpolate
linearly between rows and round each interpolated coefficient down
to a multiple of \(10^{-10}\). The verifier clears denominators
using integers. For each unordered rounded pair it subdivides
the allowed \(y\)-interval at \(.13\) and near the four possible
zeros of the positive parts, rounding their locations up to
multiples of \(10^{-13}\) by integer square roots. The upper endpoint
is also rounded up. The larger divisor at \(.13\) is checked there.

On each closed subinterval replace every positive part by either
zero or its untruncated argument according to its midpoint sign.
Both replacements are lower bounds throughout that subinterval,
so the exact location of a zero is immaterial. Use the smaller
divisor only on the side \(y<.13\), testing the separate right-hand
bound at the switch. The resulting quadratic lower bound for the
difference is tested at both ends and, if convex with interior
vertex, also at its vertex. This permits either sign of \(v_s v_t\).
The four tables require \(121232,\ 116662,\ 39716,\ 33460\) quadratic
interval tests in the order displayed above.

\subsection{Projection in dimension 24}\label{four:lifts}
Suppose for a contradiction that \(L\) has covolume one and
\(d_4(L)\ge G=83\). By \eqref{four:proj},
\[
 m>(G/30)^{23/20}>3.22 .
\]
Projection along a primitive triple realizing \(d_3(L)\) gives a
lattice of dimension 21 and covolume \(d_3(L)^{-1/2}\).
The Blichfeldt estimate \(\gamma_{21}<3.8\) of Appendix~\ref{sec:aux233} yields
\[
 G\le d_4(L)\le\gamma_{21}\,d_3(L)^{20/21},
 \qquad d_3(L)>(G/3.8)^{21/20}.
\]

Write \(N=98280,\ \eps=10^{-19},\ R=4.28\). All terminating decimals
denote rational numbers. Use \(s(x)=(\pi/\lambda)\|x\|^2\) where
\(1<\pi/\lambda<1+10^{-25}\) is specified in Section~\ref{sharp:laguerre}. Choose
representatives \(x_1,\ldots,x_n\) modulo sign of all nonzero vectors
with \(s_i=s(x_i)\le R\). They are primitive and on distinct lines,
since \(4m>R\). Regard the scaling of squared lengths as a common
change of metric until we use Poisson summation. In this metric the minimum is
greater than \(3.22\) and the determinant bounds for triples and quadruples remain valid.

Fix \(i\), put \(a=s_i\), and project along \(x_i\). A nonzero
projection has squared length at least \(3.22-a/4\), by shifting
a lift by a multiple of \(x_i\). Thus the projections of all
\(x_j\), \(j\ne i\), are primitive, since \(4(3.22-R/4)>R\).
After orienting equal projected directions alike, distinct lifts
differ by integer multiples of \(x_i\). A difference of two or more
steps would force one squared length to be at least
\(a+3.22-a/4>R\). Thus every represented projected line has one or two lifts.

Call \(i,j\) adjacent if one of \(x_i\pm x_j\) is short, meaning that its
scaled squared length is at most \(R\). At most one choice works by
the parallelogram law. That choice determines a third vertex \(k\).
The edges partition into these additive triangles, since each of the
three edges determines the same triple. At \(i\), each triangle through
\(i\) gives one double lift and conversely. The remaining projected
lines correspond bijectively to nonneighbors other than \(i\).

For cosines \(z_{ij}\) put \(A_{ij}=s_i s_j(1-z_{ij}^2)\).
On a triangle with squared lengths \(a,b,c\) all three values equal
\[
 A=ab-(a+b-c)^2/4 .
\]
On a nonedge \(z_{ij}^2\le(a+b-R)^2/(4ab)\), since both sums and
differences have squared length greater than \(R\).

\paragraph{The two projected weights.}
Fix \(x_i\) with \(a=s_i\), and multiply the projected squared
lengths by \((a/G)^{1/3}\). Denote this 23-dimensional lattice by
\(\Gamma_i\). Projection and the Gram determinant identity show
\[
 d_3(\Gamma_i)\ge\frac{G}{a}\frac{a}{G}=1,\qquad
 d_2(\Gamma_i)>
 \frac{(G/3.8)^{21/20}}{G^{2/3}R^{1/3}}>.78 .
\]
The projection of \(x_j\) now has squared length
\(r_a(A)=A/(G^{1/3}a^{2/3})\) with \(A=A_{ij}\).
By Section~\ref{four:lines}, the functions
\[
 H_a(A)=38[1-(r_a(A)/1.123)^2]_+,\qquad
 J_a(A)=340[1-(r_a(A)/1.05)^2]_+
\]
satisfy, with one term per distinct projected line,
\begin{equation}
 \sum H_a(A)\le2300,\qquad \sum J_a(A)\le2300 .\label{four:e1}
\end{equation}
The two original short vectors over a double lift have the same
\(A\), so either gives the same term.

\paragraph{A kernel with length-dependent coefficients.}

Write \(y=z^2\), let \(G_j(y)=P_{2j}(z)\) in dimension 24 and put
\[
 K(y)=\tfrac{1024}9 y(y-1/16)^2,\quad
 B(y)=\tfrac{188y-50}3 K(y),\quad
 \theta=1-\frac{7\cdot47}{74.25\cdot46}.
\]
Expand \(K=\sum_{j=0}^3 K_jG_j,\ B=\sum_{j=1}^4 B_jG_j\).
The recurrence of Section~\ref{sec:tools} gives nonnegative coefficients,
\(K_0=4700/N\) and zero constant coefficient for \(B\).

The 13 functions \(X_j(s)\), \(0\le j\le12\), on \([3.22,4.28]\)
are specified in \texttt{coefficients.json}. The 26 rows under
\texttt{c} consist of a knot multiplied by \(10^3\), then the
13 values multiplied by \(10^9\). Interpolate linearly on every knot interval. Indexing starts at zero.

For squared lengths \(a,b\) define
\begin{align*}
 P(a,b,y)={}&\sum_{j=0}^3 K_jG_j(y)
 \big(X_j(a)X_j(b)+X_{8+j}(a)X_{8+j}(b)\big)\\
 &+\theta\sum_{j=1}^4 B_jG_j(y)X_{3+j}(a)X_{3+j}(b).
\end{align*}
Each summand is positive semidefinite on the lines by diagonal
congruence. Thus, writing \(P_{ij}=P(s_i,s_j,z_{ij}^2)\) and
\(g=X_0\), we have
\begin{equation}
 \sum_{ij}P_{ij}\ \ge\ \frac{4700}{N}\left(\sum_i g(s_i)\right)^2 .       \label{four:e2}
\end{equation}

\subsection{Summing over the short vectors}
Let \(Q\) be the degree-12 polynomial of Section~\ref{sharp:rad3}. Define
\[
 U(a)=Q(a-4)+.0001,\quad I(a)=X_{12}(a),
\]
\[
 p(a)=\frac{4700(2g(a)-U(a))-P(a,a,1)}{4600}-I(a),\qquad
 D_a(A)=p(a)H_a(A)+I(a)J_a(A).
\]
The following are the finite comparisons proved in Section~\ref{four:verify}.
All length variables belong to \([3.22,4.28]\).

\begin{lemma}\label{four:angular}
We have \(p(a),I(a)\ge0\). For
\(0\le y\le(a+b-R)^2/(4ab)\) and \(A=ab(1-y)\),
\begin{equation}
 P(a,b,y)\le D_a(A)+D_b(A).                                      \label{four:e3}
\end{equation}
For \(A=ab-(a+b-c)^2/4\), the cyclic sum satisfies
\begin{equation}
 \sum_{\rm cyc}P\left(a,b,\frac{(a+b-c)^2}{4ab}\right)
 \le D_a(A)+D_b(A)+D_c(A).                                       \label{four:e4}
\end{equation}
\end{lemma}

Sum \eqref{four:e3} over unordered nonedges and \eqref{four:e4}
over additive triangles. Each unordered pair occurs exactly once.
At each vertex \(i\), the right side contains one term
\(D_{s_i}(A_{ij})\) per represented projected line, by
Section~\ref{four:lifts}. A nonedge contributes one such term,
whereas the two edges of a triangle at that vertex share a term.
Applying \eqref{four:e1} and doubling to count ordered pairs gives
\[
 \sum_{i\ne j}P_{ij}\le4600\sum_i\big(p(s_i)+I(s_i)\big).
\]
Adding the diagonal and using \eqref{four:e2} now gives
\[
 \frac{4700}{N}\left(\sum_i g(s_i)\right)^2
 \le 4700\sum_i\big(2g(s_i)-U(s_i)\big).
\]
Completing the square proves the required bound over the whole
length interval,
\begin{equation}
 \boxed{\displaystyle
 \sum_i U(s_i)\le N-\frac1N\left(\sum_i g(s_i)-N\right)^2\le N.}    \label{four:e5}
\end{equation}

\subsection{The Fourier comparison}
Take \(Q\) and \(f=f_7\) from Section~\ref{sharp:rad3}.
Their comparison gives
\begin{align*}
 \widehat f&\ge0,\qquad \widehat f(0)-f(0)\ge2N(1-\eps),\\
 f(x)&\le0 &&\text{if }s(x)\ge4.268,\\
 f(x)&\le Q(s(x)-4)+\eps &&\text{if }|s(x)-4|\le.855 .
\end{align*}
In these formulas \(x\) belongs to the original unscaled space.

Poisson summation gives \(2N(1-\eps)\le\sum_{0\ne x\in L} f(x)\).
In particular \(n\ge1\), since all terms beyond the cutoff are
nonpositive. Using \eqref{four:e5} we get
\[
 N(1-\eps)\le\sum_{i=1}^n f(x_i)
 \le \sum_{i=1}^n U(s_i)-n(.0001-\eps)
 \le N-n(.0001-\eps).
\]
This is impossible since \((N+1)\eps<.0001\).
Thus every covolume-one \(L\) satisfies \(d_4(L)<83\).

The supremum is attained by the compactness argument in
Section~\ref{sec:tools}, so \(\gamma_{24,4}<83\).

\subsection{Verification of the angular inequalities}\label{four:verify}
We verify Lemma~\ref{four:angular} by \texttt{tri\_check.py}
and \texttt{nonedge.py}. Both use the 26 knots and the degree-12
polynomial \(Q\). The entries under \texttt{c} are integer data.
The grids used to fit the coefficients included points where
the positive parts change sign. We verify the resulting inequalities
on the entire domain.

Use the same degree-two polynomial arithmetic with remainder
and the same tensor Bernstein sign test as in Section~\ref{sharp:boxes}.
We detail the changes needed for the two projected weights.
The univariate tests first prove \(p,I\ge0\). Consequently, in a
lower bound for \(D_a(A)\), each positive part may be replaced by
either zero or its untruncated argument. The verifier fixes the
choice when its sign is determined and otherwise accepts a box
if any one choice works throughout. Signs are tested by comparing
the absolute constant term with the sum of all other absolute
coefficients and the error.

\paragraph{Domains.}
For \eqref{four:e4} check all choices of three knot intervals up to
permutation. For \eqref{four:e3} choose two intervals up to interchange, and
substitute \(y=t(a+b-R)^2/(4ab)\) for \(0\le t\le1\).
This covers both closed domains. For either test, in \(r_a(A)^2\)
replace the factor \((Ga^2)^{-2/3}\) by the chord interpolating its
values at the two knots, each rounded up to a multiple of \(10^{-24}\).
The script finds the rounded values by integer cubing and comparison.
Convexity of \(a^{-4/3}\) shows that this can only decrease both
weights, giving a sufficient test. For subdivision, bisect a longest
side, weighting the two lengths by three in the nonedge test.
For each comparison the accepted boxes cover the full domain.
The triangle test ends with \(12\,737\) boxes and the nonedge
test with \(260\,248\).

\section{A rigidity criterion for rank four}\label{sec:local}
To prove the upper threshold in Theorem~\ref{four:main}, we will
control the squared lengths of vectors in a single shell.
We first bound the fourth minimum near the Leech lattice, then
show how the shell determines a lattice in that neighborhood.

\subsection{A neighborhood of the Leech lattice}
Write \(\Lambda=\La\) in this section and let
\(\mathcal R_4(L)=\gamma_{24,4}(L)\).

\begin{proposition}\label{four:local}
For any invertible $A$ put
\[
 t=\left\|\frac{24 A^\top A}{\mathrm{tr}(A^\top A)}-I\right\|_F .
\]
Then
\[
 t\le .79\quad\Longrightarrow\quad
 \boxed{\ \mathcal R_4(A\Lambda)\le64\exp(-t/1000).\ }
\]
Here and below $\|\cdot\|_F$ denotes the Frobenius norm.

\end{proposition}
\begin{proof}
By scaling assume $A^\top A=I+tH$ with $\mathrm{tr}H=0$ and
$\mathrm{tr}(H^2)=1$, the case $t=0$ being immediate.
Choose a four-plane supporting $\sqrt2 D_4$ as above.
Let $P$ project orthogonally onto a uniformly chosen plane
in its orbit under $\mathrm{Aut}(\Lambda)$.

By \cite[Cor.~4.7 and the examples following it]{bachoc2002}
this orbit is a Grassmannian \(10\)-design. In particular its
moments through degree three in the entries of \(P\) equal those
of a uniformly distributed four-plane.

Put $Z=\mathrm{tr}(PH)$ and $u=\mathrm{tr}(H^3)\in[-1,1]$. Then
\[
 \mathbb E Z=0,\qquad v=\mathbb E Z^2=\frac{10}{897},
 \qquad w=\frac{\mathbb E Z^3}{v}=\frac8{77}u .
\]
Indeed the second and third moments are symmetric homogeneous
polynomials in the eigenvalues of $H$ and hence, for traceless
matrices, multiples of $\mathrm{tr}(H^2)$ and $\mathrm{tr}(H^3)$.
Evaluate the constants at $H_*=e_1e_1^\top-I/24$, for which these
traces are $23/24$ and $23\cdot22/24^2$. For a uniform four-plane
$P_{11}$ has the beta distribution with parameters $2,10$, as the
sum of four squared coordinates of a uniform unit vector in dimension
24. Its first three moments are $1/6,1/26,1/91$.

The matrix of the quadratic form $f\mapsto\mathbb E[Z f(Z)^2]$
on the orthonormal basis $1,Z/\sqrt v$ is
$\left(\begin{smallmatrix}0&\sqrt v\\\sqrt v&w\end{smallmatrix}\right)$.
Thus some plane has $Z\le-c(u)$ with
\[
 c(u)=\frac{\sqrt{w^2+4v}-w}{2},\qquad
 6c(u)\ge .626-.356u .
\]
The latter follows by squaring
$3\sqrt{w^2+4v}\ge.626+(24/77-.356)u$.
The difference of squares has positive leading coefficient and
negative discriminant.

For the same plane let $U$ have orthonormal columns spanning it.
The Gram determinant of the transformed copy of $\sqrt2D_4$
is $64\det(U^\top(I+tH)U)$.
The arithmetic-geometric mean inequality gives
\[
 \log(\mathcal R_4(A\Lambda)/64)
 \le 4\log(1-tc(u)/4)-\tfrac16\log\det(I+tH).
\]
To control the last term, write $\xi_j$ for the eigenvalues of $H$
and define the convex function
\[
 g_t(x)=\int_0^t\frac{r}{1+rx}\,dr,\quad -1\le x\le1.
\]
The identity $x^2g_t(x)=tx-\log(1+tx)$ and the chord inequality yield
\[
 -\log\det(I+tH)
 =\sum_j\xi_j^2 g_t(\xi_j)
 \le \tfrac{1+u}{2}g_t(1)+\tfrac{1-u}{2}g_t(-1).
\]
For $0<t\le .79$ we have $g_t(1)/t\le.264$ and
$g_t(-1)/t\le.976$. Both ratios increase with $t$ by the integral
formula. At $.79$ these bounds follow from
$\log(1.79)>.58144$ and $\log(100/21)<1.56104$.
For the first use the first three terms of the positive series for
$2\mathrm{arctanh}(79/279)$, and for the second use the exponential
series at $1.56104$ through degree seven.
Consequently
\[
 \log(\mathcal R_4(A\Lambda)/64)
 \le -t c(u)+\tfrac t6(.620-.356u)\le-t/1000 .
\]

\end{proof}

\subsection{Recovering the lattice from one shell}\label{four:recover}
\begin{proposition}\label{four:round}
Suppose a lattice $L$ of covolume one in dimension 24 has
$N=98280$ distinct pairs $\{\pm x_i\}$ of nonzero vectors,
all other nonzero vectors having squared length greater than $4.17$.
Write $r_i=\|x_i\|^2=4+\delta_i$ and assume
\[
 V=\sum_{i=1}^{N}\delta_i^2<6\cdot10^{-11}.
\]
Then $L$ is isometric to $A\Lambda$ for some $A$ with
$t<.001$ as defined above. In particular $d_4(L)\le64$, with
equality precisely for the Leech lattice up to isometry.

\end{proposition}
\begin{proof}
Set $u_i=x_i/\|x_i\|$, $z_{ij}=\langle u_i,u_j\rangle$.
Define
\[
 p(z)=\tfrac{32}3 z(z^2-1/16),\qquad K(z)=p(z)^2,\qquad
 F(z)=(z^2-1/4)K(z).
\]
We use the same letters for the matrices evaluated at $z_{ij}$.

Lemma~\ref{sharp:graph} gives \(d_i=4600\). Write \(E\)
for the sum of the off-diagonal entries of \(F\) and \(R\)
for the sum of \(K_{ij}\) over ordered nonedges. The estimates
in the proof of the lemma give
\[
 0\le E,\quad E+.02R\le3NV<.000018,\quad R<.001.
\]
The coefficients of \(F\) in degrees \(2,4,6,8\) are
\(115/504,21850/4641,3335/126,6670/153\), all greater than
\(.2\). On every additive triangle the estimate in the proof
of the lemma gives
\(\left|K_{ij}-1\right|\le2.5\sqrt S\) for
\(S=\delta_i^2+\delta_j^2+\delta_k^2\).

\noindent\textbf{Recovering the ambient dimension.}
For $k=2,6$, let $M_k$ be the expectation of $u^{\otimes k}$ for a
uniform unit vector in $\mathbb R^{24}$. We have
\[
 \left\|\sum_i u_i^{\otimes k}-NM_k\right\|_F^2\le 5E<.0007.
\]
Indeed the square on the left is the sum of $z_{ij}^k$ over all
ordered pairs minus $N^2$ times its constant Gegenbauer coefficient.
Its nonconstant coefficients are nonnegative with sum at most
one by the recurrence. Each corresponding sum of $P_j$ is
nonnegative and at most $5E$ by the coefficients of $F$.

Let $X$ have rows $x_i^\top$, let $D_{ij}=\mathrm{sign}(z_{ij})$
on edges and zero otherwise, and set $D_0=\mathrm{diag}(d_i/2)$.
At each vertex $i$ the neighbors are paired by triangles.
The two signed representatives of each pair, oriented to have
positive pairing with $x_i$, sum to $x_i$. Hence $DX=D_0X$.
Also $X$ has full column rank, since
\[
 \|X^\top X-16380 I\|_{\rm op}
 \le4\sqrt{.0007}+\sqrt{NV}<1 .
\]

To show that $\ker(D-D_0)=\mathrm{im}(X)$, it remains to bound
the dimension of the kernel from above. The matrix $p$ evaluated
at all cosines satisfies
\[
 \|p-10I-D\|_F^2\le R+(2.5)^2\cdot3\cdot4605 V<.002 .
\]
This uses $p(1)=10$ and $|p(z_{ij})-D_{ij}|\le|K_{ij}-1|$ on edges.
If $\sum_i h_i u_i=0$, the tensor $T=\sum_i h_i u_i^{\otimes3}$
is symmetric with every trace zero. For any such tensor $S$,
\[
 \sum_i\langle S,u_i^{\otimes3}\rangle^2
 \le \left(\frac{6N}{24\cdot26\cdot28}+\sqrt{.0007}\right)
 \|S\|_F^2<34\|S\|_F^2 .
\]
Indeed the uniform sixth moment equals the sum over the fifteen
pairings of six indices divided by $24\cdot26\cdot28$, by the
Gaussian moment formula and radial integration. Only six pairings
survive contraction with $S\otimes S$. The preceding error estimate
for $k=6$ bounds the rest. By duality $\|T\|_F^2\le34\|h\|^2$.
Thus
\[
 h^\top p h=(32/3)\|T\|_F^2<363\|h\|^2\qquad (h\ne0).
\]
No such nonzero $h$ can satisfy $Dh=D_0h$, since
$D_0\succeq2297I$. Thus the kernel has dimension at most 24
and equals the column space.

\noindent\textbf{Rounding and rigidity.}
Let $B$ be the entrywise nearest-integer rounding of $XX^\top$.
On edges the rounding error is at most $\sqrt{3S}/2$ since
$|\langle x_i,x_j\rangle|=2+(a+b-c)/2$.
For $t\ge0$,
\[
 \min(t,|t-1/4|)\le 2|p(t)|.
\]
Indeed the product of the larger of $t,|t-1/4|$ with $t+1/4$
is at least $3/64$ (split at $1/8$).
Thus the error on a nonedge is at most
$8\sqrt{K_{ij}}+|\delta_i|+|\delta_j|$.
Adding the diagonal and using the triangle inequality gives
\[
 \|B-XX^\top\|_F\le\sqrt V+
 \sqrt{\tfrac34\cdot3\cdot4605V}+8\sqrt R+2\sqrt{NV}<.33 .
\]
Each signed additive relation among three rows of $XX^\top$
therefore holds for $B$, since each entry of the corresponding
integer difference has absolute value less than $.99$.
It follows that $DB=D_0B$, so symmetry and the kernel identity
give $B=XQX^\top$ with $Q$ symmetric and
\[
 \|Q-I\|_{\rm op}<.33/16379<.000021
\]
by the left inverse of $X$. In particular $Q$ is positive definite.

The vectors $y_i=Q^{1/2}x_i$ have squared length four and Gram
matrix $B$. By the preceding estimates their off-diagonal inner
products lie in $\{0,\pm1,\pm2\}$, so $F$ vanishes at the
corresponding cosines. The constant coefficient calculation and
the addition formula now show that the sums over the unit
vectors $y_i/2$ vanish for all harmonics of degrees $2,4,6,8$.
For every unit vector $v$, the sum over $i$ of
\[
 \big(\langle v,y_i/2\rangle^2-.26\big)K(\langle v,y_i/2\rangle)
\]
is consequently $75-.01\cdot4700=28>0$.

The $y_i$ generate $Q^{1/2}L$. Otherwise choose a shortest vector $z$
outside their integer span. Then $|\langle z,y_i\rangle|\le2$ for
every $i$ by comparison with $z\pm y_i$. But $\|z\|^2>3.99$, so for
$v=z/\|z\|$ all squared cosines are at most $1/3.99<.26$,
a contradiction. Thus $Q^{1/2}L$ is integral, and its Gram determinant
$\det Q$ is an integer strictly between $.99$ and $1.01$, hence one.
Its squared minimum is at least four by integrality. By the
Cohn--Kumar uniqueness theorem \cite{cohn2009} we have
\(Q^{1/2}L=O\Lambda\) for an orthogonal matrix \(O\). Thus
\(L=A\Lambda\) with \(A=Q^{-1/2}O\). The eigenvalues of
\(A^\top A=O^\top Q^{-1}O\) lie between \(1/(1+\epsilon)\)
and \(1/(1-\epsilon)\) for \(\epsilon=.000021\). Dividing by their
mean gives \(t\le\sqrt{24}\,2\epsilon/(1-\epsilon)<.001\).
Proposition~\ref{four:local} finishes the proof.
\end{proof}

\subsection{Counting the pairs}\label{four:count}
\begin{corollary}\label{four:shell}
Let \(L\subset\R^{24}\) be a full-rank lattice of covolume one.
Let \(S\) contain one
representative per opposite pair of nonzero vectors up to a cutoff.
Suppose every unselected pair has squared length greater than
\(4.9\) and \(V=\sum_{x\in S}(\|x\|^2-4)^2<6\cdot10^{-11}\).
Then \(|S|=98280\) and the conclusions of
Proposition~\ref{four:round} hold.
\end{corollary}
\begin{proof}
Put \(n=|S|\) and \(N=98280\). We first obtain a lower bound
by Poisson summation with \(g=f_7\) from Section~\ref{sharp:rad3}.
On the selected pairs,
the polynomial there satisfies \(|Q(h)-1|\le8|h|\) for
\(|h|\le10^{-4}\), by the sum of the absolute values of
its coefficients with the indicated powers of \(10^{-4}\).
Since \(1<\pi/\lambda<1+10^{-25}\), we obtain
\[
 g(x)\le1+8\,|\|x\|^2-4|+10^{-18}.
\]
If \(n<N\), Poisson summation and Cauchy--Schwarz imply
\[
 N(1-10^{-19})\le n(1+10^{-18})+8\sqrt{nV}<N-\tfrac12,
\]
a contradiction.

For the upper bound we instead use the angles between the vectors.
Write \(x_i\in S,\ \delta_i=\|x_i\|^2-4\) and \(z_{ij}\) for
the cosine of \(x_i,x_j\). We have \(|\delta_i|<10^{-4}\).
Use the polynomial
\[
 D(z)=(z^2-1/4)\frac{1024}{9}z^2(z^2-1/16)^2 .
\]
Its normalized Gegenbauer expansion in dimension 24 has constant
coefficient \(75/N\), with all other coefficients nonnegative.
For example, the coefficients in degrees \(2,4,6,8\) are
\[
 115/504,\quad21850/4641,\quad3335/126,\quad6670/153.
\]
The addition formula and \(D(1)=75\) imply
\[
 \sum_{i\ne j} D(z_{ij})\ge 75n(n/N-1).
\]

Call a pair of indices adjacent when \(x_i+x_j\) or \(x_i-x_j\)
belongs to \(\pm S\). The two alternatives are mutually exclusive
by the parallelogram law. Each edge therefore determines a unique
triangle of signed additive relations, and the edges partition into
these triangles. The third index is distinct because all selected
vectors have squared length within \(10^{-4}\) of four.
On nonedges \(D\le0\), since the squared lengths of both the sum and the difference exceed \(4.9\).

For a triangle \(i,j,k\), put
\(a=\delta_i,b=\delta_j,c=\delta_k\). The expansion in the proof of Lemma~\ref{sharp:graph} gives
\[
 D(z_{ij})\le(a+b-2c)/16+(a^2+b^2+c^2).
\]
Here \(|\delta_i|\le\sqrt V<8\cdot10^{-6}\), and the pointwise
calculation does not require \(n=N\).
The linear terms cancel over each triangle. Each vertex \(i\) belongs
to half as many triangles as its degree \(d_i\), hence
\[
 75n(n/N-1)\le3\sum_i d_i\delta_i^2\le3nV .
\]
Since \(3NV<75\) and \(n\) is integral, \(n=N\).

Proposition~\ref{four:round} now applies.
\end{proof}

\section{Coset weights for the fourth minimum}\label{four:cosets}
Assume \(d_4(L)\ge64\). Two vectors in the same coset of \(2L\)
have both their half-sum and their half-difference in \(L\).
Given four independent vectors in the coset, keep the first
column and replace the others by their half-differences with it.
This transformation has determinant \(1/8\), so the original
Gram determinant is at least \(8^2\cdot64=4096\).

We use this constraint to bound the weight of each coset.
When a coset has weight above 24, we offset the excess against
deficits in other cosets. The resulting sum controls \(V\)
in Corollary~\ref{four:shell}.

\subsection{Radial weights for cosets}\label{four:radcos}
The verifier \texttt{joint.js} constructs two functions
\(f(x)=F(s)\), with \(s=\pi\|x\|^2/\rho\), indexed by
\(d=3.300\) and \(d=3.322\). Both have the form
\eqref{sharp:partners}, now with \(\lambda=\rho\) and polynomial
factors \(P,Q\) before the correction. The two functions use
the same nodes as in Section~\ref{sharp:laguerre} with the precision
increased to 124 fractional bits for the nodes and 1890 for the
linear solve. We put \(\rho=\rho_1/4\). Machin's formula gives
\(1<\pi/\rho<1+10^{-34}\).

In each parity take the targets \((v,d')=(24,0),(24,0),(1,-d)\) at the first three nodes,
respectively, and zero thereafter. In the polynomial variable
\(z=\pi\|x\|^2\), the target value and derivative at node \(j\)
are \(e^{2\pi(j-1)}v\) and \(e^{2\pi(j-1)}(v+d'/\pi)\).
The average and half-difference of the two computed polynomials
give \(P,Q\). We use the resulting rational coefficients exactly.

The sign test of Section~\ref{sharp:laguerre} uses
\(H=\lfloor\rho_{120}\rfloor+2\), with the first three nodes
omitted twice for \(-P\) and none for \(Q\).
It gives \(Q\ge-10^{-36}\) on \([0,H]\)
and \(-P\ge-10^{-36}\) on
\([\lfloor512\cdot8.85\rho\rfloor/512,H]\).
The shifted coefficients are nonnegative for both polynomials
from \(H\) onwards. With the correction of \eqref{sharp:partners}
this proves the two sign assertions below. At the origin we
bound \(e^{4\rho}\) from below by its Taylor sum through degree
153, rounding each successive term down to a multiple of
\(10^{-90}\). Multiplying by \(Q(0)-P(0)-12\cdot10^{-34}>0\)
proves the remaining assertion, with \(B_0=2^{24}-1\).
\begin{equation}\label{four:cosfourier}
 \widehat f\ge0,\qquad F(s)\le0\ (s\ge8.85),\qquad
 \widehat f(0)-f(0)>48B_0-5\cdot10^{-11}.
\end{equation}

\paragraph{Approximation on the finite interval.}
For each function put \(h=z/\rho-6\) and work on
\(|h|\le3\). The verifier approximates
\(F(6+h)\) by a rational polynomial and then bounds its error.
Write \(\|p\|_3=\sum_j|p_j|3^j\).
First keep degrees through 200 of the corrected factor at
\(z=\rho(6+h)\), rounding to multiples of \(10^{-220}\).
Call the result \(C\) and the norm of the full difference \(e_C\).
Approximate \(e^{-2\rho}\) by
\(u=1/\sum_{j=0}^{120}(2\rho)^j/j!\). Since the denominator is
at least one, its absolute error is at most \(e_0=3^7 7^{121}/121!\).
Multiply \(u\) by the degree-200 Taylor polynomial for
\(e^{-\rho h}\) and truncate coefficients toward zero to multiples
of \(10^{-220}\), obtaining \(D\). The uniform exponential error is
bounded by
\[
 e_1=3^{13}\left(e_0+13^{201}/201!\right)
       +10^{-220}\sum_{j=0}^{200}3^j .
\]
Here \(2\rho<7\) and \(3\rho<13\).
Truncate \(CD\) at degree 190, rounding coefficients toward zero to
multiples of \(10^{-155}\), obtaining \(Z_0\). The script verifies
\[
 3^{13}e_C+e_1\|C\|_3+\|CD-Z_0\|_3<10^{-26}.
\]

Write \(Z(s)=Z_0(s-6)+10^{-26}\). Then
\(0\le Z(s)-F(s)\le2\cdot10^{-26}\) throughout \([3,9]\).
The interval checks below concern these explicit polynomials.
For a polynomial \(p\) on \([a,b]\) they test coefficients
after shifting to \(a\), or those of
\((1+t)^{\deg p}p((at+b)/(1+t))\).
Nonnegativity suffices in either case. Subdivision is used as needed.

\subsection{Two weight bounds from fourth-order determinants}
\label{sec:multiglob-general}

Consider a list of \(4\le n\le65\) vectors \(v_i\) in Euclidean
dimension 24. Write their squared lengths in increasing order as
\(a=s_1\le\cdots\le s_n\le R=8.85\). Assume that each four-element
subset \(I\) satisfies
\begin{equation}
 \det\bigl(\langle v_i,v_j\rangle\bigr)_{i,j\in I}\ge4096 .
 \label{eq:mg-four}
\end{equation}
For each such subset the product of the squared lengths is at
least 4096, so their sum is at least 32. We bound
\(W=\sum_iw(s_i)\) for a nonnegative weight function \(w\).
The first estimate uses all quadruples at once. The second
singles out a shortest vector and projects along it.

\begin{lemma}[Weighted fourth symmetric sum]\label{lem:mg-fourth}
Suppose \(a\ge7.604\). The following bounds imply \(W\le24\).
\begin{align*}
 w(8+h)&\le (1-2h)^2 &&(-.396\le h<0),\\
 w(8+h)&\le
 \left(\frac{.88-h}{.88+.30\min(h,.396)}\right)^2
 &&(0\le h\le.85).
\end{align*}
\end{lemma}

\begin{proof}
Suppose \(W>24\). Put
\[
 x_i=\sqrt{24w(s_i)/W},\quad h_i=s_i-8,\quad
 E=\sum_i[-h_i]_+,\quad \psi_i=x_i\bigl(.88(1-x_i)-h_i\bigr),
\]
where \([y]_+=\max(0,y)\).
There are at most three negative \(h_i\). The first four have
nonnegative sum, so \(h_4\ge E/3\) and \(E/3\le.396\).
For \(h_i<0\) one has \(x_i\le1+2|h_i|\le1.8\), giving
\(\psi_i\ge-1.368|h_i|\).
For \(h_i\ge0\) the second bound in the statement gives
\[
 x_i\le1,\qquad
 \psi_i\ge.30\min(h_i,.396)x_i^2,
\]
strictly in the latter inequality if \(x_i>0\), since \(W>24\).
As \(\sum_i x_i^2=24\), we have \(\sum_{i\ge4}x_i^2\ge
24-3(1.8)^2=14.28\). Consequently
\[
 \sum_i\psi_i>(.30\cdot14.28/3-1.368)E\ge0,\qquad
 \sum_i x_ih_i\ge(14.28/3-1.8)E\ge0.
\]
For the last estimate use \(x_i\ge x_i^2\) when \(i\ge4\).
Set \(X=\sum_i x_i,\ r=24/X,\ u_i=x_i/X\). Then
\begin{equation}
 0\le\bar h=\sum_i u_i h_i < .88(1-r),\qquad
 r\ge\sqrt{24/65}>.607 ,
 \label{eq:mg-upper}
\end{equation}
where the bound on \(r\) follows by Cauchy--Schwarz.

Write \(p_j=\sum_i u_i^j\) and \(e_4\) for the fourth elementary
symmetric function of the \(u_i\). We have \(p_2=r^2/24\) and
\[
 p_4-p_2^3=\sum_i u_i(u_i-p_2)^2(u_i+2p_2)
 \le(\max_i u_i+2p_2)(p_3-p_2^2).
\]
Here \(p_3\ge p_2^2\) and \(\max_i u_i+2p_2\le1+2/24<8/6\).
Newton's identities therefore give
\[
 24e_4=1-6p_2+3p_2^2+8p_3-6p_4
 \ge(1-p_2)(1-2p_2)(1-3p_2).
\]
Apply Cauchy--Binet to the columns \(\sqrt{u_i}v_i\), then
Maclaurin's inequality to the 24 eigenvalues of
\(\sum_i u_i v_i v_i^{\mathsf T}\). By \eqref{eq:mg-four},
\[
 4096e_4\le \binom{24}{4}\left(\frac{8+\bar h}{24}\right)^4,
 \qquad
 \bar h\ge 8\left[
   \left(\prod_{j=1}^3\frac{24-jr^2}{24-j}\right)^{1/4}-1\right].
\]
The expression on the right is concave in \(r\in[.607,1]\)
by concavity and coordinatewise monotonicity of the geometric
mean in four arguments, the fourth being 1. At \(r=.607\)
it exceeds \(.88(1-r)\) by direct comparison of fourth powers,
and at \(r=1\) both vanish. This contradicts \eqref{eq:mg-upper}.
\end{proof}

For the radial checks, the first hypothesis follows from
\(w(8+h)\le1-dh+5.6h^2\) for \(-.396\le h<0\) and
\(d\le3.33\). For \(0\le h\le.132\) use \(d\ge3.30\) and
\(w(8+h)\le1-dh+4.3h^2\), since
\[
 (.88-h)^2-(.88+.30h)^2(1-3.3h+4.3h^2)
 =h(.26752-.67752h-1.9734h^2-.387h^3)\ge0.
\]
For \(.132\le h\le.85\) the verifier compares
\((.88-h)^2\) to an upper polynomial for the radial function
times \((.88+.30\min(h,.396))^2\). It takes the upper value
of the latter factor on each interval cut out by
\(.132,.16,.20,.24,.28,.32,.36,.396,.85\).

\begin{lemma}[Ordered partial sums]\label{lem:mg-prefix}
Let \(6.14\le a<7.604\). Suppose that \(w\le B\) on \([6.14,R]\),
where \(B\) is nonnegative, nonincreasing, zero from \(R\)
onwards and convex on \([8.10,\infty)\). Put
\[
 P=(4096/a)^{1/3},\qquad Q=(529/462)^{1/3}P,\qquad t=s_4,
\]
\[
 p=\max\{a,4096/(at^2)\},\qquad
 q=\max\{p,\sqrt{4096/(at)}\}.
\]
Then \(t\ge P\) and
\begin{equation}
 W\le B(a)+B(p)+B(q)+\lambda B(t)+(62-\lambda)B(Q),
 \label{eq:mg-major}
\end{equation}
where \(\lambda=\min\{62,21+23(t-P)/(Q-t)\}\) if \(t<Q\),
and \(\lambda=62\) otherwise.
\end{lemma}

\begin{proof}
The product inequality for the first four gives
\(s_2\ge p,\ s_3\ge q,\ t\ge P>8.10\).
For any \(h\ge3\) columns after the first, let \(v\) be their
mean squared length. Projecting off \(v_1\) gives each triple
a Gram determinant of at least \(4096/a\). The sum of those
determinants is at most \(\binom{23}{3}(hv/23)^3\), by
Cauchy--Binet and Maclaurin's inequality in dimension 23.
Averaging the triple sums of squared lengths also gives \(v\ge P\).
Consequently
\begin{equation}
 hv\ge\max\{hP,\ Q[h(h-1)(h-2)]^{1/3}\}\ge23P+(h-23)Q .
 \label{eq:mg-mean}
\end{equation}
For \(h\le23\) the first term suffices. For \(h\ge23\)
the second agrees with the line at 23 and has derivative
at least \(Q\) by the arithmetic-geometric mean inequality
for \(1/h,1/(h-1),1/(h-2)\).

Taking \(h=j+2\) and removing the second and third entries shows
that the \(j\) consecutive squared lengths starting at the fourth
entry have sum at least
\[
 \max\{jt,\ 23P+(j-21)Q-2t\}.
\]
For \(j\le\lambda\) use the first bound \(jt\).
For \(j>\lambda\) the second is \(\lambda t+(j-\lambda)Q\).
To control the sum of the weights, first take the function
\([b-s]_+\) in place of \(B(s)\). Its sum over \(i\ge4\) equals
the maximum over \(0\le j\le n-3\) of \(jb\) minus the
corresponding partial sum of squared lengths. Since \(n-3\le62\),
the two bounds give
\[
 \sum_{i\ge4}[b-s_i]_+\le
 \lambda[b-t]_+ +(62-\lambda)[b-Q]_+ .
\]
This holds even for nonintegral \(\lambda\). To pass to \(B\),
interpolate linearly at the relevant arguments in \([8.10,R]\)
and at the endpoints, extending by zero above \(R\).
The interpolant is a nonnegative linear combination of the
functions just considered. Adding the first three weights proves
\eqref{eq:mg-major}.
\end{proof}

The numerical check of \eqref{eq:mg-major} uses boxes of side
\(.001\) for \(a,t\). Compute lower bounds for \(P,Q\) by using
the upper endpoint for \(a\) and rounding down to multiples of
\(.0001\). Start \(t\) at the lower bound for \(P\) rounded down
to a multiple of \(.001\). Use the upper endpoint for \(t\)
and the lower bounds for \(P,Q\) in \(\lambda\), increasing
\(\lambda\). If the computed value is below 62, the lower
endpoint for \(t\) is less than the lower bound for \(Q\), as
needed to bound \eqref{eq:mg-major} from above. For \(p,q\) use
the lower endpoint for the standalone \(a\) and upper endpoints
in denominators. Round each argument of \(B\) down to a
multiple of \(.0005\), and round its value up to the next
multiple of \(10^{-8}\) when necessary. There are \(626394\)
boxes.

\section{Counting directions below squared length 3.73}
\label{sec:multiglob}

\begin{theorem}\label{thm:mg-count}
Let \(L\) be a covolume-one Euclidean lattice in dimension 24,
let \(m=\lambda_1(L)^2\), and let \(N\) count the pairs of opposite
nonzero vectors in \(L\) of squared length below \(3.73\).
For each column of either block of the table, the hypotheses
\(m\ge M_0,\ N\le K\) imply \(d_4(L)\le64\).
Equality requires the Leech lattice up to isometry.
\[
\begin{array}{c|rrrrrrrrrr}
M_0&3.47&3.48&3.49&3.50&3.52&3.54&3.56&3.57&3.58&3.60\\
K&5&6&7&8&11&17&35&48&55&73\\
\hline
M_0&3.62&3.64&3.65&3.66&3.67&3.68&3.69&3.70&3.705&3.709\\
K&100&139&167&203&251&319&422&596&737&898
\end{array}
\]
\end{theorem}

\begin{proof}

Assume \(d_4(L)\ge64\). Take the function with \(d=3.300\)
from Section~\ref{four:radcos}. By \eqref{four:cosfourier},
the function \(f(x)=F(\pi\|x\|^2/\rho)\) satisfies
\[
 \widehat f\ge0,\qquad
 \widehat f(0)-f(0)>48B_0-5\cdot10^{-11},\qquad
 F(s)\le0\quad(s\ge R=8.85),
\]
where \(B_0=2^{24}-1\) and \(1<\pi/\rho<1+10^{-34}\).
In \(M=\sqrt{\pi/\rho}\,L\), use one column per nonzero
pair \(\pm v\) of squared length \(s\le R\), grouped into lists
by coset modulo \(2M\). Put
\[
 \eta=10^{-23},\qquad
 w(s)=[F(s)-\eta]_+,\qquad B(s)=[Z(s)]_+ ,
\]
where \(Z(s)\) denotes the upper polynomial evaluated at \(s-6\).
In particular, \(0\le Z(s)-F(s)\le2\cdot10^{-26}\) on \([3,9]\).
The certificate gives
\[
 w(s)\le24-(s-4)^2\quad(3.47\le s\le5),\qquad
 w(s)\le24\quad(5\le s\le R).
\]
It also gives the two quadratic bounds used after
Lemma~\ref{lem:mg-fourth} with \(d=3.300\).
The function \(B\) is nonincreasing on \([6.05,R]\), vanishes
from \(8.848\) to \(R\), and extends by zero above \(R\).
It is convex on \([7.74,\infty)\), by the check
\(Z''\ge0\) on \([7.74,R]\).
We will bound the size of each list by 65 and prove that
\begin{equation}
 \sum w(s)\le24B_0-\sum_{s\le5}(s-4)^2
 \label{eq:mg-goal}
\end{equation}
where both sums run over all lists. The key point is that the
deficits of singleton lists can offset any excess above 24 in
other lists while still covering the squared errors.

\paragraph{Exceptional pairs of columns.}
Call a pair of opposite vectors in \(M\) short when its squared
length is below \(3.73\). There are at most \(K\) short pairs,
since the scaling increases lengths.
For columns \(v_i,v_j\) in a common list, the half-sums
\(y=(v_i+v_j)/2,\ z=(v_i-v_j)/2\) both belong to \(M\) and are
nonzero. Thus \(s_i+s_j\ge4M_0\ge13.88\). The zero coset is
empty and each column of squared length at most 5 is alone,
since \(5+8.85<13.88\).

Call a pair of columns exceptional if one of its half-sums,
say \(y\), is short. The other half-sum \(z\) has squared
length at most \(R-3.47=5.38\). On a given list, the short
pair \(\pm y\) determines \(\pm z\) uniquely. Indeed, \(z\)
lies in the coset of the list translated by \(y\), and two
such pairs there would have squared lengths summing to at most
\(10.76<13.88\). Conversely \(\pm y,\pm z\) determine the
original two columns up to signs and order. Thus each list has
at most \(K\) exceptional unordered pairs of columns, and over
all lists any given two pairs of half-sums occur at most once.

Write \(c=1-7.46/R,\ e=1-2M_0/R\). For an ordinary pair the
absolute cosine is bounded by
\[
 \frac{s_i+s_j-14.92}{2\sqrt{s_i s_j}}\le c ,
\]
by the two lower bounds on the squared lengths of the half-sums
and monotonicity in both arguments. For exceptional pairs the same
reasoning gives \(e<.216\). The trace inequality for the Gram
matrix of unit directions gives
\[
 n^2/24\le n+n(n-1)c^2+2K(e^2-c^2).
\]
For every column of the table the inequality fails at \(n=66\).
The difference between the left and right sides then increases,
so \(n\le65\). Any four columns form a matrix \(V\) of rank
four by strict diagonal dominance of their normalized Gram matrix.
As \(VD_4/2\subset M\), its Gram determinant
\(\det(V^{\mathsf T}V)/64\) is at least 64. This proves
\eqref{eq:mg-four}.

By Lemmas~\ref{lem:mg-fourth} and~\ref{lem:mg-prefix},
lists with \(n\ge4\) and \(a\ge6.14\) have total weight at
most 24. Indeed the largest computed upper bound in
\eqref{eq:mg-major} is below \(23.951\).
We next treat the remaining lists with at least two columns.

\paragraph{Lists with \(a<6.14\).}
Leave the first column fixed. Stretch each subsequent column
of squared length below \(14.92-a\) to that squared length and
evaluate \(B\) at the new argument. Drop columns stretched
beyond \(R\). These operations preserve the ordering and all
inequalities \eqref{eq:mg-four}. Discard any remaining suffix
entries of zero weight.

We give the finite test that the adjusted weight is at most 24.
Below \(a=6.07\) the suffix is empty. Otherwise let
\(\alpha\le a<\beta=\alpha+.0005\) be a grid bin and set
\(u_0=14.92-\beta\). At grid points write \(b(r)\) for \(B(r)\)
rounded up to a multiple of \(10^{-8}\). Let \(H_0\) be the largest
value of \(b(r)/(R-r-.0005)\) over grid points \(u_0\le r<8.848\),
or zero for an empty range. For \(h\) retained suffix entries of
mean squared length \(v\), their total weight is at most
\[
 \min\{hb(u_0),\, hH_0(R-v)\}.
\]
For \(h\ge3\), \eqref{eq:mg-mean} yields
\[
 v^3\ge\frac{4096}{\beta}
 \max\left(1,\frac{529(h-1)(h-2)}{462h^2}\right).
\]
At \(h\ge62\) this already gives \(v>R\), even using
\(\beta=6.14\). For \(1\le h\le61\) the verifier adds the first
weight bound \(b(\alpha)\) to the bound for the suffix and
checks a total of at most 24. When \(hb(u_0)\) is insufficient,
it cubes the comparison with the lower bound on \(v\).

For a stretched column of original squared length \(s\) put
\(u=(a+s)/2\). The two half-sums with the first column have
squared lengths \(S,T\) with \(S+T=u<7.46\). Since
\(s\ge13.88-a\ge7.74\), convexity gives
\[
 w(s)-B(14.92-a)\le B(2u-6.14)-B(8.78).
\]
Indeed the interval from \(s\) to \(14.92-a\) has length
\(14.92-2u\), and moving its left endpoint down to \(2u-6.14\)
can only increase the drop in \(B\).

\paragraph{Lists with \(a\ge6.14\) and \(n=2\) or 3.}
Charge to each partner \(s\) of the first column the positive
part of \(w(a)/2+w(s)-12\). Subtracting the charges leaves
weight at most 24, using \(w(a)\le24\) when \(n=2\).
Again write \(u=(a+s)/2=S+T\). The charge is bounded by the
positive part of the supremum in \eqref{eq:mg-charge} below.
This supremum is nonincreasing in \(u\). When reducing \(u\),
one may keep the first argument fixed if it is still feasible,
or reduce both arguments to the new \(u\). At \(u=7.46\)
the supremum is nonpositive by the finite test.

\paragraph{Transfers between lists.}
Every positive charge from either case has \(6.94\le u<7.46\)
and is at most
\begin{equation}
 C(u)=\max\left\{0,\ B(2u-6.14)-B(8.78),\
 \sup_{6.14\le a\le u}\bigl(B(a)/2+B(2u-a)-12\bigr)\right\}.
 \label{eq:mg-charge}
\end{equation}
Both half-sums have squared lengths in \([3.47,3.99]\), so each
belongs to a singleton list. Here \(Z\ge0\), and each singleton
has available deficit at least
\[
 D(s)=24-(s-4)^2-Z(s)
\]
after reserving the squared error in \eqref{eq:mg-goal}.
The finite tests give the following two inequalities for
\(S,T\ge M_0,\ S+T=u<7.46\).
\begin{align*}
 (K-1)C(u)&\le D(S)+D(T) &&(S,T<3.73),\\
 K C(u)&\le D(T) &&(S<3.73\le T).
\end{align*}
In the first case we use at most \(1/(K-1)\) of each deficit,
since each short pair has at most \(K-1\) short partners.
In the second we draw only on the longer pair, which has at
most \(K\) short partners. The two cases draw on disjoint sets
of deficits. Uniqueness of the original two columns prevents
duplicate charges.

The verifier uses bins of width \(.0005\).
To bound the nonincreasing \(C\) on a bin starting at \(U\),
evaluate at \(U\), round up in \(B\) except when \(B\) is
subtracted, and for the supremum subdivide \(a\) in bins of the
same width, rounding both arguments down.
On \([3.47,3.73]\) one has \(|D'|\le100\). For either short
deficit use the smallest rounded-down \(D\) at grid points from
\(M_0\) to \(\min(3.73-.0005,U-M_0)\), minus \(.05\).
On \([3.73,3.99]\) the polynomial \(D\) is nonincreasing, so
use \(D(U-M_0+.0005)\) rounded down for the longer pair when
\(U-M_0\ge3.73\). The code computes the largest \(K\) allowed
by these tests, then checks it against the list-size bound.

This accounts for all transfers and proves \eqref{eq:mg-goal}.
By Poisson summation the sum of squared errors there is at most
\(2.5\cdot10^{-11}+65B_0\eta<2.6\cdot10^{-11}\).
After undoing the scale this gives the error bound
\(V<6\cdot10^{-11}\) in the original metric.

Here the selected set \(S\) in \(L\) consists of one vector
per pair with scaled squared length \(s\le5\). Indeed
\(|s-\|x\|^2|\le5\cdot10^{-34}\) for such a vector, so
\[
 V\le2(2.6\cdot10^{-11})+2\cdot65B_0(5\cdot10^{-34})^2
 <6\cdot10^{-11}.
\]
All unselected pairs have squared length above \(4.9\).
Corollary~\ref{four:shell} gives \(d_4(L)\le64\), with equality
only for the Leech lattice.
\end{proof}

\section{A simultaneous estimate for all short directions}
\label{sec:joint}

\begin{theorem}\label{thm:joint}
If \(L\) has covolume one in dimension 24 and \(m\ge3.7055\),
then \(d_4(L)\le64\). Equality requires the Leech lattice.
\end{theorem}

\begin{proof}
Assume \(d_4(L)\ge64\). We retain the construction and notation
of Theorem~\ref{thm:mg-count}, changing the derivative target
at eight to \(-3.322\). This time we impose no restriction on the
number of short directions. In the rescaled lattice \(M\) put
\[
  m_0=3.7055,\quad T=3.735,\quad R_*=8.819,\qquad s(x)=\|x\|^2.
\]
Two columns in the same list satisfy \(s_i+s_j\ge4m_0=14.822\).
Every pair with \(s\le5.115\) is therefore alone on its list.
All absolute cosines are at most \(1-7.411/8.85\), so the trace
inequality gives \(n\le65\), and diagonal dominance gives
\eqref{eq:mg-four} as before. The radial checks for this target
give the Fourier and approximation estimates of
Theorem~\ref{thm:mg-count}, the same bounds on \(w\) starting at
\(3.7055\), and the two quadratic bounds with \(d=3.322\).
Here \(B\) decreases weakly from \(6.003\), is convex from
\(7.74\), and is zero from \(R_*\). A convexity claim past \(8.85\)
always refers to the extension by zero.

A list whose first squared length is near six can have weight
above 24. To bound this excess, we pair decompositions of vectors
of intermediate length. We assign a signed weight to each pair
and sum first over all decompositions of a fixed vector. This
lets us account for repeated use of the same vector across lists.

\subsection*{Two decompositions of one vector}
Fix one sign of a vector \(b\in M\) with \(W=s(b)\in[4.18,5.115]\).
Take all decompositions
\[
 b=y+(b-y),\qquad s(y),s(b-y)\in[m_0,T],
\]
regarding the two summands as unordered. Let \(p_y\) be the
orthogonal projection of \(y\) to \(b^\perp\). Interchanging the
summands replaces \(p_y\) by \(-p_y\). The component of \(y-b/2\)
along \(b\) has magnitude at most \((T-m_0)/(2\sqrt W)\). Hence
\[
 m_0-W/4-.00025\le \|p_y\|^2\le T-W/4 .
\]
Given two distinct decompositions define
\[
 d=y-y',\qquad e=y+y'-b,\qquad D=s(d),\quad E=s(e).
\]
Both vectors are nonzero. They can be exchanged up to signs, and
we take \(D\le E\) when needed. We have
\begin{equation}
 14.822\le W+D+E\le14.94,\qquad
 \{p_y-p_{y'},p_y+p_{y'}\}=\{\pi_b d,\pi_b e\},
 \label{eq:jdecomp}
\end{equation}
where \(\pi_b\) is the orthogonal projection. The first sum is the
sum of all four squared lengths in the two decompositions.
Projection loses at most \((T-m_0)^2/W<.00025\) from each of
\(D,E\). Write \(u\) for the squared cosine of the two projected
lines. Then
\begin{equation}
 \left(\frac{[E-D-.001]_+}{4T-W}\right)^2
 \le u \le
 \left(\frac{E-D+.001}{4m_0-W-.001}\right)^2 .
 \label{eq:jangle}
\end{equation}
Indeed four times the absolute inner product equals the absolute
difference of the projected squared lengths. Both projected
sums and differences have squared length at least \(3.705\).
It follows that
\[
 u\le \left(1-\frac{3.705}{2(T-W/4)}\right)^2.
\]
For this last inequality maximize
\((s+t-3.705)/(2\sqrt{st})\) over the two projected squared lengths.
It increases in each argument since both are below \(3.705\).
In particular all directions are distinct, and \(u\le.084\)
when \(W\ge4.55\).

\subsection*{Summation in the orthogonal complement}
To this unordered pair of decompositions assign the quantity
\[
 H(W,u)=
 \begin{cases}
 .04(.040-u),&4.18\le W\le4.55,\\
 .18u(.084-u),&4.55<W\le5.115,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Let \(A_b\) be the sum over all unordered pairs of distinct
decompositions of \(b\). We claim that the deficit of its
singleton list covers this sum even after reserving the squared
error. More precisely,
\begin{equation}
 A_b\le 24-(W-4)^2-w(W).
 \label{eq:jcapacity}
\end{equation}
For \(p\) projected lines in dimension 23 the ordered sum of squared
cosines including the diagonal is at least \(p^2/23\). In the
first interval this gives
\[
 A_b\le\frac{.04}{2}\{.96p-(1/23-.04)p^2\}\le1.3248 .
\]
In the second interval the polynomial \(z^4-.084z^2\) has
nonnegative coefficients of degrees two and four in the normalized
Gegenbauer expansion in dimension 23, and its constant coefficient
is \((.12-.084)/23\). This follows by subtracting the monic harmonic
polynomial \(z^4-(6/27)z^2+3/(27\cdot25)\).
The addition formula gives
\[
 A_b\le \frac{.18}{2}
 \left(.916p-\frac{.036}{23}p^2\right)<12.062.
\]
On the two intervals the verifier checks that
\(24-(W-4)^2-Z(W)\) is at least \(1.3248\) and \(12.062\),
respectively. These bounds also hold with \(w\) in place of \(Z\),
even if \(Z<0\). This proves \eqref{eq:jcapacity}.

\subsection*{Accounting for negative terms}
Only \(W\le4.55\) can give a negative \(H\). In that case
\eqref{eq:jangle} with \(D\ge14.822-W-E\) implies
\(6.16<E\le14.94-4.18-m_0<7.056\).
Assign the negative term to the list containing
\[
 e,\qquad b+d,\qquad b-d .
\]
These three vectors are congruent modulo \(2M\), since
\((e+b+d)/2=y\) and \((e+b-d)/2=y'\).
All three represent distinct pairs. Indeed \((e-b\pm d)/2\)
are also nonzero, and \(b,d\ne0\). Further,
\(s(b\pm d)\le4T-E\) since each sum with \(E\) equals twice the
sum of two squared lengths at most \(T\). Thus both other entries
are on the list and \(a=E\) is its unique smallest entry by
\(2E<14.822\).

If \(h\) other columns satisfy \(s_i\le4T-a\), this list receives
at most \(2\binom h2\) negative terms. To see this, take two of
these columns. Their half-sums determine the pairs represented
by \(b,d\), with at most two choices for \(b\).
The first column gives \(e\), and the three pairs recover the
two decompositions up to signs and order. Explicitly the four
summands are \((b\pm d\pm e)/2\), with opposite choices of the last
two signs grouped together. Thus an upper bound on the total
magnitude received is
\begin{equation}
 h(h-1)\cdot .04
 \left[\left(\frac{2a-14.822+4.55+.001}{10.271}\right)^2-.04\right]_+ .
 \label{eq:jloss}
\end{equation}
For \(h\ge3\), \eqref{eq:mg-mean} bounds \(h\) by imposing
\(v\le14.94-a\).
For \(6.14\le a<7.604\) the verifier adds \eqref{eq:jloss}
to \eqref{eq:mg-major}, taking the loss as zero outside the
range above. For \(n=2,3\) it instead adds the loss to
\(B(a)+2B(\max\{a,14.822-a\})\). The results are below 24.
It uses the upper endpoint of the \(a\)-bin for \eqref{eq:jloss}
and for \(a\) in the denominator of \(P^3\), and the lower endpoint
in \(14.94-a\). The largest bound for \(n\ge4\) is below \(23.892\).
For \(a\ge7.604\) and \(n\ge4\) apply Lemma~\ref{lem:mg-fourth}.
For fewer than four columns in this range the radial bounds give
\(W\le3(1+2\cdot.396)^2<24\).

\subsection*{The lists with first entry below 6.14}
A list beginning below \(6.003\) has no other positive weight
because \(14.822-6.003=R_*\). Consider a list with
\(6.003\le a<6.14\), write \(x\) for its first column,
and retain only suffix columns \(x_j\) of positive weight.
Among the \(n'\le64\) retained columns, select the \(k\) for which
\[
 a+s_j\le 2(m_0+T)=14.881 .
\]
The two half-sums with \(x\) then both have squared lengths
in \([m_0,T]\). For each unordered pair of selected columns,
take \(b=(x_j+x_\ell)/2\) and \(d=(x_j-x_\ell)/2\).
Use the two decompositions of \(b\) given by
\(y=(x+x_j)/2,\ y'=(x+x_\ell)/2\)
and their respective complements. In \eqref{eq:jdecomp}
we have \(e=x\), and
\[
 W+D=(s_j+s_\ell)/2\in[14.822-a,R_*],\qquad
 W,D\le R_*-m_0=5.1135<a.
\]
Use also the decompositions with \(b,d\) interchanged, obtained
by reversing the sign of \(x_\ell\). A zero contribution outside
the two intervals of \(H\) requires no decomposition to be counted.
Every term used here is nonnegative, since \(E=a<6.14\).
Each term occurs at most once. A pair of decompositions determines
the pairs represented by \(e,d\). The longer gives the first column,
and the shorter together with \(b\) gives the other two columns.

Write \(z_{j\ell}\) for the cosine of \(x_j,x_\ell\).
We use the lower bound
\begin{equation}
 H(W,u_b)+H(D,u_d)\ \ge\ \kappa-.12z_{j\ell}^2 .
 \label{eq:jcredit}
\end{equation}
Here \(\kappa\) is computed in each bin
\(\alpha\le a<\beta=\alpha+.0005\). The following are the precise
rules for obtaining the lower bound by rational comparisons.
Put \(j_0=14.822-\beta\). Interchange \(W,D\) so \(W\ge D\).
On a bin \(l\le W\le h=l+.001\), use
\[
 j_0-h\le D\le\min(h,R_*-l),\qquad
 z_{j\ell}^2=\frac{(W-D)^2}{s_js_\ell}
 \ge\frac{[2l-R_*]_+^2}{R_*^2}.
\]
For either argument in an interval \([l',h']\subset[4.18,5.115]\)
the bounds for \(u\) from \eqref{eq:jangle} may be relaxed to
\[
 \left(\frac{\alpha-R_*+l'-.001}{14.94-l'}\right)^2
 \ \le u\le\
 \left(\frac{2\beta-14.822+h'+.001}{14.821-h'}\right)^2 .
\]
The numerator in the first bound is positive. Use the upper bound
for the linear function of \(u\), and both endpoints for the concave
quadratic. Take the lesser lower bound when the interval meets
both branches. An interval beginning below \(4.18\) may simply be
assigned zero. Take the minimum of the resulting lower bounds for
the left side of \eqref{eq:jcredit} plus \(.12z_{j\ell}^2\).
The verifier starts at \(j_0/2\) rounded down to a multiple of
\(.0001\), and rounds cosine squares outwards to the grid of
mesh \(10^{-10}\), with weight lower bounds rounded down to
multiples of \(10^{-8}\).

\paragraph{Controlling the cosine error.}
Suppose \(k\ge3\) and let \(v\) be the mean squared length of
the \(k\) selected columns. Put \(P=(4096/\beta)^{1/3}\).
Each triple of selected columns with normalized Gram matrix \(G\)
satisfies
\[
 \frac{P^3}{s_i s_j s_\ell}\le\det G
 \le 1-.89(z_{ij}^2+z_{i\ell}^2+z_{j\ell}^2).
\]
The first inequality follows from \eqref{eq:mg-four} by projecting
off \(x\), since this can only decrease the triple determinant.
The second follows by expanding the determinant. All absolute cosines
are below \(.163\), so twice the absolute product of the three
cosines is at most \(2(.163)/3\) times the sum of their squares.
Take logarithms, use \(\log(1-t)\le-t\), average over the triples
and apply concavity of the logarithm. This gives
\[
 \frac1{\binom k2}\sum_{j<\ell} z_{j\ell}^2
 \le\frac{\log(v/P)}{.89}\le\frac{v-P}{.89P}.
\]

\paragraph{The final affine inequalities.}
Put \(Y=B(j_0)\) rounded up to a multiple of \(10^{-8}\),
and let \(Y_1\) be the same bound at \(14.881-\beta\).
Write \(F_0=24-B(\alpha)\), rounding \(B(\alpha)\) up as well.
Ignore bins with \(Y=0\) or \(j_0\ge R_*\). By convexity the chord
\[
 B(s)\le H_0(R_*-s),\qquad H_0=Y/(R_*-j_0)
 \qquad(j_0\le s\le R_*)
\]
is valid. For \(r<3\) put \(v_r=j_0\), and for \(r\ge3\) put
\[
 v_r=\max\left\{j_0,P,
 \left(\frac{4096\cdot529(r-1)(r-2)}{\beta\cdot462r^2}\right)^{1/3}
 \right\}.
\]
These are lower bounds on the mean squared length of any \(r\)
suffix columns by \eqref{eq:mg-mean}. Let \(U\) be the actual
suffix weight and \(C_0=(n'-k)Y_1+kH_0R_*\). We have
\[
 U\le U_*:=\min\{n'H_0(R_*-v_{n'}), C_0-kH_0v_k\}.
\]
If \(U_*\le F_0\) there is no excess. In all remaining cases
the checks give \(k\ge3\). For \(U>F_0\) the chord on the selected
columns also gives \(v\le(C_0-U)/(kH_0)\). The verifier checks
\begin{equation}
 U-F_0\le\binom k2
 \left(\kappa-\frac{.12}{.89P}
      \left(\frac{C_0-U}{kH_0}-P\right)\right)
 \label{eq:jaffine}
\end{equation}
at both endpoints \(U=F_0,U_*\), using lower bounds for
\(P,v_r\) rounded down to multiples of \(10^{-6}\).
Both sides are affine in \(U\), so the endpoint checks suffice.
By \eqref{eq:jcredit} and \eqref{eq:jaffine}, the selected
nonnegative terms cover the excess. The computation uses
\(201781\) angular boxes and \(24433\) affine comparisons
at pairs of endpoints.

\paragraph{Summing the bounds.}
Sum the positive terms over all \(b\) up to sign. Their total
equals the sum of the \(A_b\) plus the sum of the absolute values
of the negative terms. The singleton deficits cover the first
sum by \eqref{eq:jcapacity}, even after reserving the squared
errors. The deficits of lists with \(6.16<a<7.056\) cover the
second by \eqref{eq:jloss}. These two families are disjoint.
This proves \eqref{eq:mg-goal}. Poisson summation and rigidity
now give the result as in the proof of Theorem~\ref{thm:mg-count}.
\end{proof}

\section{The dimension spanned by short vectors}
\label{sec:dimension}
Let \(L\) have covolume one in dimension 24 and suppose
\(d_4(L)>64\) and \(m\ge M_0\). The \(N\) pairs below squared
length \(3.73\) determine distinct lines. By
Theorem~\ref{thm:mg-count}, \(N>K\). For each threshold the table
gives a value of \(d\) for which \(N\) lines cannot fit in dimension \(d\).
The entry \(U_d\) bounds the number of such lines in dimension \(d\).
\[
\begin{array}{c|rrrrrrrrrr}
 M_0&3.47&3.48&3.49&3.50&3.52&3.54&3.56&3.57&3.58&3.60\\
 d&2&3&3&3&3&4&5&6&6&6\\
 U_d&3&6&6&6&6&12&23&42&41&40\\ \hline
 M_0&3.62&3.64&3.65&3.66&3.67&3.68&3.69&3.70&3.705\\
 d&7&8&8&9&9&10&10&11&12\\
 U_d&75&127&126&193&191&288&285&425&637
\end{array}
\]
Thus the span has dimension at least \(d+1\). Equivalently,
\(\lambda_{d+1}(L)^2<3.73\). For example, if \(m\ge3.70\),
the first twelve squared successive minima are all below this
threshold.

\paragraph{Proof of the table.}
For vectors \(x_i,x_j\) in distinct pairs, both the sum and
the difference have squared length at least \(M_0\). Thus the
squared cosine is at most
\(c=(1-M_0/7.46)^2\), by maximizing
\((s+t-M_0)/(2\sqrt{st})\) for \(s,t\in[M_0,3.73]\).
Suppose the unit directions lie in dimension \(d\). Use the
normalized Gegenbauer polynomials \(P_j\) in this dimension
(cosines of multiples of the angle for \(d=2\)). Let
\(p(y)=y^\nu(y-c)A(y)^2\) where
\(\nu\in\{0,1\}\) and \(\deg A\le3\). If
\(p(z^2)=\sum b_jP_{2j}(z)\) with \(b_j\ge0\), \(b_0>0\),
summing over all ordered pairs of directions yields
\[
 b_0 N^2\le Np(1),\qquad N\le\lfloor p(1)/b_0\rfloor .
\]
Indeed every off-diagonal entry is nonpositive, and the lower
bound follows from positive semidefiniteness.

The exact choices are reproduced by \texttt{rankBound.py}.
Let \(m_j\) be the constant coefficient of \(z^{2j}\)
in the Gegenbauer basis. For each \(0\le k\le3\)
solve the rational system
\[
 \left(m_{\nu+i+j+1}-c m_{\nu+i+j}\right)_{0\le i,j\le k}
 (a_0,\ldots,a_k)^{\mathsf T}=\mathbf 1 .
\]
If the solver fails, skip this case. Otherwise set
\(A(y)=\sum a_jy^j\), check the signs of all \(b_j\), and retain
the smallest certified integer upper bound. Compute the expansions
from \(P_0=1,\ P_1=z\) by iterating
\((2j+d-2)zP_j=(j+d-2)P_{j+1}+jP_{j-1}\) for \(j\ge1\).
All entries in the table have \(U_d\le K\).

\section{Discussion and reproducibility}\label{sec:verify}
All three constants studied in dimension nine remain open.
In ranks two and three, \(\Lambda_9\) attains our lower bounds
and is a strict local maximizer. In rank four, arbitrarily small
deformations improve its value. Theorem~\ref{nine:four} gives two
strict local maxima. Any lattice exceeding the larger value \(C_+\)
can have neither the \(E_8\) section nor the projection specified there.

In dimension 24, a lattice that improves on the Leech lattice in
rank four must contain enough short vectors to meet the Fourier
lower bound while satisfying the determinant constraints.
Theorem~\ref{thm:mg-count} and Section~\ref{sec:dimension} give the
following bounds when \(d_4(L)>64\) and \(\vol L=1\).
Here \(N\) counts opposite pairs of squared length strictly below
\(3.73\), and \(r\) is the dimension of their span.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Lower bound for \(m(L)\) & 3.47&3.56&3.60&3.65&3.68&3.70&3.705\\
\midrule
Lower bound for \(N\)&6&36&74&168&320&597&738\\
Lower bound for \(r\)&3&6&7&9&11&12&13\\
\bottomrule
\end{tabular}
\end{center}
The upper bounds in Appendices~\ref{app:trips} and~\ref{sec:fourcodes}
use cutoffs below \(3.73\). A direct comparison therefore cannot rule
out the remaining interval in Theorem~\ref{four:main}.

\paragraph{Verification files.}
The \texttt{certificates/} directory contains the data and verification
programs. Run the following command from the root of the extracted archive.
\begin{center}
\texttt{python certificates/verify.py}
\end{center}
Use Python 3.9 or later with assertions enabled and Node.js 18 or
later on the search path. No additional packages or network access
are needed. To run a single group, append its name from the first
column to the command.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llp{.52\linewidth}@{}}
\toprule
Group & Location & Checks\\
\midrule
\texttt{pair}&\S\ref{sec:pair}&
Dimension 24 in rank two, including 187 final rectangles.\\[3pt]
\texttt{triple}&\S\S\ref{sec:pair}--\ref{sec:triple}&
The dimension-23 pair estimate, the common radial comparison
and both angular tests for triples.\\[3pt]
\texttt{four}&\S\ref{sec:four}&
The projected weights, the two angular inequalities for \(G=83\)
and the radial comparison.\\[3pt]
\texttt{joint}&\S\S\ref{sec:local}--\ref{sec:dimension},
Apps.~\ref{sec:aux233}--\ref{sec:fourcodes}&
The local estimates, coset weights, count and span tables, and
the auxiliary projection bounds.\\
\bottomrule
\end{tabular*}
\end{center}

Keep the two files named \texttt{coefficients.json} in their respective
directories. They contain different data, and the driver runs each
test in its own directory. The scripts use integer and rational
arithmetic with explicit enclosures. For example, they certify a
numerical estimate of an integer root by raising both integer
endpoints to the required power. These checks cover the finite
inequalities. The geometric arguments and the cited classifications
require separate justification.

\paragraph{Additional checks.}
The script \texttt{audit\_nine\_four.py} checks the chamber vertices,
the two local values and the rational comparisons in the proof of
Theorem~\ref{nine:four} and Proposition~\ref{nine:symmetry}.
The scripts \texttt{audit\_pairs.py} and \texttt{audit\_triples.py}
recheck the data in Sections~\ref{sec:pair} and~\ref{sec:triple},
respectively, by different methods. The first uses a differential
recurrence for the Fourier transform of a Gaussian times a polynomial
and exact division at prescribed nodes. The second clears positive
denominators and uses integer arithmetic to bound polynomials on
boxes. The archive documents both checks and how to run them.

\paragraph{Disclosure of AI assistance.}
The author used OpenAI's ChatGPT and Codex to develop mathematical
arguments, search for coefficients, write and run verification programs,
check references, review proofs, prepare supplementary checks, and
draft and edit the manuscript. The calculations are reproducible.
They provide neither formal proof verification nor independent review.

\appendix

\section{A rank-three bound in dimension 23}
\label{sec:aux233}

To prove \(\gamma_{23,3}<29.6\), take a lattice \(L\) of covolume
one and suppose \(d_3(L)\ge g=29.6\). All decimals are exact.
The script \texttt{low24up.py} verifies the finite inequalities
using \texttt{low24etab29.6.json} in the same directory.

\subsection{Projection and the range of lengths}

For a lattice in dimension \(n\) with squared minimum \(b\), the sum
of \([1-2\|x\|^2/b]_+\) over any translate is at most one, where
\([u]_+=\max(0,u)\). Indeed, if \(k>0\) terms contribute, then
\(k\sum_i\|x_i\|^2\ge\sum_{i<j}\|x_i-x_j\|^2\ge b\binom{k}{2}\).
Averaging over translations and integrating in polar coordinates gives
the Blichfeldt inequality
\[
 \gamma_n\le (2/\pi)\Gamma(2+n/2)^{2/n}.
\]
We obtain \(\gamma_{22}<4\). For the other projection we need the
sharper estimate \(\gamma_{21}\le3.65\), proved below by a Fourier
certificate.

Write \(a=d_1(L)\) and \(D=d_2(L)\). A minimizing pair generates
a primitive sublattice. Projecting along its span gives a lattice
of covolume \(1/\sqrt D\) in dimension 21. Its squared minimum is
at least \(g/D\), since adjoining a lift to the pair multiplies the
squared projected length by the pair's Gram determinant. Projection
along a shortest vector likewise gives squared minimum at least
\(D/a\) and covolume \(1/\sqrt a\). Consequently
\[
 D\ge(29.6/3.65)^{21/20}>9,\qquad
 a>(9/4)^{22/21}>2.30 .
\]
These positive lower bounds also justify strictness for the supremum.
Indeed any sequence with \(d_3(L)\) tending to 29.6 satisfies a uniform
positive lower bound on \(a\) by the same argument with \(g=29\)
eventually. Mahler compactness gives a convergent subsequence, and
\(d_3\) is upper semicontinuous as an infimum of continuous functions
of a lattice basis. It therefore suffices to exclude the assumed lattice.

Set \(\lambda_0=3.14159<\pi\), \(s(x)=\pi\|x\|^2/\lambda_0\), and
\(N=100000\). Take one representative \(x_i\) from each nonzero
pair up to sign with \(s(x_i)\le4.13\). These are primitive with
distinct directions since \(4a>4.45\). At most one has
\(s(x_i)\le2.90\) since \(2.90^2<9\). Set this possible vector
aside. For the others round \(s(x_i)\) upward to the first endpoint
\(s_i\) at least as large in the set
\[
 \mathcal S=\{2.9025,2.905,\ldots,4.13\}
 \quad\text{with step }0.0025.
\]

\subsection{A positive semidefinite matrix inequality}

Write \(P_j\) for the normalized Gegenbauer polynomial in dimension
\(d\), with \(P_j(1)=1\). The spherical harmonic addition formula gives
positive semidefinite evaluation matrices \((P_j(z_{ih}))\) for
cosines \(z_{ih}\) of directions in \(\mathbb R^d\). The recurrence is
\[
 P_0=1,\quad P_1=z,\qquad zP_j=
 \frac{j+d-2}{2j+d-2}P_{j+1}+\frac{j}{2j+d-2}P_{j-1}\quad(j\ge1).
\]
For \(k(1)=1\), write \(k(z^2)=\sum a_jP_{2j}(z)\),
\(z^2k(z^2)=\sum b_jP_{2j}(z)\). Suppose
\[
 a_0>0,\quad 0<\beta=1-b_0/a_0<1,\qquad
 a_j\ge0,\quad b_j\ge(1-\beta)a_j .
\]
If \(q\) is positive semidefinite with \(\beta q_{ii}<1\), then
\[
 M_{ih}=k(z_{ih}^2)\frac{1-q_{ih}(1-z_{ih}^2)}
                              {1-\beta q_{ih}},
 \qquad M\succeq a_0 J,
\]
where \(J\) is the all-ones matrix. Indeed the expression equals
\(k(z^2)+q(z^2k(z^2)-(1-\beta)k(z^2))/(1-\beta q)\) entrywise.
The bracket has nonnegative coefficients with zero constant term.
The geometric series converges by \(\beta|q_{ih}|<1\), and the
Schur product theorem applies term by term.

\subsection{Bounds at one projected direction}

Fix \(i\), put \(a_i=\|x_i\|^2\), and let \(z_{ij}\) be the original
cosines. Projection along \(x_i\) gives squared lengths
\(t_j=\|x_j\|^2(1-z_{ij}^2)\) for \(j\ne i\). Each nonzero projected
vector has squared length at least \(9/a_i\), so the projections in
our list are primitive since \(4(9)>4.45^2\). At most two lie on
any line. Indeed, after orienting them alike, three lifts of the same
projection would have axial coordinates spaced by at least
\(\sqrt{a_i}\). One would have squared length at least
\(a_i+9/a_i>4.45\).

Choose one projected vector per line. For distinct lines of cosine
\(z\), the determinant hypothesis gives \(q_{jh}(1-z^2)\ge1\) with
\(q_{jh}=a_i t_jt_h/g\). Apply the matrix inequality in dimension 22
with \(k=1,y\) respectively, where \(y=z^2\). The recurrence gives
\((a_0,\beta)=(1,21/22),(1/22,21/24)\) and the required signs.
Restrict to \(\beta q_{jj}<1\). Off-diagonal entries are nonpositive,
and testing on the reciprocals \(1-\beta q_{jj}\) of the diagonal
entries bounds their sum by \(1/a_0\). Restoring both possible lifts
gives
\[
 \sum_{j\ne i}[1-(21/22)a_i t_j^2/g]_+\le2,\qquad
 \sum_{j\ne i}[1-(21/24)a_i t_j^2/g]_+\le44.
\]
Define
\[
 H_s(A)=\frac{[1-(21/24)A^2/(sg)]_+}{44},\qquad
 I_s(A)=\frac{[1-(21/22)A^2/(sg)]_+}{2}.
\]
For \(A_{ij}=s_i s_j(1-z_{ij}^2)>9\), we have
\(A_{ij}^2/s_i\ge a_i t_j^2\), hence
\[
 \sum_{j\ne i}H_{s_i}(A_{ij})\le1,\qquad
 \sum_{j\ne i}I_{s_i}(A_{ij})\le1.
\]

\subsection{A polynomial inequality for pairs of directions}

The file \texttt{low24etab29.6.json} supplies a row of nine rational numbers
\[
 (X_{s,0},\ldots,X_{s,5},U_s,V_s,F_s)
\]
for each \(s\in\mathcal S\) in increasing order, as integers scaled
by \(10^{11}\). The last three entries are nonnegative. Write
\[
 K_{sr}(z)=\sum_{h=0}^5 X_{s,h}X_{r,h}P_{2h}(z),\qquad
 R_s(A)=U_sH_s(A)+V_sI_s(A),
\]
where the Gegenbauer polynomials now have dimension 23.
The verifier establishes
\begin{align*}
 K_{ss}(1)&\le N(2X_{s,0}-U_s-V_s-F_s),\\
 2K_{sr}(z)&\le N(R_s(A)+R_r(A))
 \qquad (A=sr(1-z^2)\ge9,\ -1\le z\le1).
\end{align*}
The pair inequality applies also to distinct vectors in the same
length interval. By positive semidefiniteness and \(P_0=1\), summing
over the original directions gives, with \(Z=\sum_i X_{s_i,0}\),
\[
 Z^2\le\sum_{i,j} K_{s_i s_j}(z_{ij})
 \le N\sum_i (2X_{s_i,0}-F_{s_i}).
\]
Indeed each off-diagonal unordered pair contributes at most the sum
of its two terms \(N R\), and the two projected bounds limit their
sum at each index to \(N(U_{s_i}+V_{s_i})\).
It follows that
\[
 \sum_i F_{s_i}\le N-(Z-N)^2/N\le N.
\]

\paragraph{Checking all angles.}
Use \(v=1-z^2\) and bisect \([0,1]\) recursively, omitting intervals
wholly below \(9/(sr)\). The right side of the pair inequality
is a sum of four positive parts of quadratics in \(v\). On a given
interval lower bound each by zero or by the underlying quadratic,
choosing the larger at the midpoint. Either choice is a lower bound
on the entire interval. Subtract \(2K_{sr}\), a polynomial of degree
at most five in \(v\). Certify nonnegativity when all degree-five
Bernstein coefficients on the interval are nonnegative, and subdivide
otherwise. This terminates with 1,763,958 interval checks.

For clarity, the degree-five Bernstein coefficients of \(\sum c_j v^j\)
on \([0,1]\) are
\(\sum_{j\le k}\binom{k}{j}c_j/\binom{5}{j}\), for \(0\le k\le5\).
The verifier uses de Casteljau bisection, implemented by repeated
averaging of adjacent entries. For the quadratic terms it uses the
coefficients of \(v^2\) on \([\ell/r,(\ell+1)/r]\), namely
\[
 \frac{10\ell^2+4\ell k+k(k-1)/2}{10r^2}.
\]
All comparisons are by integer arithmetic after clearing denominators.

\subsection{Radial comparison and contradiction}

With the Fourier kernel \(e^{-2\pi i\langle x,\xi\rangle}\), write
\(f_t(x)=e^{-\lambda_0 s(x)}p_t(s(x))\) and let \(q_t\) be the
polynomial factor of its transform with the same Gaussian. Then
\[
 [s^j]q_t=\frac{(-\lambda_0)^j}{j!}
 \sum_{i=j}^{43}\frac{i!}{\lambda_0^i}
       \binom{i+21/2}{i-j}[s^i]p_t .
\]
This follows by expanding the transform
\((1-u)^{-23/2}\exp(-\pi\|\xi\|^2/(1-u))\) of
\(\exp(-(1-u)\pi\|x\|^2)\) in \(u\).
For \(t=3.95,4.45\) specify
\[
 p_t(s)=(s-t)\prod_{r\in\mathcal I}(s-r)^2 A_t(s),\qquad
 q_t(s)=\prod_{r\in\mathcal J}(s-r)^2 B_t(s),
\]
where
\begin{align*}
 1000\mathcal I={}&\{5876,7880,9891,11922,14003,16184,\\
                    &\hspace{10mm}18543,21183,24277,28226\},\\
 1000\mathcal J={}&\{3880,5876,7880,9891,11923,14003,\\
                    &\hspace{10mm}16185,18543,21184,24277,28226\}.
\end{align*}
Solve for the 23 coefficients of \(A_t\) of degree at most 22 by
imposing the eleven double roots of \(q_t\) and
\(q_t(0)-p_t(0)=2N\). The script verifies these equations by exact
arithmetic. The coefficients of \(-A_t(t+s)\) and \(B_t(4+s)\)
are strictly positive, and \(B_t>0\) on \([0,4]\). To check positivity
of a polynomial \(p\) on \([a,b]\) the script tests that all
coefficients of \((1+v)^n p((a+bv)/(1+v))\) are positive for
\(n\ge\deg p\).

\paragraph{Bound for dimension 21.}
Repeat the same construction in dimension 21, replacing \(21/2\)
inside the binomial coefficient by \(19/2\), and taking \(t=3.65\)
and the following sets,
\begin{align*}
 1000\mathcal I={}&\{5630,7640,9660,11690,13770,15955,\\
                    &\hspace{10mm}18310,20957,24050,28000\},\\
 1000\mathcal J={}&\{3650,5630,7640,9660,11691,14003,\\
                    &\hspace{10mm}15956,18310,20958,24050,28000\}.
\end{align*}
The same sign and normalization tests pass. Thus \(f_t\le0\)
whenever \(\|x\|^2\ge3.65\), whereas \(\widehat f_t\ge0\)
and \(\widehat f_t(0)-f_t(0)=2N\). Poisson summation therefore
precludes a lattice of covolume one and squared minimum at
least \(3.65\).

\paragraph{Conclusion in dimension 23.}
Put \(f=.18 f_{3.95}+.82 f_{4.45}\). Thus \(\widehat f\ge0\),
\(f\le0\) for \(s(x)\ge4.45\), and \(\widehat f(0)-f(0)=2N\).
The final 494 interval tests give
\[
 f(x)<.01N\quad(2.30\le s(x)\le2.90),\qquad
 f(x)<.99 F_r\quad(r-.0025\le s(x)\le r,\ r\in\mathcal S).
\]
The same tests give \(f(x)<0\) for \(4.13\le s(x)\le4.45\).
Before forming the linear combination, round each coefficient of
\(p_t\) up to a multiple of \(10^{-45}\). To verify \(f(x)<M\)
for \(M\ge0\), subtract the resulting polynomial from
\(M\sum_{j=0}^{47}(\lambda_0s)^j/j!\) and apply the interval test.
Poisson summation, accounting for the possible early representative
and both signs, now gives
\[
 2N\le\sum_{0\ne x\in L} f(x)
 < 2\big(.01N+.99\textstyle\sum_i F_{s_i}\big)\le 2N.
\]
This contradiction proves \(\gamma_{23,3}<29.6\).

\section{A rank-two bound in dimension 22}
\label{sec:multiLow}
We bound the rank-two constant in dimension 22 and use it to
control short pairs in dimension 24. Specifically,
\[
 \gamma_{22,2}<g=10.5455,\qquad
 d_4(L)\ge64\ \Longrightarrow\
 d_2(L)>(64/g)^{11/10}>7.2681
\]
where the implication holds for every lattice \(L\) of covolume
one in dimension 24. All decimals are exact. The file
\texttt{multiLow.py} contains both the certificate and its verifier.
It requires Python 3.9 or later with assertions enabled.

First suppose the dimension-22 bound holds. Set \(D=d_2(L)\).
A minimizing pair generates a primitive sublattice, so projection
along its span gives a lattice \(M\) of covolume \(D^{-1/2}\) in
dimension 22. Lifting a minimizing pair from \(M\) gives
\[
 d_4(L)\le D\,d_2(M)\le \gamma_{22,2}D^{10/11}.
\]
This proves the implication. In particular, suppose \(d_4(L)\ge64\)
and write \(m=d_1(L)\). After projection along a shortest vector,
every vector independent of it still has squared length greater
than \(7.2681/m\).

\subsection{The dimension 22 argument}

Assume that a lattice \(M\) of covolume one in dimension 22 satisfies
\(d_2(M)\ge g\). Put \(a=d_1(M)\). Orthogonal projection off a shortest
vector gives a 21-dimensional lattice of covolume \(a^{-1/2}\) and
squared minimum at least \(g/a\). Thus
\[
 \gamma_{21}\le(2/\pi)\Gamma(25/2)^{2/21}<3.8,
 \qquad a\ge (g/3.8)^{21/20}>2.9.
\]

Here we used the Blichfeldt estimate of Appendix~\ref{sec:aux233} with
\(\Gamma(25/2)=24!\sqrt\pi/(4^{12}12!)\).

Let \(\lambda_0=3.14159<\pi\), \(s(x)=\pi\|x\|^2/\lambda_0\),
\(R=3.885\), and \(N=100000\). Take one representative \(x_i\)
of each pair \(\{\pm x\}\) of nonzero vectors with \(s(x)\le R\).
Each vector is primitive since \(R<4a\), so distinct representatives
are independent. Write \(s_i=s(x_i)\), \(u_i=x_i/\|x_i\|\). Then
\[
 s_i s_j(1-\langle u_i,u_j\rangle^2)\ge g
 \qquad(i\ne j).
\]
Use normalized Gegenbauer polynomials for the unit sphere in
\(\mathbb R^{22}\), defined by \(P_0=1\), \(P_1(z)=z\) and
\[
 (j+20)P_{j+1}(z)=(2j+20)zP_j(z)-jP_{j-1}(z).
\]
By the addition formula each matrix
\((P_j(\langle u_i,u_k\rangle))_{i,k}\) is positive semidefinite.
The certificate supplies a continuous piecewise affine function
\(X:[2.9,R]\to\mathbb R^6\). Set
\[
 H(s)=2X_0(s)-\frac{\|X(s)\|^2}{N},
 \qquad
 K(s,t,z)=\sum_{h=0}^5 X_h(s)X_h(t)P_{2h}(z).
\]
It also supplies a radial Schwartz function \(f\) on \(\mathbb R^{22}\).
The verified inequalities are
\begin{align*}
 & K(s,t,z)\le0
    &&(s,t\in[2.9,R],\ z\in[-1,1],\ st(1-z^2)\ge g),\\
 & 0<H(s(x)),\qquad f(x)<H(s(x))
    &&(2.9\le s(x)\le R),\\
 & f(x)\le0 &&(s(x)\ge R),\\
 & \widehat f\ge0,\qquad \widehat f(0)-f(0)=2N .
\end{align*}
Here the Fourier kernel is \(e^{-2\pi i\langle x,\xi\rangle}\).

Put \(Z=\sum_i X_0(s_i)\). By the addition formula and the off-diagonal
inequality,
\[
 Z^2\le\sum_{i,j}K(s_i,s_j,\langle u_i,u_j\rangle)
 \le\sum_i \|X(s_i)\|^2
 =N\left(2Z-\sum_i H(s_i)\right).
\]
Consequently \(\sum_i H(s_i)\le N-(Z-N)^2/N\le N\).
On the other hand Poisson summation gives
\[
 2N\le \sum_{0\ne x\in M} f(x)\le 2\sum_i f(x_i).
\]
The representative set is therefore nonempty. The right side is
strictly less than \(2\sum_i H(s_i)\), a contradiction.
This proves the strict bound for the supremum as well. In fact a
sequence with \(d_2\) tending to \(g\) would have squared minima
uniformly bounded below by the projection argument, so Mahler
compactness gives a convergent subsequence. Its limit has
\(d_2\ge g\) by upper semicontinuity, since \(d_2\) is the infimum of
continuous functions of a lattice basis.

\subsection{Verification of the polynomial inequalities}

The seventeen rows of \texttt{pts} are
\((1000s,10^{10}X_0(s),\ldots,10^{10}X_5(s))\). Between
successive knots use linear interpolation. To check \(K\), put
\(A=1000s\), \(B=1000t\), \(G=10^6g\) and form the polynomial
\[
 -(AB)^5K\left(A/1000,B/1000,\sqrt{w(1-G/(AB))}\right).
\]
The square root is formal since all Gegenbauer degrees used are even.
The resulting polynomial has degree at most \((6,6,5)\) in
\((A,B,w)\). On \(AB\ge G\) and \(0\le w\le1\) it tests every
admissible squared cosine. The verifier uses the product of each pair
of knot intervals with \([0,1]\), taking only one ordering by symmetry.
A box is discarded only when the upper endpoints satisfy
\(A_{\max}B_{\max}<G\), or when every Bernstein coefficient of the
polynomial on the box is nonnegative. Otherwise it is bisected by
de Casteljau subdivision. The procedure processes 895 boxes with
maximum depth eight, excluding initially skipped interval pairs.
For clarity, the coefficient of index \(i\) for \(x^j\) on
\([l,r]\) in the degree \(n\) Bernstein basis is
\[
 \sum_{k=0}^{\min(i,j)}\binom jk l^{j-k}(r-l)^k
 \frac{\binom ik}{\binom nk}.
\]
The routine \texttt{T} multiplies this expression by \(n!\) to keep
the computations integral.

For a polynomial \(p\), the Fourier transform of
\(p(s(x))e^{-\lambda_0s(x)}\) equals
\(q(s(\xi))e^{-\lambda_0s(\xi)}\) with
\[
 [s^j]q=\frac{(-\lambda_0)^j}{j!}
 \sum_{i\ge j}\frac{i!}{\lambda_0^i}\binom{i+10}{i-j}[s^i]p .
\]
This follows by expanding the Fourier transform of
\(e^{-\pi(1-u)\|x\|^2}\) in powers of \(u\) at zero.
For \(y=3.82\) and \(4.2\), set
\[
 p_y(s)=(s-y)\prod_{r\in U}(s-r)^2 C_y(s),\qquad
 q_y(s)=\prod_{r\in V}(s-r)^2 D_y(s),
\]
where \(q_y\) is the transform polynomial of \(p_y\). The lists
\(1000U\), \(1000V\) are \texttt{pr}, \texttt{dr} in the verifier.
They have lengths ten and eleven. Solve the 23 linear equations for
the coefficients of \(C_y\) of degree at most 22 by requiring double
zeros of \(q_y\) at \(V\) and \(q_y(0)-p_y(0)=2N\). Exact division
recovers \(D_y\). The coefficients of \(C_y(s+y)\) are all negative,
those of \(D_y(s+4)\) are all positive, and \(D_y>0\) on \([0,4]\).
Thus
\[
 p=(2p_{3.82}+3p_{4.2})/5,\qquad
 f(x)=p(s(x))e^{-\lambda_0s(x)}
\]
has the required Fourier properties and is nonpositive for
\(s(x)\ge4.2\).

For the remaining upper tests, round each coefficient of each
\(p_y\) upwards to a multiple of \(10^{-45}\) before combining them,
obtaining \(\widetilde p(s)\ge p(s)\) for \(s\ge0\).
The verifier checks \(-\widetilde p>0\) on \([R,4.2]\).
On each knot interval, \(H\) is a concave quadratic with positive
endpoint values, hence positive throughout. The verifier tests
\[
 H(s)\sum_{j=0}^{47}\frac{(\lambda_0s)^j}{j!}
    -\widetilde p(s)>0
\]
on each such interval, implying the claimed strict comparison by the
exponential series. The univariate tests for \(h>0\) on \([l,r]\)
check strict positivity of all coefficients of
\((1+t)^{\deg h}h((l+rt)/(1+t))\), subdividing the interval if
necessary. All computations use integer and rational arithmetic.

\section{Short projected vectors and signed triples}\label{app:trips}

Let \(u_1,\ldots,u_n\) be unit vectors in dimension 23. Assume every
triple with distinct indices has Gram determinant at least \(q>0\).
We obtain the bounds below by separating triples according to the
sign of the product of their three pairwise inner products. Reversing
any one vector changes two factors and leaves this sign unchanged.
\[
\begin{array}{c|rrrrrrr}
q&.900&.890&.880&640/729&.875&.870&.865\\ \hline
\text{upper bound on }n&80&106&158&176&209&324&729
\end{array}
\]
For comparison, summing the determinants without weights gives only
\((1-1/n)(1-2/n)\le(22\cdot21)/(23^2q)\), by Cauchy--Binet
and Maclaurin's inequality. This gives no finite bound at \(q=.87\).

\subsection{The matrix estimates}
If a bound fails, choose a subset of size \(n\) exactly one greater
than that bound. Write \(G=(g_{ij})\) for the Gram matrix,
\(s=1-q\), and \(N=n(n-1)\). Unless specified otherwise, all pair
and triple sums are ordered and use distinct indices. Set
\[
 A=\sum_{i\ne j}g_{ij}^2=Na,\quad
 B=\sum_{i\ne j}g_{ij}^4=Na^2+V,\quad
 a_0=\frac{n-23}{23(n-1)},\quad \mu=1+(n-1)a .
\]
Cauchy--Schwarz gives \(V\ge0\) and \(a\ge a_0\), using
\(\operatorname{tr}G^2=n\mu\) and \(\operatorname{rank}G\le23\).
Each squared cosine is at most \(s\), since the determinant of a
triple is bounded above by the determinant of any pair within it.

Put
\[
 L=\frac n{23}+
  \sqrt{\frac{22}{23}N(a-a_0)},\qquad
 R=\operatorname{tr}\big(G(G-\mu I)^2\big).
\]
The largest eigenvalue of \(G\) is at most \(L\). Indeed, the 23
eigenvalues, padded with zeros and centered at \(n/23\), sum to zero
and have sum of squares \(N(a-a_0)\). The square of any one of them
is bounded by \(22/23\) times this sum by Cauchy--Schwarz. Since
\(\mu\) minimizes \(\operatorname{tr}(G(G-tI)^2)\), it follows that
\[
 0\le R\le L N(a-a_0),\qquad
 \|G^2-\mu G\|_F^2\le LR .
\]

For an ordered triple let \(x=g_{ij},\,y=g_{jk},\,z=g_{ki}\).
With \(E=\sum xyz\), \(D=\sum x^3yz\), and \(F=\sum x^2y^2z^2\)
we have
\begin{align*}
 E&=(\mu-2)A+R,\\
 D&\le aE+(\mu-2)V+\sqrt{s L V R},\\
 F&\ge N(n-2)a^3-3V .
\end{align*}
For the first formula use \(E=\operatorname{tr}G^3-n-3A\).
For the second, write
\[
 D-aE=\sum_{i\ne j}(g_{ij}^2-a)g_{ij}(G^2-2G)_{ij}
\]
and split \(G^2-2G=(G^2-\mu G)+(\mu-2)G\). The first part is
bounded by Cauchy--Schwarz and \(g_{ij}^2\le s\), and the second
equals \((\mu-2)V\).
For the third formula, let \(Z=(g_{ij}^2)\), which is positive
semidefinite with trace \(n\) and largest eigenvalue at least \(\mu\)
by the all-ones vector. Convexity gives
\[
 n+3B+F=\operatorname{tr}Z^3\ge
 \mu^3+(n-\mu)^3/(n-1)^2,
\]
as required.

\subsection{Weighting the determinants}
Write \(S=x^2+y^2+z^2\), \(P=xyz\), \(b=10\), \(j=6+3b\).
Our hypothesis says \(s-S+2P\ge0\). Also \(S-bP\ge0\).
In fact if \(P>0\), then with \(t=P^{1/3}\) we have
\(3t^2-2t^3\le s\) by AM--GM. This expression is increasing for
\(0\le t\le1\), and at \(t=3/b\) it is at least \(s\) for all the
tabulated values. Hence \(S\ge3t^2\ge bP\).

Summing the determinant inequality first without weights and then
with the nonnegative weights \(S-bP\) gives
\begin{align*}
 0&\le N(n-2)s-3(n-2)A+2E,\\
 0&\le 3s(n-2)A-3(n-4)B-6A^2/n+jD-bsE-2bF .
\end{align*}
The second inequality uses
\(\sum S^2=3(n-4)B+6\sum_i(\sum_{k\ne i}g_{ik}^2)^2\)
and \(\sum SP=3D\).
Set \(K=3(n-4)-j(\mu-2)-6b\).
When \(K>0\), substitute the matrix bounds above and use
\(-KV+j\sqrt{sLVR}\le j^2sLR/(4K)\).
After division by \(N\), the two necessary conditions are
\begin{align*}
 0&\le (s-3a)(n-2)+2(\mu-2)a+2L(a-a_0),\\
 0&\le (n-2)a(3s-9a-2ba^2)+(ja-bs)(\mu-2)a\\
  &\hspace{13mm}
     +\big[ja-bs+j^2sL/(4K)\big]_+ L(a-a_0).
\end{align*}
The script \texttt{multiFresh.py} bisects \([a_0,s]\).
At each step it excludes the interval either by the first inequality
or by checking \(K>0\) and excluding it by the second. Each
positive term is bounded at the upper endpoint and each subtracted
term at the lower endpoint, with \(L\) rounded upward to a multiple
of \(10^{-8}\) above \(n/23\) by integer square root.
This proves all the entries by rational comparisons.

\subsection{Application to the rank-four minimum}
Let \(L\) have rank 24 and squared minimum \(m=\lambda_1(L)^2\).
Suppose \(d_4(L)\ge64\) and fix a shortest vector \(v\). The orthogonal projection \(P\) of \(L\) onto
\(v^\perp\) has \(d_3(P)\ge64/m\).
Fix a tabulated \(q\) and choose \(T>0\) with \(m T^3q\le64\).
Consider the nonzero vectors of \(P\) of squared length at most \(T\).
If they span at least three dimensions, the table bounds the number
of their directions. Indeed, any three such
directions are independent. Otherwise two of the three coplanar
lines make an angle at most \(\pi/3\). Those two vectors together
with one outside their plane have determinant at most
\(3T^3/4<64/m\), a contradiction. Normalizing now gives the stated
unit-vector condition.

For example, assume \(2.4\le m\le2.7\). We claim that the original
lattice has at most \(177\) opposite pairs of squared length at most three.
If these vectors span fewer than four dimensions, disjoint balls in
their span with radius \(\sqrt m/2\) and centers at these vectors
give at most \((1+2\sqrt{3/m})^3<34\) vectors by volume.
Otherwise choose \(T=3\), \(q=640/729\). Each nonzero projection
of such a vector has squared length at least \(64/(9m)\) by
extending to an independent projected triple. It is primitive since
its half or any smaller integral fraction cannot meet this bound.
After orientation, two lifts of the same projection would have
axial separation at least \(\sqrt m\), whereas their squared axial
separation is at most \(4(3-64/(9m))<m\). Thus at most \(176\) pairs
have nonzero projection. The only remaining pair is \(\pm v\).

\section{Short vectors and fourth-order determinants}
\label{sec:fourcodes}

Suppose \(m(L)\ge2.4\) and \(d_4(L)\ge64\) in dimension 24.
Let \(N_r\) count pairs of opposite nonzero vectors of squared
length at most \(r\). We prove the following bounds.
\[
\begin{array}{c|rrrrrrrrr}
r&2.95&3&3.01&3.02&3.03&3.04&3.05&3.06&3.07\\ \hline
N_r\ \text{at most}&61&159&239&349&439&549&719&1059&2049\\
b&11&10&9.5&7.5&1&0&0&0&0
\end{array}
\]
These bounds hold at any covolume. The unweighted Cauchy--Binet
argument gives \(219\) at \(r=3\) and no finite bound at \(r=3.03\).
We improve both estimates by weighting the contribution of a fourth
vector using the signed triple estimates.

\subsection{Reduction to independent quadruples}
Since \(4m(L)>r\), every short vector is primitive and distinct
pairs determine distinct lines. If their span has dimension at most
three, the disjoint ball bound gives at most
\((1+2\sqrt{3.07/2.4})^3<35\) vectors. We may therefore assume that
the span has dimension at least four.

If three short directions are coplanar, two have angle at most
\(\pi/3\). Their Gram determinant is at most \(3r^2/4\).
Project along their plane. The projected short vectors span at least
two dimensions and each independent projected pair has determinant
at least \(256/(3r^2)\). Thus \(r\ge(256/3)^{1/4}>3.03\).
Write \(\theta=1-256/(3r^4)<.0394\).
Each nonzero projection has squared length between
\(r(1-\theta)\) and \(r\), so is primitive in the projection
of the lattice. Two short vectors with the same projection would
differ by a vector of squared length at most \(4r\theta<2.4\).
Hence every projected direction accounts for only one pair.
Distinct projected directions have squared cosine at most \(\theta\).
If there are \(k\) such directions, the trace bound for their
normalized Gram matrix gives
\[
 k^2/22\le k+k(k-1)\theta,\qquad
 k\le22(1-\theta)/(1-22\theta)<160.
\]
The plane accounts for fewer than eleven vectors by the disjoint
ball bound. The claimed estimates therefore hold in this case.

If four short directions are dependent and every triple is independent,
each of the four triple determinants is at least \(64/r\) by adjoining
a short vector outside the span. Their sum is at most \((4r/3)^3\)
by the arithmetic-geometric mean inequality on the three nonzero
Gram eigenvalues. This would give \(r^4\ge108\), impossible.

We may thus take \(n\) short unit directions, with \(n\) one above
the claimed bound, all quadruple Gram determinants at least
\(q=64/r^4\). Every triple determinant is then also at least \(q\).

\subsection{Notation for the weighted sum}
Use the notation of the preceding signed-triple argument with
dimension \(d=24\), \(N=n(n-1)\), \(s=1-q\),
\(a_0=(n-d)/(d(n-1))\) and
\(L=n/d+\sqrt{(d-1)N(a-a_0)/d}\). In this calculation \(L\) denotes
the eigenvalue bound. Thus
\(G=(g_{ij})\), \(A=Na\), \(B=Na^2+V\),
\(\mu=1+(n-1)a\), and \(0\le R\le LN(a-a_0)\).
The scalar \(j_0=6+3b\) is used below to avoid conflict with indices.
For the triple weights \(w=S-bP\), where \(S=x^2+y^2+z^2\) and
\(P=xyz\), nonnegativity follows as before since
\(s\le (27b-54)/b^3\) when \(b>3\), and directly by AM--GM otherwise.

First the sum of ordered quadruple determinants is bounded by
\[
 qN(n-2)(n-3)
 \le n(n-\mu)(n-2\mu)(n-3\mu)+(8n-12\mu)R .
\]
Indeed this sum is \(24e_4(G)\). Use Newton's identities with
\(\operatorname{tr}G^2=n\mu\), \(\operatorname{tr}G^3=n\mu^2+R\),
and \(\operatorname{tr}G^4\ge n\mu^3+2\mu R\), the last from
\(\operatorname{tr}(G^2(G-\mu I)^2)\ge0\).

Each squared off-diagonal entry of \(G\) is at most \(1-q\) by
extending its pair to a quadruple of unit vectors and applying
orthogonal projection. Hence \(\mu\le1+(n-1)(1-q)\).
Since \(q>.7\) and \(n\ge62\), this gives
\(H=n-3\mu\ge.1n-2.1>0\).
Put \(h=1-q(n-3)/H\) and
\[
 U=G^2-\mu G,\qquad T=(G-\mu I)^2G,\qquad
 u_i=U_{ii},\quad C=\sum_i u_i^2,\quad \Delta=\sum_i u_i T_{ii}.
\]
Here \(\sum_i u_i=0\), \(\operatorname{tr}T=R\), \(T\succeq0\)
and \(\|U\|_F^2\le LR\).
For each ordered triple \(I=(i,j,k)\), expansion along the
fourth vector gives
\[
 \sum_{\ell\notin I}\det G_{I\cup\{\ell\}}
 = H\det G_I-\operatorname{tr}\big(\operatorname{adj}(G_I)U_I\big).
\]
Indeed the sum can include all \(\ell\) if repeated-vector
determinants are taken to be zero, and the sum of the outer products
of the three pairings with \(\ell\) is \((G^2)_I\).
Thus
\[
 0\le\frac H3\sum_I w_I(h-S+2P)-\Psi,\quad
 \Psi=\sum_{i,j,k\ {\rm distinct}}
 w_I\big(u_i(1-y^2)+2U_{ij}(yz-x)\big).
\]

\subsection{Expansion of the correction}
Let \(X=G-I_n\), \(Z=(g_{ij}^2)\), \(Z_3=(g_{ij}^3)\), and let \(Y\)
have zero diagonal and entries \(g_{ij}^2-a\) elsewhere. Write
\[
 D_e=\sum_{i\ne j}U_{ij}g_{ij}Y_{ij},\qquad
 S_2=\sum_{i\ne j}U_{ij}^2g_{ij}^2,\qquad
 Y_e=\sum_{i\ne j}U_{ij}g_{ij}(Y^2)_{ij},
\]
\[
 T_e=\operatorname{tr}\big(\operatorname{diag}(u)X(Y\circ G)X\big),
 \qquad c=n-4-b(\mu-2),
\]
where \(\circ\) denotes the entrywise product.
The expansion is
\begin{align*}
 \Psi={}&[2n-6-b(2\mu-3)(1-a)-6(\mu-1)-4ba(\mu-1)]C\\
 &-(b+4+3ba)\Delta+
   [(-2c+6\mu-8)a-4\mu-2b(n-2)a^2]R\\
 &+(-2c+6\mu-8+4ba)D_e+2(b+1)S_2+bT_e-2bY_e\\
 &+4\operatorname{tr}(Z_3 T)-2u^\top(Z-I_n)u.
\end{align*}
To check this identity, put \(A_i=\sum_{j\ne i}g_{ij}^2=\mu-1+u_i\)
and \(B_i=\sum_{j\ne i}g_{ij}^4\).
The partial sums of \(w_I\), with all indices distinct, are
\begin{align*}
 \sum_{j,k}w_I&=2(n-3)A_i+A-b E_i,\\
 E_i:=\sum_{j,k}xyz&=(2\mu-3)A_i-(\mu-1)^2+T_{ii},\\
 \sum_k w_I&=cx^2+A_i+A_j-bxU_{ij},\\
 \sum_{j,k}w_I y^2
 &=B-4B_i+2\sum_{j\ne i}g_{ij}^2 A_j
   -b\big(a E_i+(X(Y\circ G)X)_{ii}\big).
\end{align*}
In the last part \(\sum U_{ij}w_I yz\), the terms are obtained from
\begin{align*}
 \sum U_{ij}x^2 yz&=(\mu-2)(aR+D_e)+S_2,\\
 \sum U_{ij}y^3 z&=\sum U_{ij}y z^3
 =(\mu-1)(aR+D_e)+\operatorname{tr}(Z_3T)-R-\sum_i u_iB_i,\\
 \sum U_{ij}xy^2z^2
 &=(n-2)a^2R+2a\big((\mu-1)C+\Delta-D_e\big)+Y_e .
\end{align*}
Here the three sums are over ordered distinct triples, and
\(GU=\mu U+T\). Substitution yields the expansion.

\subsection{Bounds for the correction}
We use
\begin{align*}
 |\Delta|&\le \max(\mu,L-\mu)\sqrt{RC},&
 |D_e|&\le\sqrt{sLRV},&
 |Y_e|&\le\sqrt{sLR}\,V,\\
 |T_e|&\le(L-1)\sqrt{s(L-1)CV},&
 u^\top(Z-I_n)u&\le(L-1)C .
\end{align*}
Indeed \(T_{ii}\le\max(\mu,L-\mu)^2\) by \(G_{ii}=1\), proving the
first bound by Cauchy--Schwarz. The next two follow from
\(\|Y\|_F^2=V\), \(\|Y^2\|_F\le V\), and \(S_2\le sLR\).
For \(T_e\), use \(\|Y\circ G\|_F^2\le sV\),
\(\|X\|_{\rm op}\le L-1\), and
\(\|\operatorname{diag}(u)X\|_F^2=\sum_i u_i^2 A_i\le (L-1)C\).
The last bound follows from the row sums \(A_i\le L-1\), since
\(G^2\preceq LG\). Also \(\operatorname{tr}(Z_3 T)\ge0\) by the
Schur product theorem.

For the weighted triple sum, the preceding section applies with \(h\)
in place of \(s\) in its expansion. Retain the exact variance
term \(-6C\), use \(D=aE+(\mu-2)V+D_e\), and put
\(K=3(n-4)-j_0(\mu-2)-6b\), \(p=j_0a-bh\). We obtain
\[
 \sum_Iw_I(h-S+2P)\le
 N\big((n-2)a(3h-9a-2ba^2)+p(\mu-2)a\big)
 +pR-KV-6C+j_0D_e .
\]
Combining this with the lower bound on \(\Psi\), and dropping the
nonnegative \(2(b+1)S_2\) there, gives
\[
 0\le W-JC+D_1\sqrt C+T_1\sqrt{CV}-J_1 V+E_1\sqrt V ,
\]
where
\begin{align*}
 W={}&\tfrac H3 N\big((n-2)a(3h-9a-2ba^2)+p(\mu-2)a\big)\\
 &+\big(\tfrac H3 p-(-2c+6\mu-8)a+4\mu+2b(n-2)a^2\big)R,\\
 J={}&2H+2n-6-b(2\mu-3)(1-a)-6(\mu-1)-4ba(\mu-1)-2(L-1),\\
 D_1={}&(b+4+3ba)\max(\mu,L-\mu)\sqrt R,\qquad
 T_1=b(L-1)\sqrt{s(L-1)},\\
 J_1={}&HK/3-2b\sqrt{sLR},\qquad
 E_1=|Hj_0/3+2c-6\mu+8-4ba|\sqrt{sLR}.
\end{align*}
Finally the degree-four Gegenbauer inequality in dimension 24 gives
\[
 V\ge V_0:=\left[\frac6{28}n\mu-\frac{3n^2}{28\cdot26}
                 -n-Na^2\right]_+ .
\]
This follows by summing the monic polynomial
\(t^4-(6/28)t^2+3/(28\cdot26)\), including diagonal terms.

\paragraph{Reproducing the bounds.}
The script \texttt{multiFreshFour.py} bisects the possible interval
\(a\in[a_0,s]\), using interval arithmetic rounded outwards to a
grid of mesh \(10^{-18}\). It first attempts exclusion by the
unweighted fourth determinant sum. On the other intervals it checks
\(J>0\), and completes the square in \(\sqrt C\). The resulting
upper bound as a function of \(z=\sqrt V\) is
\[
 W+\frac{D_1^2}{4J}
 +\left(E_1+\frac{D_1 T_1}{2J}\right)z
 -\left(J_1-\frac{T_1^2}{4J}\right)z^2 .
\]
The verifier first checks that the coefficient of \(z^2\) is negative.
To bound the maximum over \(z\ge\sqrt{V_0}\), it uses the left
endpoint if the vertex lies provably to its left. Otherwise it uses
the unrestricted maximum. Both tests give a strictly negative upper
bound wherever applied, proving the table.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{rankin}
\endgroup
\end{document}